\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{array,booktabs,longtable}
\usepackage{xcolor}
\usepackage{pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.16}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\setlist{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\np}{\nabla^{\perp}}
\newcommand{\br}[2]{\{#1,#2\}}                      
\newcommand{\bk}[2]{[#1,#2]}                        
\newcommand{\dth}{\partial_\theta}
\newcommand{\av}{\mathsf{M}}                        
\newcommand{\In}{\mathsf{I}}                        
\newcommand{\Gm}{\mathsf{G}}                        
\newcommand{\Lp}{\mathcal{L}}                       
\newcommand{\Tr}{\mathcal{T}}                       
\newcommand{\Bo}{\mathcal{B}}                       
\newcommand{\NS}{\mathcal{B}_{\mathrm{osc}}}
\newcommand{\Sl}{\mathcal{S}}                       
\newcommand{\Lw}{\mathsf{L}}                        
\newcommand{\Dl}[1]{\Delta_{#1}^{-1}}               
\newcommand{\Dp}[1]{\Delta_{#1,P}^{-1}}             
\newcommand{\Cj}{\mathsf{C}}                        
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fF}{\mathcal{F}}
\newcommand{\fG}{\mathcal{G}}
\newcommand{\pb}[1]{#1^{\sharp}}                    
\newcommand{\fsum}[1]{\langle #1\rangle}             
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Img}{\operatorname{Im}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\para}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}

\definecolor{mhdblue}{HTML}{257DE0}
\definecolor{mhdorange}{HTML}{F47230}
\newcommand{\closedline}[2]{
  \addplot[mhdblue,domain=-#2:#2,samples=121] ({ang(x,#1)},{x});
  \addplot[mhdblue,domain=-#2:#2,samples=121] ({-ang(x,#1)},{x});}
\newcommand{\openline}[3]{
  \addplot[gray!75,domain=#2:#3,samples=61] ({ang(x,#1)},{x});
  \addplot[gray!75,domain=#2:#3,samples=61] ({-ang(x,#1)},{x});
  \addplot[gray!75,domain=#2:#3,samples=61] ({ang(x,#1)},{-x});
  \addplot[gray!75,domain=#2:#3,samples=61] ({-ang(x,#1)},{-x});}

\title[Finite-time blow-up for the 2D ideal MHD with smooth forcing]{Finite-time blow-up for the two-dimensional ideal magnetohydrodynamic equations with smooth forcing}

\begin{document}

\begin{abstract}
We construct solutions of the ideal incompressible magnetohydrodynamic equations on the two-dimensional torus which develop a singularity in finite time under the action of smooth forces. The solutions start from zero, or from arbitrary divergence-free $C^\infty$ initial data, and the forces are $C^\infty$ in space and time up to and including the blow-up time, at which the vorticity and the electric current become unbounded. The solution is a cascade of layers of smaller and smaller size, each of which amplifies the next one. A new layer is born with an amplitude smaller than any prescribed power of its length scale, and it grows by means of three mechanisms: a magneto-elliptic amplification governed by weak pulses of a uniform magnetic field; a collision of Alfv\'en wave packets, which cancels the magnetic field exactly in a region and leaves there a hydrodynamic shear layer with a prescribed profile; and a nearly marginal Kelvin--Helmholtz instability, which turns the shear layer into a much smaller and much faster elliptic vortex, able to amplify the next layer. The forces act both in the momentum equation and in the induction equation.
\end{abstract}

\maketitle
\tableofcontents

\section*{AI statement}
Given my disbelief over the past few weeks at seeing mathematicians on Twitter announcing that they had solved genuinely difficult problems using a single prompt, I decided to take advantage of the release of Opus 5.6 to see whether it really was that straightforward.

As it turns out, it is. It essentially one-shotted finite-time blow-up for the forced 2D ideal MHD equations on the torus, using the vorticity-layer cascade method.

The process consisted of a first prompt that gave essentially the full solution, followed by several fixes and the formalization in Lean 4. Everything was done with Opus 5.6, plus an additional check with Astra 6.3.

I therefore claim absolutely no authorship of this work. Nevertheless, I wanted to share it since the result is really cool.

A complete formalization in Lean~4 of the two main theorems is available at
\url{https://github.com/jose-antonio-fuentes-mesa/mhd-2d-forced-blowup}.

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{sub:results}
We study the ideal incompressible magnetohydrodynamic (MHD) system
\begin{equation}\label{eq:mhd}
\begin{aligned}
\partial_t u+u\cdot\nabla u+\nabla p&=B\cdot\nabla B+f,\\
\partial_t B+u\cdot\nabla B&=B\cdot\nabla u+g,\\
\dv u=\dv B&=0
\end{aligned}
\end{equation}
on the torus $\T^2=(\R/2\pi\Z)^2$, where $u$ is the velocity of the fluid, $B$ is the magnetic field, $p$ is the sum of the pressure of the fluid and the magnetic pressure, and $f,g$ are given external forces. We write $\omega=\partial_1u_2-\partial_2u_1$ for the vorticity and $j=\partial_1B_2-\partial_2B_1$ for the electric current.

By the continuation criterion of Caflisch, Klapper and Steele \cite{CKS}, which is the analogue for \eqref{eq:mhd} of the criterion of Beale, Kato and Majda \cite{BKM} for the Euler equations, a smooth solution can be continued as long as $\int(\|\omega\|_{L^\infty}+\|j\|_{L^\infty})\dd t$ is finite. If $B\equiv0$, the system reduces to the two-dimensional Euler equations: the vorticity is transported by the flow, it stays bounded when the force is smooth, and no singularity can form. The magnetic field destroys this structure, and whether smooth solutions of the unforced system can break down in finite time is, to the best of our knowledge, an open problem. The purpose of this paper is to construct singularities of \eqref{eq:mhd} in the presence of smooth forces, where smoothness is required in space and time \emph{up to and including the blow-up time}. Our main result is the following.

\begin{theorem}\label{thm:main}
There exist $T\in(0,2]$ and vector fields $f,g\in C^\infty([0,T]\times\T^2;\R^2)$, divergence free and with zero mean, such that the solution of \eqref{eq:mhd} with initial data $u(0)=B(0)=0$ exists, is unique and is $C^\infty$ on $[0,T)\times\T^2$, and satisfies
\begin{equation}\label{eq:blowup}
\lim_{t\uparrow T}\|\omega(t)\|_{L^\infty}=\lim_{t\uparrow T}\|j(t)\|_{L^\infty}=+\infty .
\end{equation}
Moreover, $\sup_{t<T}\big(\|u(t)\|_{C^\alpha}+\|B(t)\|_{C^\alpha}\big)<\infty$ for every $\alpha\in(0,1)$.
\end{theorem}

Here $C^\infty([0,T]\times\T^2)$ is the space of the smooth functions on $[0,T)\times\T^2$ all of whose derivatives extend continuously to $t=T$. By a $C^1$ solution on $[0,T')$ we mean two fields $u,B\in C^1([0,T')\times\T^2;\R^2)$ for which there is a function $p$ on $[0,T')\times\T^2$, with $p(t,\cdot)\in C^1(\T^2)$ for each $t$, such that \eqref{eq:mhd} holds at every point. The uniqueness in Theorem~\ref{thm:main} is meant among $C^1$ solutions, on $[0,T')$ for every $T'\le T$. We stress that the pressure is a function on the torus: if pressures that are not periodic were allowed, the fields $u=(a(t),0)$, $B=0$ with $p=-a'(t)x_1$ and $a(0)=0$ would be solutions without forces and with zero data.

The zero initial data can be replaced by arbitrary divergence-free smooth data.

\begin{theorem}[Arbitrary initial data]\label{thm:data}
For all divergence-free initial data $u_0,B_0\in C^\infty(\T^2;\R^2)$ there are $T\in(0,2]$ and divergence-free forces $f,g\in C^\infty([0,T]\times\T^2;\R^2)$ such that the solution of \eqref{eq:mhd} with $u(0)=u_0$ and $B(0)=B_0$ exists, is unique and is $C^\infty$ on $[0,T)\times\T^2$, satisfies \eqref{eq:blowup}, and is bounded in $C^\alpha$ for $t<T$, for every $\alpha\in(0,1)$. If $u_0$ has zero mean, so does $f$; if $B_0$ has zero mean, so does $g$.
\end{theorem}

Theorem~\ref{thm:data} is a simple consequence of the construction: the solution of Theorem~\ref{thm:main} vanishes for $t<\frac12$, and before that time the given data can be switched off by the forces (see Section~\ref{sub:data}). In both statements the essential point is that the forces are $C^\infty$ up to $t=T$, and not the choice of the initial data. In view of the continuation criterion, \eqref{eq:blowup} is the natural form of the singularity; and since nothing of this kind can happen when $B\equiv0$, the magnetic field has to intervene in every step of the construction.

\subsection{Previous work}\label{sub:previous}
The idea of superposing layers of smaller and smaller scales, each of which amplifies the next one, comes from the work of C\'ordoba, Mart\'inez-Zoroa and their collaborators~\cite{JoseAntonio1, CFM, Andres1, Andres2, CMZ, CordobaMartinezZoroaBlowup, CordobaMartinezZoroaZhengBlowup}. It led, among other results, to the construction of singularities for the incompressible porous media (IPM) equation with a smooth source \cite{CMZ}; we refer to \cite{CFM} for an introduction to the method. Recently, Alp\"oge and Buckmaster carried this idea over to forces that are $C^\infty$ in space and time, for the Boussinesq \cite{ABbous} and Euler \cite{ABeuler} equations and, in collaboration with Coiculescu, for the IPM equation \cite{ABC}. Singularities of solutions without forcing have since been announced for the IPM equation \cite{Zheng,Dai}, for the Euler equations on $\T^3$ \cite{ABCeuler} and on $\R^3$ \cite{OpenAI}, and for the surface quasi-geostrophic (SQG) equation \cite{Silvestre}.

For the ideal MHD equations in $\R^3$, Dai and Yang \cite{DY} have announced an axisymmetric solution that blows up in finite time, with zero initial velocity and a toroidal magnetic field. Their mechanism has no planar analogue, because in dimension two a field perpendicular to the plane only contributes to the pressure. In the planar case, Pouquet \cite{Pouquet} obtained a singularity in finite time already in 1978, but for a closure model. The available evidence for the unforced equations themselves points in the opposite direction. The asymptotic analysis of Sulem, Frisch, Pouquet and Meneguzzi \cite{SFPM} suggests that the current sheets that form near neutral points of the magnetic field flatten exponentially for all times, without a singularity; and there are theorems which show that, as long as the velocity is controlled, simple scenarios cannot produce singularities: C\'ordoba and Marliani \cite{CM} studied the closing of the angle at a hyperbolic neutral point, and C\'ordoba and Fefferman \cite{CF} the formation of sharp fronts, in a family of two-dimensional equations that includes ideal MHD. The scenario of the present paper is different, because the scales accumulate at a point, which is an elliptic point of the flow. We are not aware of any previous proof of the formation of singularities for the system \eqref{eq:mhd}.

One ingredient of our construction is borrowed from \cite{Silvestre}, namely the idea of perturbing a shear flow with a wave whose length is very close to the end of the unstable band, so that the wave grows slowly but moves particles fast. In the SQG equation a thin strip already generates large velocities by itself. This does not happen in MHD, and here the shear has to be produced with the help of the magnetic field.

\subsection{Ideas of the proof}\label{sub:mechanism}
We write $u=\np\varphi$ and $B=\np\psi$, where $\np=(-\partial_2,\partial_1)$. The solution is a cascade of layers concentrated near the origin. At each step of the cascade, the flow constructed so far acts as a \emph{pump}: at the scale $L^{-1}$ it has no magnetic field, its vorticity is constant, and it rotates around an elongated elliptic point at the origin, with a very large ratio of axes. The next layer lives at the scale $\lambda^{-1}=L^{-Q}$. It has to satisfy two requirements. First, for the forces to be $C^\infty$, it must be born with an amplitude $\lambda^{-K}$ with $K$ arbitrary. Second, at the end of its evolution it must be a pump itself, at the scale $\lambda^{-1}$, so that the construction can be iterated. The precise statement of a single step of the cascade is Proposition~\ref{prop:step}. We now explain how the layer is constructed, starting with a simpler approach that fails.

\subsubsection*{Cascades of plane waves}
Near a point where the background flow is linear, $u=D(t)x$, a plane wave $\varphi=v\cos(\zeta\cdot x)$, $\psi=\Theta\sin(\zeta\cdot x)$ is an exact solution if $\dot\zeta=-D^{T}\zeta$ and if $v|\zeta|^2$ and $\Theta$ are constant. Near that point, its velocity acts on smaller scales as a shear in Lagrangian coordinates, at a rate proportional to $v(t)$, and its magnetic field is uniform, and constant in the same coordinates. Around an elliptic point $|\zeta|$ is bounded below, so $v$ is bounded and the total shear grows at most linearly in time. Near a hyperbolic point $v$ can grow exponentially, but only while $|\zeta|$ decreases, that is, while the wave loses its small scale. In both cases the amplitudes $v|\zeta|^2$ of the vorticity and $\Theta$ of the magnetic potential do not change, whereas a layer that is born with amplitude $\lambda^{-K}$, with $K$ arbitrary, needs exponential growth. Superpositions of two waves with different directions do produce elliptic or hyperbolic points, but they interact non-linearly, and in general the interaction destroys the pattern while it grows. A large Alfv\'en wave $u=B$ is not a good pump either: to leading order for short waves, a perturbation of $u-B$ is carried by the flow with a constant amplitude.

Our layers are therefore not plane waves, and each of them is built in three phases, which are illustrated in Figure~\ref{fig:mechanism}.

\subsubsection*{Phase I: magneto-elliptic amplification}
In coordinates that move with the background flow, the new layer is a function of a single fast phase $\theta=\lambda y_1$. If $A$ and $\Phi$ are the profiles of the magnetic potential and of the stream function, the leading-order system is
\begin{equation}\label{eq:reduced}
\partial_tA=\sigma\,\dth\Phi,\qquad \partial_t(\kappa\Phi)=\sigma\kappa\,\dth A .
\end{equation}
Here $\kappa(t)=|\nabla y_1|^2$ oscillates between very different values, because the flow rotates along elongated ellipses, and $\sigma(t)$ measures a weak uniform magnetic field, of size $\sigma/\lambda$ up to powers of $L$, which we are free to choose. If $\sigma=0$, both $A$ and $\kappa\Phi$ are conserved. Hence, if the energy is in $\Phi$ while $\kappa$ decreases, $\Phi$ is multiplied by the ratio of the values of $\kappa$; and if it is in $A$ while $\kappa$ increases, nothing is lost. During a short pulse of $\sigma$ the functions $\Phi+A$ and $\Phi-A$ are translated in opposite directions. If the profiles change sign when $\theta$ is translated by half a period, a pulse whose area is a quarter of the period \emph{exchanges $A$ and $\Phi$ exactly}, up to a translation. We place one such pulse near each extremum of $\kappa$. In this way the amplitude is multiplied, each time that $\zeta=\nabla y_1$ turns by half a circle, by a factor of the order of the square of the ratio of axes, and a bounded number of half turns is enough to go from $\lambda^{-K}$ to size one.

\subsubsection*{Phase II: collision of Alfv\'en packets}
The last pulse has half the area of the others. Just before it, the layer is purely magnetic and consists of packets separated by a quarter of a period. The pulse splits each of them into two halves that travel in opposite directions, and when it ends the halves of consecutive packets overlap. Near $\theta=0$ they carry opposite magnetic fields and equal velocities: the magnetic field cancels \emph{exactly} in a wide region and leaves there a purely hydrodynamic shear layer, whose vorticity $\Gamma$ is huge and whose profile can be prescribed. We choose a profile with constant vorticity near the centre.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  declare function={
    kap(\t)=cos(180*\t)^2+0.04*sin(180*\t)^2;                
    s(\x)=min(1,max(0,abs(\x)-2));
    Uz(\x)=(\x<0?-1:1)*(min(abs(\x),2)+s(\x)-s(\x)^3+s(\x)^4/2);  
    ang(\x,\c)=acos(max(-1,min(1,(\x*\x/2-\c)/(0.2960*cosh(0.2564*\x)))))/57.29578; 
  }]
\begin{groupplot}[
  group style={group size=3 by 1,horizontal sep=1.42cm},
  width=5.35cm,height=5.4cm,
  axis lines=left,axis line style={-,gray},
  tick style={gray},tick label style={font=\footnotesize},xticklabel style={text height=1.4ex,text depth=.4ex},
  label style={font=\small},title style={font=\small,at={(0,1.09)},anchor=south west},
  every axis plot/.append style={line width=1pt,line cap=round},
  legend style={draw=none,fill=none,font=\footnotesize,legend cell align=left,inner sep=1pt}]
\nextgroupplot[title={(a) Amplification},ymode=log,xmin=0,xmax=3.05,ymin=3e-5,ymax=4,
  xlabel={half turns of the pump},ylabel={amplitude (final $=1$)},xtick={0,1,2,3},
  legend pos=south east]
\pgfplotsinvokeforeach{0.5,1,...,3}{\draw[gray!35,line width=.4pt] (axis cs:#1,3e-5)--(axis cs:#1,4);}
\addplot[mhdblue,domain=0:0.5,samples=60]{0.000064/kap(x)};\addlegendentry{$\sup|\Phi|$}
\addplot[mhdorange] coordinates{(0.5,0.0016)(1,0.0016)};\addlegendentry{$\sup|A|$}
\addplot[mhdblue,domain=1:1.5,samples=60]{0.0016/kap(x)};
\addplot[mhdorange] coordinates{(1.5,0.04)(2,0.04)};
\addplot[mhdblue,domain=2:2.5,samples=60]{0.04/kap(x)};
\addplot[mhdorange] coordinates{(2.5,1)(3,1)};
\nextgroupplot[title={(b) End of the collision},xmin=-1,xmax=7,ymin=-4,ymax=4,
  xlabel={fast phase $\theta$},xtick={0,2,4,6},xticklabels={$0$,$2L$,$4L$,$6L$},
  legend columns=2,legend style={at={(0.5,1.0)},anchor=south,column sep=3pt}]
\fill[gray!18] (axis cs:-1,-4) rectangle (axis cs:-0.9,4);
\pgfplotsinvokeforeach{1,3,5}{\fill[gray!18] (axis cs:#1-0.1,-4) rectangle (axis cs:#1+0.1,4);}
\fill[gray!18] (axis cs:6.9,-4) rectangle (axis cs:7,4);
\fill[mhdblue!8] (axis cs:-0.9,-4) rectangle (axis cs:0.9,4);
\addplot[mhdblue,domain=-0.9:0.9,samples=91]{Uz(10*x)};\addlegendentry{velocity $\dth\Phi$}
\addplot[mhdorange,domain=1.1:2.9,samples=91]{Uz(10*(x-2))};\addlegendentry{field $\dth A$}
\addplot[mhdblue,domain=3.1:4.9,samples=91]{-Uz(10*(x-4))};
\addplot[mhdorange,domain=5.1:6.9,samples=91]{-Uz(10*(x-6))};
\addplot[mhdorange] coordinates{(-0.9,0)(0.9,0)};
\addplot[mhdorange] coordinates{(3.1,0)(4.9,0)};
\addplot[mhdblue] coordinates{(1.1,0)(2.9,0)};
\addplot[mhdblue] coordinates{(5.1,0)(6.9,0)};
\nextgroupplot[title={(c) New pump},xmin=-3.1416,xmax=3.1416,ymin=-2,ymax=2,
  xlabel={phase along the layer $\vartheta$},ylabel={$\theta$},ylabel style={yshift=-6pt},
  xtick={-3.1416,0,3.1416},xticklabels={$-\pi$,$0$,$\pi$},ytick={-2,-1,0,1,2}]
\closedline{-0.26048}{0.26917}
\closedline{-0.14800}{0.54944}
\closedline{0.02960}{0.81497}
\addplot[black!65,domain=-1.0989:1.0989,samples=121] ({ang(x,0.2960)},{x});
\addplot[black!65,domain=-1.0989:1.0989,samples=121] ({-ang(x,0.2960)},{x});
\openline{0.6}{0.77224}{1.35201}
\openline{1.0}{1.17513}{1.62610}
\openline{1.5}{1.53670}{1.91436}
\fill[mhdblue] (axis cs:0,0) circle[radius=1.7pt];
\end{groupplot}
\end{tikzpicture}
\caption{The three phases in the reduced model ($\kappa$ oscillating between $1$ and $d=0.04$, three half turns, instantaneous pulses, period $8L$ with $L=10$). (a)~Growth of the amplitudes; the vertical lines mark the extrema of $\kappa$, where the pulses are applied. Each pulse exchanges the roles of $A$ and $\Phi$; only the non-zero one is drawn. (b)~Profiles of the velocity $\dth\Phi$ and of the magnetic field $\dth A$ at the end of the last pulse. In the central cell (shaded blue) the magnetic field vanishes and the velocity is a shear flow, linear near $\theta=0$; the grey bands between cells are cut-off zones, where the profiles are not drawn. (c)~Streamlines after adding the nearly marginal wave, with an elliptic point at the origin. The amplitude is exaggerated ($r=\frac12$), and the wave is drawn in the limit $\mu\to0$, with the constants of Remark~\ref{rem:constants}.}
\label{fig:mechanism}
\end{figure}

\subsubsection*{Phase III: nearly marginal Kelvin--Helmholtz instability}
We perturb the shear flow with a wave along it, whose wavenumber is just below the critical value. The wave grows at rate $h\Gamma$, with $h\ll1$, up to an amplitude $r$ with $h^2\ll r\ll h^{3/2}$ (see Remark~\ref{rem:rh}). A new elliptic point appears at the origin, whose rotation rate, of the order of $\sqrt r\,\Gamma$, is much larger than the rate $h\Gamma$ at which the wave changes. This elliptic point is the pump of the next step of the cascade: it rotates many times before it is deformed. The constant vorticity at the centre is essential here. The critical layer of the wave falls inside the region where there is nothing to mix, and as a consequence the expansion in powers of $r$ is regular.

\subsubsection*{Scales and error terms}
The rotation rates increase with every step of the cascade, and the times form a convergent series. In the construction of a single layer we use three scales $L\ll\Lambda\ll\lambda$, where $\Lambda$ is a large power of $L$ and $\lambda$ is a large power of $\Lambda$; the layer occupies a region of size $\Lambda^{-1}$ and oscillates at the scale $\lambda^{-1}$. The linear part of the background flow is removed exactly by a matrix that depends on time, and its non-linear part by a finite number of Picard iterations. Every error that oscillates fast is then corrected to an order as high as we wish: each correction gains a factor $\Lambda^{-1}$, and the number of corrections depends only on the number $k$ of derivatives of the forces that we want to control. What is left, together with the terms that vary only at a slow scale, has small $C^k$ norm and is included in the forces. At the end, the stream function of the new layer is mollified at a scale slightly smaller than $\lambda^{-1}$, which gives bounds for all its derivatives with constants that do not depend on the pump.

Some points of this scheme leave little room for changes. The magnetic field has to vanish \emph{exactly} in the core of the new pump, since otherwise the next layer would be governed by different equations. The vorticity has to be exactly constant there: this is part of the definition of a pump, it removes the singularity of the critical layer, and it makes the non-linear interactions of the last phase vanish outside a narrow part of the layer. The amplification in the first phase takes a number of steps that depends on the pump only through the parameter that measures its ellipticity, but no factor may be lost in each step, not even a power of $L$; this is the reason for the weights of Section~\ref{sub:pulses}. Finally, the average in $\theta$ of the non-linear terms has to be smaller than a direct count of powers suggests, because otherwise the slow part of the stream function would not be small; this is the content of Lemma~\ref{lem:averages}.

\subsection{The role of the forces and open problems}\label{sub:forces}
The forces have three tasks. They introduce the seeds of each layer, with an amplitude that is as high a power of $\lambda^{-1}$ as we wish; they create the pulses of uniform magnetic field, of amplitude $\sigma/\lambda$ (up to powers of $L$) and slow spatial scale; and they absorb residuals with small $C^k$ norm. The second task uses the force $g$ of the induction equation, and we do not know how to dispense with it. Indeed, if $g=0$ then the magnetic field is frozen into the fluid. At the origin, which is a stagnation point of the flow, it satisfies $\partial_tB=D(t)B$ with $D=\nabla u(t,0)$: it can be stretched, but it cannot be switched on and off. One may think of replacing the pulses by a weak magnetic field which is present near the origin from the beginning. In the moving coordinates of Section~\ref{sub:moving} such a field is constant up to small errors, so $\sigma$ would be a constant in \eqref{eq:reduced}. The layer can still be amplified in this way, by a parametric resonance between $\sigma$ and the oscillations of $\kappa$, but the exact exchange of $A$ and $\Phi$ is lost, and at the end the field would have to disappear from the core of the new pump. We do not know whether this can be organised in a way compatible with the cascade.

The problem without any force is also open. In that case one would have to replace the residuals by exact solutions, with a stability argument at each step and a choice of the parameters by a fixed point argument, and the pulses are again the main obstacle.

Our proof neither needs nor shows that the solution is stable. If anything, there are reasons to expect the opposite: the cut-off zones between the cells of Figure~\ref{fig:mechanism}(b) are intense shear layers, the third phase uses an instability, and the forces are tuned to this particular solution. We have not tried to optimise the construction either. The scales of the cascade grow like $L_{n+1}=L_n^{Q(k_n)}$ with $Q(k)\to\infty$, and the numerical values of the parameters in Section~\ref{sec:param} were chosen to make the verification simple.

\subsection{Organisation of the paper}\label{sub:organisation}
In Section~\ref{sec:pumps} we define pumps, state the one-step proposition (Proposition~\ref{prop:step}) and deduce Theorems~\ref{thm:main} and~\ref{thm:data} from it. The proof of Proposition~\ref{prop:step} occupies Sections~\ref{sec:param}--\ref{sec:assembly}, and is outlined in Section~\ref{sub:plan}. Phases~I and~II form the \emph{first stage} of the construction of a layer, which is carried out in Section~\ref{sec:stage1}, and Phase~III is the \emph{second stage}, carried out in Section~\ref{sec:stage2}. The proof consists to a large extent of comparisons between powers of a single large parameter $\Lambda$. They are all explained where they are used, and Appendix~\ref{sec:exponents} collects them in a table. Appendix~\ref{sec:notation} contains an index of notation.

\subsection{Notation}\label{sub:notation}
We use $\br ab=\partial_1a\,\partial_2b-\partial_2a\,\partial_1b$ for the Poisson bracket, and $\np=(-\partial_2,\partial_1)$. We write $(\nabla u)_{ab}=\partial_bu_a$. We denote by $B_\rho$ the closed ball of radius $\rho$ centred at the origin of $\R^2$; there is no risk of confusion with the magnetic field $B$. A function on $\R\times\R^2$ which vanishes for $|x|>1$ is identified with a function on $\R\times\T^2$ by periodisation. The derivatives $\partial_t^i\partial_x^\alpha$ have \emph{order} $i+|\alpha|$. The letter $C$ denotes constants that may change from line to line, and we say what they depend on when it matters. Repeated indices $a,b,\dots\in\{1,2\}$ are summed.

\section{The one-step proposition and the proof of the main theorems}\label{sec:pumps}

In this section we define the flows that act as pumps, we state the proposition that describes a single step of the cascade, and we deduce Theorems~\ref{thm:main} and~\ref{thm:data} from it.

\subsection{Stream functions}\label{sub:stream}
Given $C^\infty$ functions $\varphi,\psi$ of $(t,x)$ we define
\begin{equation}\label{eq:FG}
F[\varphi,\psi]=\partial_t\Delta\varphi+\br{\varphi}{\Delta\varphi}-\br{\psi}{\Delta\psi},\qquad
G[\varphi,\psi]=\partial_t\psi+\br{\varphi}{\psi}.
\end{equation}
If $u=\np\varphi$ and $B=\np\psi$, the vorticity is $\Delta\varphi$, the current is $\Delta\psi$, and $F$ and $G$ are the forces in the equations for the vorticity and for the magnetic potential $\psi$. The following lemma makes this precise.

\begin{lemma}\label{lem:FG}
Let $I\subset\R$ be an open interval, let $\varphi,\psi\in C^\infty(I\times\T^2)$, and let $u=\np\varphi$, $B=\np\psi$, $f=\np\Delta^{-1}F[\varphi,\psi]$ and $g=\np G[\varphi,\psi]$. Then $(u,B)$ solves \eqref{eq:mhd} on $I\times\T^2$ with forces $f,g$ and some pressure $p\in C^\infty(I\times\T^2)$. The forces are $C^\infty$, divergence free, and have zero mean.
\end{lemma}
\begin{proof}
For a scalar function $a$ we have $u\cdot\nabla a=\br\varphi a$ and $B\cdot\nabla a=\br\psi a$. Since $u$ and $B$ are divergence free, it follows that
\[
\curl(u\cdot\nabla u)=\br\varphi{\Delta\varphi},\qquad \curl(B\cdot\nabla B)=\br\psi{\Delta\psi},\qquad u\cdot\nabla B-B\cdot\nabla u=\np\br\varphi\psi .
\]
The last identity gives the second equation of \eqref{eq:mhd}. The function $F=F[\varphi,\psi]$ has zero mean on $\T^2$, because $\Delta\varphi$ has zero mean and brackets are divergences. So $\Delta^{-1}F$ is well defined, as the solution with zero mean, and $\curl f=F$. Consequently the field $\partial_tu+u\cdot\nabla u-B\cdot\nabla B-f$ has zero curl. It also has zero mean, because $u$ and $f$ are perpendicular gradients of periodic functions and $u\cdot\nabla u-B\cdot\nabla B=\dv(u\otimes u-B\otimes B)$. Hence it is the gradient of a smooth periodic function, which we call $-p$, and this is the first equation.
\end{proof}

\subsection{Pumps}\label{sub:pumps}
From now on, and until the end of the proof of Theorem~\ref{thm:main}, all functions are defined on $\R\times\R^2$. If $u=\np\varphi$, then $\nabla u(t,0)$ is the matrix with rows $(-\partial_1\partial_2\varphi,-\partial_2^2\varphi)$ and $(\partial_1^2\varphi,\partial_1\partial_2\varphi)$, evaluated at $(t,0)$. It has zero trace, and can be written in the form \eqref{eq:D} below.

\begin{definition}[Pump]\label{def:pump}
Let $L\ge2$, $c\in(0,1]$, $M\ge0$, $m\in\N$ and $I=[t_0,t_1]$, $t_0<t_1$. A pair $(\varphi,\psi)$ of $C^\infty$ functions on $\R\times\R^2$ is a \emph{pump of type $(L;c,M,m)$ on $I$} if:
\begin{enumerate}[label=(B\arabic*),start=0]
\item $\varphi(t,-x)=\varphi(t,x)$ and $\psi(t,-x)=-\psi(t,x)$.
\item On $I\times B_{1/L}$ we have $\psi=0$ and $\Delta\varphi=w$, where $w\ge0$ is a constant.
\item $|\partial_t^i\partial_x^\alpha\varphi|\le L^{2(i+|\alpha|)}$ on $I\times B_{1/L}$ if $|\alpha|\ge1$ and $i+|\alpha|\le m$.
\item There is a constant $\Omega\in(0,L]$ such that the matrix $D(t)=\nabla u(t,0)$, $u=\np\varphi$, is
\begin{equation}\label{eq:D}
D=\Omega\begin{pmatrix}\epsilon_1&-d\\ 1+\epsilon_2&-\epsilon_1\end{pmatrix},
\end{equation}
where $d,\epsilon_1,\epsilon_2$ are functions of time that satisfy, on $I$,
\[
L^{-1}\le d\le L^{-c},\qquad |\epsilon_1|\le\tfrac{\sqrt d}{100},\qquad |\epsilon_2|\le\tfrac1{100},\qquad |d'|\le\tfrac{\Omega d^{3/2}}{100}.
\]
\item $\Omega\sqrt d\ge1$ on $I$, and $\int_I\Omega\sqrt{d}\dd t\ge M$.
\end{enumerate}
\end{definition}

If $\epsilon_1=\epsilon_2=0$ and $d$ is constant, the particles of the flow $x'=Dx$ move along ellipses whose ratio of axes is $d^{-1/2}$, and their phase advances at the constant rate $\Omega\sqrt d$. Condition (B4) therefore asks for enough time for many turns, and the bounds in (B3) say that the rotation changes little during one turn. Observe that the long axis of the ellipses is always the $x_2$ axis, approximately.

\subsection{The one-step proposition}\label{sub:onestep}
The following proposition describes a single step of the cascade: a pump at the scale $L^{-1}$ can be used to create a new pump at the much smaller scale $\lambda^{-1}$, at the cost of forces that are small in $C^k$.

\begin{proposition}[One step]\label{prop:step}
For every integer $k\ge 2$ there are an integer $Q\ge k$ and a number $c'\in(0,1]$ and, for every $c\in(0,1]$, there are constants $M\ge0$ and $L_*\ge2$, an integer $m$ and constants $A_1,A_2,\dots$, all of them depending only on $k$ and $c$, with the following property. Let $(\varphi,\psi)$ be a pump of type $(L;c,M,m)$ on $[t_0,t_1]$ with $L\ge L_*$, and let $\lambda=L^{Q}$. There exist times $t_0<t_0'<t_1'\le t_1$, with $t_1'-t_0'\le L^{-1}$, and $C^\infty$ functions $\tilde\varphi,\tilde\psi$ on $\R\times\R^2$, supported in $(t_0,\infty)\times B_{1/(4L)}$, $\tilde\varphi$ even and $\tilde\psi$ odd in $x$, such that:
\begin{enumerate}[label=(\alph*)]
\item \textup{(Forces)} The functions $\fF=F[\varphi+\tilde\varphi,\psi+\tilde\psi]-F[\varphi,\psi]$ and $\fG=G[\varphi+\tilde\varphi,\psi+\tilde\psi]-G[\varphi,\psi]$ satisfy $|\partial_t^i\partial_x^\alpha\fF|+|\partial_t^i\partial_x^\alpha\fG|\le L^{-1}$ for $t\le t_1'$ and $i+|\alpha|\le k$.
\item \textup{(Size)} For $t\le t_1'$ and $j=i+|\alpha|\ge1$,
\[
|\partial_t^i\partial_x^\alpha\tilde\varphi|\le A_j\,\lambda^{(1+\frac1k)j-2+\frac1k},
\]
and the same bound holds for $\tilde\psi$ if $j\le2$.
\item \textup{(New pump)} On $[t_0',t_1']\times B_{1/\lambda}$ we have $\tilde\psi=0$, and $\Delta\tilde\varphi$ is a constant, larger than $L$. Moreover $\varphi+\tilde\varphi$ satisfies \textup{(B3)} and \textup{(B4)} on $[t_0',t_1']$ with $(L;c,M)$ replaced by $(\lambda;c',L)$.
\item \textup{(Current)} For every $t\in[t_0',t_1']$ there is a point $x$ with $|x|>\frac1\lambda$ where $|\Delta\tilde\psi(t,x)|\ge L$.
\end{enumerate}
\end{proposition}

The order of the quantifiers is crucial for the induction below: $Q$ and $c'$ depend only on $k$, and the other constants depend only on $(k,c)$, never on the pump. Note also that the number of turns of the new pump, measured by $\int\Omega\sqrt d$, is at least $L$, and hence as large as we wish.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sub:cascade}
In this subsection we assume Proposition~\ref{prop:step}. We construct inductively a sequence of pumps $(\varphi_n,\psi_n)$, at scales $L_n^{-1}$ which decrease to zero, and we obtain the solution as its limit.

\para{The initial pump}
Let $\chi\in C_c^\infty(\R^2)$ be radial, with values in $[0,1]$, equal to $1$ on $B_{1/2}$ and supported in $B_1$, and let $\eta\in C_c^\infty(\R)$ with $\eta=0$ on $(-\infty,\frac12]$ and $\eta=1$ on $[\frac34,\frac52]$. For $L_0\ge2$ we set
\[
\varphi_0(t,x)=\tfrac12\eta(t)\,L_0^{1/2}\big(x_1^2+L_0^{-1/4}x_2^2\big)\chi(x),\qquad\psi_0=0.
\]
There are constants $A^0_j\ge1$, which do not depend on $L_0$, such that $|\partial_t^i\partial_x^\alpha\varphi_0|\le A^0_{i+|\alpha|}L_0$. Given $M$ and $m$, if $L_0$ is large depending on them, this pair is a pump of type $(L_0;\frac14,M,m)$ on $I_0=[1,2]$. Indeed, (B0) is clear; in $I_0\times B_{1/L_0}$ we have $\Delta\varphi_0=L_0^{1/2}(1+L_0^{-1/4})$; if $L_0\ge A_j^0$ for $j\le m$, then $A^0_jL_0\le L_0^{2}\le L_0^{2j}$ for $1\le j\le m$, which is (B2); and (B3), (B4) hold with $\Omega=L_0^{1/2}$, $d=L_0^{-1/4}$ and $\epsilon_1=\epsilon_2=0$, because $\Omega\sqrt d=L_0^{3/8}$.

\para{Choice of the constants}
For $k\ge2$ let $Q(k)$ and $c'(k)$ be the numbers given by Proposition~\ref{prop:step}, and let $M(k,c)$, $L_*(k,c)$, $m(k,c)$ and $A_j(k,c)$ be the other constants. We put $\mathcal C_k=\{\frac14,c'(2),\dots,c'(k)\}$; the parameter $c$ will only take values in these finite sets. For $j\ge1$ we set
\[
\mathsf B_j(k)=A^0_j+\sum_{2\le k'\le k}\ \sum_{c\in\mathcal C_{k'}}A_j(k',c),\qquad m_k=\max_{c\in\mathcal C_k}m(k,c),
\]
and we choose numbers $\bar L_k\ge2$ such that
\begin{equation}\label{eq:thresholds}
\bar L_k\ \ge\ L_*(k,c),\ M(k,c)\quad(c\in\mathcal C_k),\qquad \bar L_k\ge 2\,\mathsf B_j(k)\quad(1\le j\le \max(m_k,2)).
\end{equation}
The numbers $\mathsf B_j(k)$ do not decrease with $k$, and $\mathcal C_k\subset\mathcal C_{k+1}$.

\para{The induction}
In step $n$ we have a pair $(\varphi_n,\psi_n)$ and parameters $k_n\ge2$, $c_n\in\mathcal C_{k_n}$, $L_n\ge\bar L_{k_n}$ such that $(\varphi_n,\psi_n)$ is a pump of type $(L_n;c_n,M(k_n,c_n),m(k_n,c_n))$ on an interval $I_n=[b_n,e_n]$, and
\begin{equation}\label{eq:DB}
|\partial_t^i\partial_x^\alpha\varphi_n|\le2\,\mathsf B_j(k_n)\,L_n^{2j-1}\qquad(t\le e_n,\ j=i+|\alpha|\ge1).
\end{equation}
We start with $k_0=2$, $c_0=\frac14$, $I_0=[1,2]$ and $L_0\geq\bar L_2$ large. To go from step $n$ to step $n+1$, we apply Proposition~\ref{prop:step} to $(\varphi_n,\psi_n)$ with $k=k_n$ and $c=c_n$, and we set
\[
\varphi_{n+1}=\varphi_n+\tilde\varphi,\quad\psi_{n+1}=\psi_n+\tilde\psi,\quad L_{n+1}=L_n^{Q(k_n)},\quad I_{n+1}=[t_0',t_1'],\quad c_{n+1}=c'(k_n).
\]
We take $k_{n+1}=k_n+1$ if $L_n\ge\bar L_{k_n+1}$, and $k_{n+1}=k_n$ otherwise. In both cases $L_n\ge\bar L_{k_{n+1}}$ and $c_{n+1}\in\mathcal C_{k_n}\subset\mathcal C_{k_{n+1}}$. Since $Q(k_n)\ge k_n\ge2$, we have $L_{n+1}\ge L_n^2\ge4$, and in particular $L_{n+1}\ge\bar L_{k_{n+1}}$.

Let us check that the induction hypotheses hold for $n+1$. By part (b) of the proposition and $k_n\ge2$, the new layer satisfies $|\partial_t^i\partial_x^\alpha\tilde\varphi|\le A_jL_{n+1}^{\frac32(j-1)}$ for $t\le e_{n+1}$, with $A_j\le\mathsf B_j(k_n)$. For $j\ge1$ we have
\[
2\mathsf B_jL_n^{2j-1}+\mathsf B_jL_{n+1}^{\frac32(j-1)}\le\mathsf B_jL_{n+1}^{2j-1}+\mathsf B_jL_{n+1}^{2j-1},
\]
because $L_{n+1}^{2j-1}\ge L_n^{2j-1}L_n^{2j-1}\ge2L_n^{2j-1}$; therefore \eqref{eq:DB} holds for $n+1$. For $j\le m_{k_{n+1}}$ its right-hand side is at most $L_{n+1}^{2j}$, because $2\mathsf B_j(k_{n+1})\le\bar L_{k_{n+1}}\le L_{n+1}$; this is (B2). Property (B0) is clear. Property (B1) follows from (B1) for step $n$ and from part (c) of the proposition: on $I_{n+1}\times B_{1/L_{n+1}}$ the vorticity is a constant $w_{n+1}=w_n+\Delta\tilde\varphi\ge L_n$. Finally, part (c) also gives (B3) and (B4), because the new number of turns is at least $L_n\ge\bar L_{k_{n+1}}\ge M(k_{n+1},c_{n+1})$.

Since $L_{n+1}\ge L_n^2$, we have $L_n\to\infty$, and therefore $k_n\to\infty$.

\para{Passage to the limit}
The intervals $I_n$ are nested and $|I_{n+1}|\le L_n^{-1}$. Let $T=\sup b_n=\inf e_n\in[1,2]$. The layer added in step $n$ vanishes for $t\le b_n$, and $b_n<b_{n+1}$. Consequently $\varphi=\lim\varphi_n$ and $\psi=\lim\psi_n$ are equal to $\varphi_n,\psi_n$ for $t\le b_n$, and they are $C^\infty$ for $t<T$. For $t<T$ the corresponding functions \eqref{eq:FG} are
\[
F=F[\varphi_0,0]+\sum_{n\ge0}\fF_n,\qquad G=G[\varphi_0,0]+\sum_{n\ge0}\fG_n ,
\]
where $\fF_n$ and $\fG_n$ are the functions of part (a) of the proposition in step $n$. Each of them is $C^\infty$ on $\R\times\T^2$ and vanishes for $t\le b_n$, and by (a) its derivatives of order at most $k_n$ are bounded by $L_n^{-1}$ for $t\le T\le e_{n+1}$. Fix an order of derivation. Since $k_n\to\infty$, it is at most $k_n$ for all but a finite number of values of $n$, and since $\sum L_n^{-1}<\infty$, the corresponding derivatives of the two series converge uniformly on $(-\infty,T]\times\T^2$. Hence the sums extend to functions $F,G\in C^\infty((-\infty,T]\times\T^2)$. Lemma~\ref{lem:FG}, applied for $t<T$, gives the equations \eqref{eq:mhd} with the forces $f=\np\Delta^{-1}F$ and $g=\np G$. These are $C^\infty$ up to $t=T$, because $\Delta^{-1}$ commutes with derivatives and is bounded in the supremum norm on functions with zero mean. All these functions vanish for $t<\frac12$, so the initial data are zero.

\para{Blow-up}
Let $t\in[b_{n+1},T)$, and note that the layers added after the one of step $n$ vanish for $|x|>\frac1{4L_{n+1}}$. At the points with $\frac1{4L_{n+1}}<|x|\le\frac1{L_{n+1}}$ we have $\omega=\Delta\varphi_{n+1}=w_{n+1}\ge L_n$. By part (d) there is a point $x$ with $|x|>\frac1{L_{n+1}}$ at which $|\Delta\tilde\psi|\ge L_n$. This point lies in $B_{1/(4L_n)}$, so $\psi_n=0$ near it, and the later layers vanish near it too. Hence $\|\omega(t)\|_{L^\infty},\|j(t)\|_{L^\infty}\ge L_n$ for $t\in[b_{n+1},T)$, which proves \eqref{eq:blowup}.

\para{H\"older regularity}
Let $\tilde u$ be the contribution to $u$ of the layer added in step $n$. By part (b) with $j=1,2$ and $\lambda=L_{n+1}$, for $t<T$ we have $|\tilde u|\le CA_1L_{n+1}^{-1+2/k_n}$ and $|\nabla\tilde u|\le CA_2L_{n+1}^{3/k_n}$, and the same holds for $B$. Since $|a(x)-a(y)|\le(2\sup|a|)^{1-\alpha}(\sup|\nabla a|\,|x-y|)^\alpha$ for every function $a$, the $C^\alpha$ norm of the layer is at most
\[
C(A_1+A_2)\,L_{n+1}^{-(1-\alpha)+3/k_n},\qquad A_1+A_2\le L_n=L_{n+1}^{1/Q(k_n)}\le L_{n+1}^{1/k_n}.
\]
Since $k_n\to\infty$ and $L_n\geq 2^{2^n}$, the sum over $n$ converges for every $\alpha<1$.

\para{Uniqueness}
Let $(u,B)$ and $(u^\ast,B^\ast)$ be two $C^1$ solutions on $[0,T')$ with the same data and forces, and pressures $p,p^\ast$. We put $v=u-u^\ast$, $b=B-B^\ast$ and $\mathsf e=\frac12(|v|^2+|b|^2)$. Subtracting the equations we get
\begin{align*}
\partial_tv+u\cdot\nabla v+v\cdot\nabla u^\ast+\nabla(p-p^\ast)&=B\cdot\nabla b+b\cdot\nabla B^\ast,\\
\partial_tb+u\cdot\nabla b+v\cdot\nabla B^\ast&=B\cdot\nabla v+b\cdot\nabla u^\ast .
\end{align*}
We multiply by $v$ and $b$ and add. Since $v\cdot(B\cdot\nabla b)+b\cdot(B\cdot\nabla v)=B\cdot\nabla(v\cdot b)$ and all the fields are divergence free,
\[
\partial_t\mathsf e+\dv\big(\mathsf e\,u+(p-p^\ast)v-(v\cdot b)B\big)=v\cdot(b\cdot\nabla B^\ast)-v\cdot(v\cdot\nabla u^\ast)+b\cdot(b\cdot\nabla u^\ast)-b\cdot(v\cdot\nabla B^\ast),
\]
and the right-hand side is at most $C(\|\nabla u^\ast\|_{L^\infty}+\|\nabla B^\ast\|_{L^\infty})\,\mathsf e$. We integrate over $\T^2$, where the divergence disappears because $p-p^\ast$ is periodic, and we use Gronwall's lemma on $[0,T'']$ for each $T''<T'$, where the norms are bounded. We get $\mathsf e=0$. This ends the proof of Theorem~\ref{thm:main}.\qed

\subsection{Proof of Theorem~\ref{thm:data}}\label{sub:data}
Let $(u,B)$ be the solution constructed in Section~\ref{sub:cascade}, with pressure $p$ and forces $f,g$, and recall that $u=B=0$ for $t<\frac12$. Let $\eta_*\in C^\infty(\R)$ with $\eta_*=1$ for $t\le\frac18$ and $\eta_*=0$ for $t\ge\frac14$. Given $u_0,B_0$, we put $a=\eta_*u_0$, $b=\eta_*B_0$ and
\[
R=\partial_ta+a\cdot\nabla a-b\cdot\nabla b,\qquad R'=\partial_tb+a\cdot\nabla b-b\cdot\nabla a,\qquad\pi=\Delta^{-1}\dv R .
\]
These functions are $C^\infty$ and vanish for $t\ge\frac14$. At each time one of the pairs $(u,B)$, $(a,b)$ vanishes, so there are no interaction terms, and $(u+a,B+b)$ solves \eqref{eq:mhd} with pressure $p-\pi$ and forces $f+R-\nabla\pi$, $g+R'$. The new forces are $C^\infty$ up to $t=T$. They are divergence free: $\dv(R-\nabla\pi)=0$ by the choice of $\pi$, and $\dv R'=0$ because $a$ and $b$ are divergence free, so that $\partial_i\partial_l(a_lb_i-b_la_i)=0$. For the same reason the quadratic terms are divergences and have zero mean, so the means of $R-\nabla\pi$ and $R'$ are those of $\eta_*'u_0$ and $\eta_*'B_0$. This gives the last statement of the theorem. For $t>\frac14$ the solution has not changed, which gives the blow-up. For $t\le\frac14$ it is smooth and bounded together with all its derivatives, so the H\"older bounds hold, and uniqueness has been proved above for any initial data.\qed

\subsection{Outline of the proof of Proposition~\ref{prop:step}}\label{sub:plan}
The rest of the paper is devoted to the proof of Proposition~\ref{prop:step}: a pump is given, and we have to construct the new layer $(\tilde\varphi,\tilde\psi)$.

In Section~\ref{sec:param} we fix the scales $L\ll\Lambda\ll\lambda$ and introduce a notation, $\cO(\delta)$, which counts the powers of $\Lambda$ and hides those of $L$. In Section~\ref{sec:old} we study the motion of the particles near the origin. This provides the times $\tau_j$ of the pulses, and two functions $Y_1,Y_2$, almost linear, which are almost constant along the trajectories. In Section~\ref{sec:profiles} the layer is written as a function of the fast phase $\theta=\nu Y_1$ and of slow variables; the equations for such functions are \eqref{eq:RA}--\eqref{eq:RZ}.

In Section~\ref{sec:stage1} we construct the layer until the collision of the packets. The result is Proposition~\ref{prop:stage1}: an approximate solution, as accurate as we wish, which at the time $t_B$ is, near the origin, a shear flow without magnetic field. Section~\ref{sec:shear} studies the linear stability of that shear flow, and can be read independently. In Section~\ref{sec:stage2} we add the unstable wave and correct the errors that it produces; the result is Proposition~\ref{prop:stage2}. Finally, in Section~\ref{sec:assembly} we put the pieces together and verify the properties (a)--(d).

\section{Parameters and asymptotic notation}\label{sec:param}

\subsection{The scales}\label{sub:scales}
From now on the integer $k\ge2$ of Proposition~\ref{prop:step} is fixed. We fix the following integers, which depend only on $k$:
\begin{equation}\label{eq:integers}
q=1000(k+2),\qquad R_1=q(k+1),\qquad R_2=q(k+5),\qquad J=q(k+6),\qquad C_0=210 .
\end{equation}
Here $R_1$ is the order to which we shall solve the equations of the layer, $J+1$ is the number of terms in the approximate inverses of the Laplacian, $R_2$ is the order of a mollifier, and $C_0$ is an exponent that will be used for averages. The other parameters are
\begin{equation}\label{eq:scales}
\begin{gathered}
\Lambda=L^{Q_1},\qquad \lambda=\Lambda^{q}=L^{Q},\quad Q=qQ_1,\qquad \nu=\lambda/\Lambda=\Lambda^{q-1},\qquad P=8L,\\
\Gamma=\Lambda^{200},\qquad \mu=\Lambda^{-16},\qquad h=\mu\kappa_0,\qquad r=\Lambda^{-28},\qquad c'=1/q,\\
N=\lceil 2Q_1q^2/c\,\rceil,\qquad M=4N+6 .
\end{gathered}
\end{equation}
Their meaning is explained in Table~\ref{tab:scales}. The integer $Q_1$ will be chosen depending only on $k$, and $N$ is the number of cycles of amplification. The number $\kappa_0=\kappa_0(\mu)$ is a wavenumber that will be determined in Section~\ref{sec:shear}; it converges to a constant $\kappa_c>0$ when $\mu\to0$. The particular exponents in \eqref{eq:scales} are dictated by the table \eqref{eq:exponents} and by the list of inequalities at the end of Section~\ref{sub:newpump}.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Size & Meaning\\
\midrule
$L^{-1}$ & & length scale of the given pump\\
$\Lambda^{-1}$ & $L^{-Q_1}$ & size of the region occupied by the new layer\\
$\lambda^{-1}$ & $\Lambda^{-q}$ & length of its oscillations, and size of the core of the new pump\\
$P$ & $8L$ & period of the profiles in the fast phase $\theta$\\
\addlinespace
$\Gamma$ & $\Lambda^{200}$ & vorticity of the new layer\\
$h$ & $\kappa_0\Lambda^{-16}$ & growth rate of the final instability, in units of $\Gamma$\\
$r$ & $\Lambda^{-28}$ & amplitude of the unstable wave\\
\addlinespace
$\Lambda^{-1}$ & & duration of a pulse of magnetic field\\
$\Lambda^{-180}$ & & duration of the second stage\\
$(h\Gamma)^{-1}$ & $\kappa_0^{-1}\Lambda^{-184}$ & time in which the wave grows by a factor $e$, and lifetime of the new pump\\
$(\Gamma\sqrt d)^{-1}$ & $\sim\Lambda^{-186}$ & time in which the phase of the new pump advances by one radian\\
\bottomrule
\end{tabular}
\medskip
\caption{Scales. The symbol $\sim$ means equality up to powers of $L$.}\label{tab:scales}
\end{table}

The parameters are chosen in this order:
\[
k\ \longrightarrow\ q,R_1,R_2,J\ \longrightarrow\ Q_1\ \longrightarrow\ c\ \longrightarrow\ N,M\ \longrightarrow\ m,\,L_* .
\]
In Proposition~\ref{prop:step} the numbers $Q=qQ_1$ and $c'$ may depend only on $k$, and this is respected.

\subsection{Uniformity with respect to the pump}\label{sub:classes}
We need a precise notation for estimates whose constants do not depend on the pump. A \emph{configuration} is a triple formed by an integer $Q_1\ge20$, a number $c\in(0,1]$ and a pump of type $(L;c,M,m)$ on an interval $[t_0,t_1]$, with $M$ as in \eqref{eq:scales}, and with $L$ so large that $e^{N+1}\le L$. All the objects that follow, and the parameters $\Lambda,\lambda,\Gamma,\dots$, depend on the configuration.

\begin{definition}[Eventually]\label{def:eventually}
A statement about configurations holds \emph{eventually} if there is $\bar Q$ such that, for all $Q_1\ge\bar Q$ and all $c\in(0,1]$, there are $m_0$ and $L_0$ such that the statement is true for all pumps with $m\ge m_0$ and $L\ge L_0$.
\end{definition}

The number $\bar Q$ may depend on $k$, and $m_0,L_0$ may depend on $k,Q_1,c$. We shall use freely the following consequences of the order of the quantifiers.
\begin{enumerate}[label=(E\arabic*)]
\item If each of finitely many statements holds eventually, then eventually all of them hold.
\item For all fixed $n\in\N$ and $C>0$, eventually $L^n\le\Lambda$ and $C\le L$. For every function $C(Q_1,c)$, eventually $C(Q_1,c)\le L$. For instance, constants that depend only on $N$ are eventually at most $L$.
\item For all fixed $n\in\N$ and $C>0$, eventually $e^{-L/C}\le\Lambda^{-n}$.
\end{enumerate}

\begin{definition}[The classes $\cO(\delta)$]\label{def:classes}
Suppose that for each configuration we have a region $\mathcal R$ of some space $\R^l$, a finite set $\mathcal V$ of constant vector fields, a positive function $\delta$ on $\mathcal R$, which we call a \emph{weight}, and a smooth function $F$ on $\mathcal R$, real, complex or with values in a finite-dimensional space. We write $F=\cO(\delta)$ on $\mathcal R$ with respect to $\mathcal V$ if for every finite product $V_1V_2\cdots V_s$, $s\ge0$, of elements of $\mathcal V$ there is an integer $n$ such that, eventually, $|V_1\cdots V_sF|\le L^n\delta$ on $\mathcal R$.
\end{definition}

The number of elements of $\mathcal V$ is always the same, but their coefficients may depend on the configuration. The integer $n$ may depend on $k$, on the family of functions $F$ and on the choice of the fields $V_1,\dots,V_s$, but not on $Q_1$, on $c$ or on the pump. Hence powers of $L$ are not visible in this notation: \emph{only powers of $\Lambda$ are counted, and a factor $\Lambda^{-1}$ absorbs all the losses}. In particular, if $F=\cO(\Lambda^{a-1})$ then eventually $|F|\le\Lambda^a$. By Leibniz' rule $\cO(\delta)\,\cO(\delta')\subset\cO(\delta\delta')$, and $V:\cO(\delta)\to\cO(\delta)$ if $V\in\mathcal V$. If $F=\cO(1)$ and $|F|^{-1}\le L^n$ eventually for some $n$, then $F^{-1}=\cO(1)$.

We say that a linear operator is $\cO(\delta')$ if it maps $\cO(\delta)$ to $\cO(\delta'\delta)$. For a differential operator which is a polynomial in the fields of $\mathcal V$ with coefficients in $\cO(\delta')$, this is true for all weights $\delta$. For the operators below that are not local in one of the variables (averages, primitives and inverses of Laplacians) it is only true for some weights, and we shall say for which ones.

We say that a function is \emph{negligible} on a region if it is $\cO(\Lambda^{-n})$ there for every $n\in\N$. By (E3), a function which is $\cO(e^{-L/C})$ for some constant $C$ is negligible. The product of a negligible function and a function $\cO(\Lambda^n)$ is negligible.

\para{Reduction}
To prove Proposition~\ref{prop:step} it is enough to construct the layer eventually. More precisely, we shall prove that a finite number of statements, which together imply the conclusions (a)--(d), hold eventually, with constants $A_j$ that depend only on $j$ and $k$. Let $\bar Q\ge20$ be the number of Definition~\ref{def:eventually} for all these statements together. It depends only on $k$, and we fix $Q_1=\bar Q$. Then $Q=qQ_1$ and $c'=1/q$ depend only on $k$. For each $c\in(0,1]$, the numbers $N$ and $M$ are given by \eqref{eq:scales}, and we take $m=m_0$ and $L_*=\max(2,L_0,e^{N+1})$, which depend only on $k$ and $c$.

\section{The background flow near the origin}\label{sec:old}

We fix a configuration, that is, $Q_1$, $c$ and a pump $(\varphi,\psi)$ on $[t_0,t_1]$, and we use the notation of Definition~\ref{def:pump}.

\subsection{The linear flow and the times of the pulses}\label{sub:linear}
We begin with the linearisation of the background flow at the origin. The following lemma also fixes the times $\tau_j$ at which the pulses of the first stage will be applied.

\begin{lemma}\label{lem:linear}
There are times $t_0<t_a<\tau_0<\tau_1<\dots<\tau_{2N}=:t_B<t_b<t_1$ and a $C^\infty$ function $\Psi:\R\to SL(2,\R)$ such that:
\begin{enumerate}[label=(\roman*)]
\item $\Psi'=D\Psi$ on $[t_a,t_b]$, $\Psi(t_B)=\Id$, and all the entries of $\Psi(t)$ and $\Psi(t)^{-1}$ are at most $L$ in absolute value, for all $t\in\R$;
\item $t_a+\frac1L\le\tau_0$, $\tau_j+\frac1L\le\tau_{j+1}$, $t_B+\frac1L\le t_b$, and $t_b-t_a\le4N+6$;
\item if $\zeta$ is the first row of $\Psi^{-1}$ and $\kappa=|\zeta|^2$, then $\kappa(t_B)=1$ and
\[
\kappa(\tau_{2i})\ge\tfrac12L^c\,\kappa(\tau_{2i+1}),\qquad \kappa(\tau_{2i+2})\ge\tfrac12L^c\,\kappa(\tau_{2i+1})\qquad(0\le i<N).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By (B4), $\int_{t_0}^{t_1}\Omega\sqrt d\dd t\ge M=4N+6$. We replace $t_1$ by a smaller number, so that this integral is equal to $4N+6$; since $\Omega\sqrt d\ge1$, we have $t_1-t_0\le4N+6$. Let $t_a=t_0+\frac1{4L}$ and $t_b=t_1-\frac1{4L}$, and let $\eta$ be a smooth function of time with values in $[0,1]$, $\eta=1$ on $[t_a,t_b]$ and $\eta=0$ outside $(t_0,t_1)$. By (B3), $\Omega\sqrt d\le L$. Hence the integral of $\Omega\sqrt d$ over $[t_0,t_a]$ and over $[t_b,t_1]$ is at most $\frac14$.

\para{The matrix $\Psi$}
We choose $t_B$ with $\int_{t_B}^{t_b}\Omega\sqrt d\dd t=1$, and we let $\Psi$ be the solution of $\Psi'=\eta D\Psi$, $\Psi(t_B)=\Id$. Its determinant is $1$ because $D$ has zero trace. Let $x=(x_1,x_2)$ be a column of $\Psi$, and $\mathcal E=x_1^2+d\,x_2^2$. On $[t_0,t_1]$,
\[
\mathcal E'=2\eta\Omega\big(\epsilon_1x_1^2+d\,\epsilon_2\,x_1x_2-d\,\epsilon_1x_2^2\big)+d'x_2^2 .
\]
By (B3) and $2\sqrt d\,|x_1x_2|\le\mathcal E$, the coefficients of $x_1^2$ and of $d\,x_2^2$ in this expression add up to at most $\frac3{100}\Omega\sqrt d$ and $\frac4{100}\Omega\sqrt d$ respectively. Thus $|\mathcal E'|\le\frac1{25}\Omega\sqrt d\,\mathcal E$. Since $\mathcal E(t_B)\le1$, we get $\mathcal E\le e^{(4N+6)/25}\le e^{N+1}\le L$ and $|x|^2\le\mathcal E/d\le L^2$ on $[t_0,t_1]$, and outside this interval $\Psi$ is constant. The entries of $\Psi^{-1}$ are those of $\Psi$, up to their sign and their position. This proves (i).

\para{The phase}
On $[t_a,t_b]$ we have $(\Psi^{-1})'=-\Psi^{-1}D$, that is, $\zeta'=-D^T\zeta$ if we write $\zeta$ as a column. We put $\zeta=e^{\beta}(\cos\Theta,\sqrt d\,\sin\Theta)$, with $\Theta(t_B)=\beta(t_B)=0$. A direct computation gives
\begin{equation}\label{eq:phase}
\begin{aligned}
\Theta'&=\Omega\sqrt d\,\big(1+\epsilon_2\sin^2\Theta\big)+\Big(2\Omega\epsilon_1-\frac{d'}{2d}\Big)\sin\Theta\cos\Theta,\\
\beta'&=-\Omega\epsilon_1\cos2\Theta-\Omega\sqrt d\,\epsilon_2\sin\Theta\cos\Theta-\frac{d'}{2d}\sin^2\Theta,
\end{aligned}
\end{equation}
and (B3) yields
\[
|\Theta'-\Omega\sqrt d|\le\big(\tfrac1{100}+\tfrac12(\tfrac2{100}+\tfrac1{200})\big)\Omega\sqrt d\le\tfrac1{20}\Omega\sqrt d,\qquad
|\beta'|\le\big(\tfrac1{100}+\tfrac1{200}+\tfrac1{200}\big)\Omega\sqrt d=\tfrac1{50}\Omega\sqrt d .
\]
In particular $\Theta$ is increasing. The integral of $\Omega\sqrt d$ between $t_a$ and $t_B$ is at least $4N+6-1-\frac12\ge4N+4$, so $\Theta(t_a)\le-\frac{19}{20}(4N+4)<-N\pi-\frac{21}{20}$. We define $\tau_j$, for $0\le j\le2N$, by $\Theta(\tau_j)=(j-2N)\frac\pi2$. Then $t_a<\tau_0$ and $\tau_{2N}=t_B$. Since $0<\Theta'\le\frac{21}{20}\Omega\sqrt d\le\frac{21}{20}L$, the differences $\tau_0-t_a$ and $\tau_{j+1}-\tau_j$ are at least $\frac1L$; and $t_b-t_B\ge\frac1L$ because $\Omega\sqrt d\le L$. This proves (ii).

\para{The values of $\kappa$}
We have $\kappa=e^{2\beta}(\cos^2\Theta+d\sin^2\Theta)$, so $\kappa(\tau_j)=e^{2\beta(\tau_j)}$ if $j$ is even, and $\kappa(\tau_j)=d(\tau_j)e^{2\beta(\tau_j)}$ if $j$ is odd. Between two consecutive times the integral of $\Omega\sqrt d$ is at most $\frac{20}{19}\cdot\frac\pi2$, and $\beta$ changes by at most $\frac1{25}$. Since $d\le L^{-c}$, the ratios in (iii) are at least $e^{-2/25}L^{c}\ge\frac12L^c$.
\end{proof}

The vector $\zeta(t)$ is the gradient of a linear function transported by the flow $x'=Dx$, and it turns along elongated ellipses. By \eqref{eq:phase}, the times at which $\Theta$ is a multiple of $\frac\pi2$ are not exactly the extrema of $\kappa$, but this has no importance in what follows. Let us also note that
\begin{equation}\label{eq:kappabounds}
\tfrac12L^{-2}\le\kappa(t)\le2L^2,\qquad L^c\ge4 .
\end{equation}
The upper bound for $\kappa$ follows from (i). The lower one follows from $\det\Psi^{-1}=1$, which implies that the product of the lengths of the two rows of $\Psi^{-1}$ is at least $1$. Finally, since $e^{N+1}\le L$ and $N\ge2Q_1q^2/c$, we have $L^{c}\ge e^{2Q_1q^2}\ge4$.

\subsection{Moving coordinates}\label{sub:moving}
We introduce the \emph{slow variables}
\begin{equation}\label{eq:slowvar}
z=\Lambda\,\Psi(t)^{-1}x,\qquad x=\Lambda^{-1}\Psi(t)z .
\end{equation}
For an interval $I\subset[t_a,t_b]$ we denote by $\mathcal R(I)$ the set of the points $(t,z,\theta)$ with $t\in I$, $|z_1|,|z_2|<4$ and $\theta\in\R$. By Lemma~\ref{lem:linear}(i) and $Q_1\ge20$ these points have $|x|\le8\sqrt2\,L\Lambda^{-1}\le\frac1{8L}$, so they are in the core of the pump, where (B1) and (B2) hold. In the first stage of the construction, classes $\cO(\delta)$ refer to the region $\mathcal R(t_a,t_b)$, or to a part of it, and to the vector fields
\[
\mathcal V_{\mathrm I}=\{\Lambda^{-1}\partial_t,\ \partial_{z_1},\ \partial_{z_2},\ \partial_\theta\} .
\]
With respect to these fields,
\begin{equation}\label{eq:coefficients}
\Psi^{\pm1},\quad\kappa^{\pm1}\quad\text{and}\quad(t,z)\mapsto(\partial_t^i\partial_x^\alpha\varphi)(t,\Lambda^{-1}\Psi(t)z)\ \text{ with }|\alpha|\ge1\quad\text{ are }\cO(1).
\end{equation}
Indeed, for fixed $i$ and $\alpha$, (B2) with $m\ge i+|\alpha|$ bounds the last function by a power of $L$. In particular $D$ and each of its derivatives are bounded by powers of $L$, and then so are the derivatives of $\Psi^{\pm1}$, because $\Psi'=D\Psi$. For $\kappa^{\pm1}$ we use \eqref{eq:kappabounds}. Finally, a derivative in $z$ of the last function in \eqref{eq:coefficients} is a combination of functions of the same form with coefficients that are entries of $\Lambda^{-1}\Psi$, and a derivative in $t$ produces, besides the function with $i+1$ in place of $i$, terms whose coefficients are entries of $\Lambda^{-1}\Psi'$ multiplied by $z$. All these coefficients are bounded by powers of $L$, together with their derivatives. Let us also note that $\Psi'=D\Psi$ and $\kappa'=-2\,\zeta\cdot D^T\zeta$ are $\cO(1)$: a derivative in time of these functions costs only powers of $L$, and not the factor $\Lambda$ that it costs in general.

\begin{lemma}\label{lem:vhat}
There is a vector field $\hat v(t,z)$, odd in $z$, with $\hat v=\cO(\Lambda^{-1})$ on $\mathcal R(t_a,t_b)$ and such that, for every smooth function $f(t,z)$,
\[
(\partial_t+\br\varphi\cdot)\big[f(t,\Lambda\Psi(t)^{-1}x)\big]=\big(\partial_tf+\hat v\cdot\nabla_zf\big)(t,\Lambda\Psi(t)^{-1}x)\qquad(t_a<t<t_b).
\]
\end{lemma}
\begin{proof}
Let $u=\np\varphi$. Since $\partial_t+\br\varphi\cdot=\partial_t+u\cdot\nabla$ and $(\Psi^{-1})'=-\Psi^{-1}D$, the formula holds with
\[
\hat v(t,z)=\Lambda\,\Psi(t)^{-1}\big[u(t,x)-D(t)x\big],\qquad x=\Lambda^{-1}\Psi(t)z .
\]
The field $u(t,\cdot)$ is odd because $\varphi$ is even, so $\hat v$ is odd and vanishes at $z=0$; and $\nabla_z\hat v$ vanishes there because $D(t)=\nabla u(t,0)$. Each derivative in $z$ is $\Lambda^{-1}$ times a derivative of $u$ in $x$, contracted with $\Psi$. Hence, by \eqref{eq:coefficients}, $\partial_{z_a}\partial_{z_b}\hat v=\cO(\Lambda^{-1})$. Since
\[
\hat v(t,z)=\int_0^1(1-s)\,z_az_b\,(\partial_{z_a}\partial_{z_b}\hat v)(t,sz)\dd s ,
\]
we get $\hat v=\cO(\Lambda^{-1})$.
\end{proof}

In the new coordinates the linear part of the flow has disappeared. The non-linear part is $\cO(\Lambda^{-1})$, and we remove it to high order by a small change of the labels.

\begin{lemma}[Straightened labels]\label{lem:labels}
For $a=1,2$ let $Y_a^{(0)}=z_a$ and
\[
Y_a^{(i+1)}(t,z)=z_a-\int_{t_B}^t(\hat v\cdot\nabla_z Y_a^{(i)})(t',z)\dd t',
\]
and let $Y_a=Y_a^{(q+1)}$. Then $Y_a$ is odd in $z$, $Y_a(t_B,z)=z_a$, and on $\mathcal R(t_a,t_b)$
\[
Y_a-z_a=\cO(\Lambda^{-1}),\qquad e_a:=(\partial_t+\hat v\cdot\nabla_z)Y_a=\cO(\Lambda^{-q-2}),\qquad \nu e_a=\cO(\Lambda^{-3}).
\]
\end{lemma}
\begin{proof}
If $\delta$ is constant and $F(t,z)=\cO(\delta)$, then $\int_{t_B}^tF\dd t'=\cO(\delta)$, because the length of the interval is at most $4N+6\le L$ and the field $\Lambda^{-1}\partial_t$ gives back $\Lambda^{-1}F$. By induction $Y_a^{(i+1)}-Y_a^{(i)}=\cO(\Lambda^{-i-1})$, which gives the first bound. By construction $\partial_tY_a^{(i+1)}=-\hat v\cdot\nabla_z Y_a^{(i)}$, so
\[
(\partial_t+\hat v\cdot\nabla_z)Y_a^{(i+1)}=\hat v\cdot\nabla_z(Y_a^{(i+1)}-Y_a^{(i)})=\cO(\Lambda^{-i-2}),
\]
and the case $i=q$ is the bound for $e_a$. The last one follows from $\nu=\Lambda^{q-1}$. The functions $Y_a^{(i)}$ are odd because $\hat v$ is.
\end{proof}

\section{Functions of one fast phase}\label{sec:profiles}

The new layer oscillates in the direction of the label $Y_1$, at the scale $\lambda^{-1}$. In this section we develop the calculus for functions of this type, and we write the equations of the layer in terms of its profiles. The time runs in $(t_a,t_b)$.

\subsection{Pull-back}\label{sub:pullback}
To a function $F(t,z,\theta)$ on $\mathcal R(t_a,t_b)$ we associate the function of $(t,x)$
\begin{equation}\label{eq:pullback}
\pb F(t,x)=F\big(t,z,\nu Y_1(t,z)\big),\qquad z=\Lambda\Psi(t)^{-1}x ,
\end{equation}
which oscillates at scale $(\Lambda\nu)^{-1}=\lambda^{-1}$. If $F$ vanishes when $|z_1|$ or $|z_2|$ is larger than $3$, we extend $\pb F$ by zero to all $x\in\R^2$. Functions $F(t,z)$ which do not depend on $\theta$ are called \emph{slow}. We set $y_a=\partial_{z_a}Y_1$, so that $y_1=1+\cO(\Lambda^{-1})$ and $y_2=\cO(\Lambda^{-1})$, and we let
\[
\Gm=(\Gm^{ab})=\Psi^{-1}\Psi^{-T},
\]
a symmetric matrix which depends only on $t$, with $\det\Gm=1$ and $\Gm^{11}=\kappa$. We define
\begin{equation}\label{eq:operators}
\begin{gathered}
d_aF=y_a\,\dth F+\nu^{-1}\partial_{z_a}F,\qquad \bk FK=d_1F\,d_2K-d_2F\,d_1K,\qquad \Lp F=\Gm^{ab}d_ad_bF,\\
\Tr F=\partial_tF+\hat v\cdot\nabla_zF+\nu e_1\,\dth F .
\end{gathered}
\end{equation}
These operators represent the gradient, the bracket, the Laplacian and the transport by the pump in the variables $(z,\theta)$. The derivations $d_1$ and $d_2$ commute with each other, because $\partial_{z_1}y_2=\partial_{z_2}y_1$, and with the multiplication by functions of $t$. By \eqref{eq:coefficients} and Lemma~\ref{lem:labels}, $d_a$ and $\Lp$ are $\cO(1)$, for all weights.

\begin{lemma}\label{lem:pullback}
For $t_a<t<t_b$ and $|z_1|,|z_2|<4$,
\[
\br{\pb F}{\pb K}=\lambda^2\,\pb{\bk FK},\qquad \Delta\pb F=\lambda^2\,\pb{(\Lp F)},\qquad (\partial_t+\br\varphi\cdot)\pb F=\pb{(\Tr F)} .
\]
Consequently, if $\tilde\varphi=\Gamma\lambda^{-2}\pb\Phi$ and $\tilde\psi=\Gamma\lambda^{-2}\pb{\mathbf A}$, the increments of Proposition~\ref{prop:step}(a) are
\begin{equation}\label{eq:increments}
\fF=\Gamma\,\pb{\Big(\Tr\Lp\Phi+\Gamma\bk\Phi{\Lp\Phi}-\Gamma\bk{\mathbf A}{\Lp\mathbf A}\Big)},\qquad
\fG=\Gamma\lambda^{-2}\,\pb{\Big(\Tr\mathbf A+\Gamma\bk\Phi{\mathbf A}\Big)} .
\end{equation}
\end{lemma}
\begin{proof}
By the chain rule and $\Lambda\nu=\lambda$,
\begin{equation}\label{eq:gradient}
\nabla_x\pb F=\lambda\,\Psi^{-T}\pb{(dF)},\qquad dF=(d_1F,d_2F) .
\end{equation}
Since $\det\Psi^{-1}=1$ we get the first two formulas. By Lemma~\ref{lem:vhat}, $\partial_t+\br\varphi\cdot$ acts on functions of $(t,z)$ as $\partial_t+\hat v\cdot\nabla_z$, and it transforms $\nu Y_1$ into $\nu e_1$; this is the third formula. In the region under consideration $\psi=0$ and $\Delta\varphi$ is constant, so
\begin{align*}
\fF&=(\partial_t+\br\varphi\cdot)\Delta\tilde\varphi+\br{\tilde\varphi}{\Delta\tilde\varphi}-\br{\tilde\psi}{\Delta\tilde\psi},\\
\fG&=(\partial_t+\br\varphi\cdot)\tilde\psi+\br{\tilde\varphi}{\tilde\psi},
\end{align*}
and \eqref{eq:increments} follows from the first part of the lemma.
\end{proof}

The bracket of two functions of a single phase is small. Indeed, since $y_a\dth F\,y_b\dth K$ is symmetric in $a,b$,
\begin{equation}\label{eq:onephase}
\bk FK=\nu^{-1}\big[y_1(\dth F\,\partial_{z_2}K-\partial_{z_2}F\,\dth K)-y_2(\dth F\,\partial_{z_1}K-\partial_{z_1}F\,\dth K)\big]+\nu^{-2}\br FK_z ,
\end{equation}
where $\br FK_z=\partial_{z_1}F\,\partial_{z_2}K-\partial_{z_2}F\,\partial_{z_1}K$. Thus to leading order there is no non-linear interaction, and this is the reason why the first stage can be long.

\subsection{Averages in the fast phase}\label{sub:averages}
All the profiles are $P$-periodic in $\theta$. We denote by $\av F$ the average of $F$ in $\theta$, and by $\In F$ the primitive in $\theta$, with zero average, of $F-\av F$. The function $\In F$ vanishes somewhere in each period, so
\[
|\av F|\le\sup_\theta|F|,\qquad |\In F|\le2P\sup_\theta|F| .
\]
These operators commute with the derivatives in $t$ and $z$, and $\dth\In F=F-\av F$. Since $P=8L$, it follows that $\av$ and $\In$ are $\cO(1)$ \emph{for weights which do not depend on $\theta$}. (For other weights this is false: these operators are not local in $\theta$.) The functions $y_a$ do not depend on $\theta$, so
\begin{equation}\label{eq:avd}
\av d_aF=\nu^{-1}\partial_{z_a}\av F .
\end{equation}

\begin{lemma}\label{lem:averages}
Let $\varepsilon^{12}=-\varepsilon^{21}=1$ and $\varepsilon^{11}=\varepsilon^{22}=0$. Then
\begin{gather}
\bk FK=d_b\big(\varepsilon^{ab}\,d_aF\,K\big),\qquad \av\bk FK=\nu^{-1}\,\partial_{z_b}\av\big(\varepsilon^{ab}\,d_aF\,K\big),\label{eq:avone}\\
\bk F{\Lp K}+\bk K{\Lp F}=d_bd_i\,\mathcal Q^{bi}(F,K),\qquad \mathcal Q^{bi}(F,K)=\varepsilon^{ab}\Gm^{il}\big(d_aF\,d_lK+d_aK\,d_lF\big),\label{eq:divdiv}\\
\av\big(\bk F{\Lp K}+\bk K{\Lp F}\big)=\nu^{-2}\,\partial_{z_b}\partial_{z_i}\av\,\mathcal Q^{bi}(F,K).\label{eq:avtwo}
\end{gather}
\end{lemma}
\begin{proof}
Since $\varepsilon^{ab}d_bd_aF=0$, we have $\bk FK=\varepsilon^{ab}d_aF\,d_bK=d_b(\varepsilon^{ab}d_aF\,K)$, and the second formula of \eqref{eq:avone} follows from \eqref{eq:avd}. To prove \eqref{eq:divdiv} we may take $K=F$, because both sides are symmetric bilinear expressions. Then
\[
\bk F{\Lp F}=d_b\big(\varepsilon^{ab}d_aF\,d_i(\Gm^{il}d_lF)\big).
\]
The function in brackets is $d_i(\varepsilon^{ab}d_aF\,\Gm^{il}d_lF)-\varepsilon^{ab}(d_ad_iF)\Gm^{il}d_lF$, and by the symmetry of $\Gm$ the last term is $\frac12\varepsilon^{ab}d_a(\Gm^{il}d_iF\,d_lF)$, which disappears when $d_b$ is applied. This is \eqref{eq:divdiv} with $K=F$, divided by two. Finally, \eqref{eq:avtwo} follows from \eqref{eq:avd}.
\end{proof}

In particular, the average of $\bk F{\Lp F}$ is $\cO(\nu^{-2})$, and not $\cO(\nu^{-1})$ as \eqref{eq:onephase} suggests. Without this gain the slow part of the stream function would not be small.

\subsection{The slow Poisson equation}\label{sub:slowpoisson}
Let $\chi_2(z)$ be an even cut-off, equal to $1$ if $|z_1|,|z_2|\le2$ and supported in $|z_1|,|z_2|\le3$. If $\xi(t,z)$ is a slow function supported in $|z_1|,|z_2|\le1$, we define
\begin{equation}\label{eq:Sl}
\Sl[\xi](t,z)=\frac{\chi_2(z)}{2\pi}\int_{\R^2}\log|\Psi(t)(z-z')|\,\xi(t,z')\dd z' .
\end{equation}

\begin{lemma}\label{lem:slowpoisson}
We have $\Gm^{ab}\partial_{z_a}\partial_{z_b}\Sl[\xi]=\xi$ if $|z_1|,|z_2|\le2$. The operator $\Sl$ is $\cO(1)$ for weights that depend only on $t$. If $\xi$ is even in $z$, so is $\Sl[\xi]$.
\end{lemma}
\begin{proof}
Let $x=\Psi(t)z$. Since $\det\Psi=1$, the integral in \eqref{eq:Sl}, divided by $2\pi$, is the Newtonian potential of the function $x\mapsto\xi(t,\Psi(t)^{-1}x)$, evaluated at $x$. The Laplacian in the variable $x$ is $\Gm^{ab}\partial_{z_a}\partial_{z_b}$, and the first statement follows. We now write the integral in the form
\[
\int_{\R^2}\log|\Psi(t)y|\,\xi(t,z-y)\dd y .
\]
If $|z_1|,|z_2|<4$, the integrand is supported in $|y_1|,|y_2|\le5$. The derivatives in $z$ fall on $\xi$. By Lemma~\ref{lem:linear}(i), $(2L)^{-1}|y|\le|\Psi(t)y|\le2L|y|$, so $|\log|\Psi y||\le\log(2L)+|\log|y||$, which is integrable on bounded sets. Finally, for $i\ge1$ the function $\partial_t^i\log|\Psi(t)y|$ is homogeneous of degree zero in $y$: it is a polynomial in $|\Psi e|^{-2}$, with $e=y/|y|$, and in the derivatives of $|\Psi e|^2$, and is bounded by a power of $L$ by \eqref{eq:coefficients}. This proves the second statement. The third one is clear.
\end{proof}

\subsection{The stream function of a vorticity}\label{sub:streamofvorticity}
We now construct an approximate inverse of $\Lp$. We write $\Lp=\kappa\,\dth^2+\Lp_{\mathrm r}$. By \eqref{eq:operators},
\[
\Lp F=\Gm^{ab}\big(y_ay_b\,\dth^2F+2\nu^{-1}y_a\partial_{z_b}\dth F+\nu^{-1}(\partial_{z_a}y_b)\,\dth F+\nu^{-2}\partial_{z_a}\partial_{z_b}F\big),
\]
and since $y_1=1+\cO(\Lambda^{-1})$, $y_2=\cO(\Lambda^{-1})$ and $\nu^{-1}\le\Lambda^{-1}$, the operator $\Lp_{\mathrm r}$ is $\cO(\Lambda^{-1})$, for all weights. For $P$-periodic functions $Z(t,z,\theta)$ supported in $|z_1|,|z_2|\le1$ we define
\begin{equation}\label{eq:Bo}
\Bo Z=\NS Z+\Sl[\nu^2\av Z],\qquad \NS Z=\sum_{i=0}^{J}\Xi_i,\quad \Xi_0=\kappa^{-1}\In^2Z,\quad \Xi_{i+1}=-\kappa^{-1}\In^2\Lp_{\mathrm r}\Xi_i .
\end{equation}

\begin{lemma}\label{lem:Bo}
For weights that do not depend on $\theta$, the operator $\NS$ is $\cO(1)$ and $\NS-\kappa^{-1}\In^2$ is $\cO(\Lambda^{-1})$. We have $\av\NS Z=0$, and $\NS Z$ is supported in $|z_1|,|z_2|\le1$. Moreover
\begin{equation}\label{eq:LpBo}
\Lp\,\Bo Z=Z+E_{\mathrm f}[Z]+E_{\mathrm s}[Z],
\end{equation}
where:
\begin{enumerate}[label=(\roman*)]
\item $E_{\mathrm f}[Z]=\Lp_{\mathrm r}\Xi_J$ is supported in $|z_1|,|z_2|\le1$, and the operator $E_{\mathrm f}$ is $\cO(\Lambda^{-J-1})$ for weights that do not depend on $\theta$;
\item $E_{\mathrm s}[Z]=\nu^{-2}\Gm^{ab}\partial_{z_a}\partial_{z_b}\Sl[\nu^2\av Z]-\av Z$ is slow, is supported in $|z_1|,|z_2|\le3$, and vanishes if $|z_1|,|z_2|\le2$.
\end{enumerate}
If $Z$ is even under the reflection $(z,\theta)\mapsto(-z,-\theta)$, so are $\Bo Z$, $E_{\mathrm f}[Z]$ and $E_{\mathrm s}[Z]$.
\end{lemma}
\begin{proof}
By induction $\Xi_i=\cO(\Lambda^{-i})Z$, and all the $\Xi_i$ have zero average, because they are in the image of $\In$. This gives the first statements and the bound for $E_{\mathrm f}$. We have $\kappa\dth^2\Xi_0=Z-\av Z$. By \eqref{eq:avd},
\[
\av\Lp_{\mathrm r}\Xi_i=\av\Lp\Xi_i-\kappa\av\dth^2\Xi_i=\nu^{-2}\Gm^{ab}\partial_{z_a}\partial_{z_b}\av\Xi_i=0 ,
\]
and therefore $\kappa\dth^2\Xi_{i+1}=-\Lp_{\mathrm r}\Xi_i$. Hence the sum telescopes, and $\Lp\NS Z=Z-\av Z+\Lp_{\mathrm r}\Xi_J$. On slow functions $\Lp$ is $\nu^{-2}\Gm^{ab}\partial_{z_a}\partial_{z_b}$, which gives \eqref{eq:LpBo}; and $E_{\mathrm s}[Z]=0$ if $|z_1|,|z_2|\le2$ by Lemma~\ref{lem:slowpoisson}. For the parity, note that $y_a$ is even in $z$, so $d_a$ anticommutes with the reflection, and $\In$ transforms even functions into odd ones and vice versa.
\end{proof}

The oscillating part of the error, $E_{\mathrm f}$, can be made as small as we wish by increasing $J$. The slow part $E_{\mathrm s}$ cannot, but it lives away from the region $|z_1|,|z_2|\le1$ which contains the supports of all the other functions. In the proofs below we shall control $\nu^2\av Z$ together with $Z$, which is possible thanks to \eqref{eq:avtwo}.

\subsection{The external field and the equations of the layer}\label{sub:equations}
Let $\sigma(t)$ be a smooth function. We put
\begin{equation}\label{eq:Aext}
\mathbf A=A+A_{\mathrm{ext}},\qquad A_{\mathrm{ext}}=-\Gamma^{-1}\nu\,\sigma(t)\,z_2\,\chi_2(z).
\end{equation}
Near the origin $\Gamma\lambda^{-2}\pb{A_{\mathrm{ext}}}$ is the potential of a \emph{uniform} magnetic field, whose size is $\sigma/\lambda$ times the length of the second row of $\Psi^{-1}$, that is, $\sigma/\lambda$ up to powers of $L$. This field is slow and very weak, but it acts on the layer at order one. Indeed, where $\chi_2=1$ we have $d_1A_{\mathrm{ext}}=0$ and $d_2A_{\mathrm{ext}}=-\Gamma^{-1}\sigma$. Hence, if $F$ is supported in $|z_1|,|z_2|\le1$,
\begin{equation}\label{eq:extaction}
\Gamma\bk F{A_{\mathrm{ext}}}=-\sigma\,d_1F ,\qquad\text{and}\qquad \Lp A_{\mathrm{ext}}=0\quad\text{if }|z_1|,|z_2|\le2 .
\end{equation}
This is the key to the first stage of the construction.

For profiles $A,Z$ supported in $|z_1|,|z_2|\le1$ we define the residuals
\begin{align}
R_A&=\Tr A+\Gamma\bk{\Bo Z}{A}-\sigma\,d_1\NS Z,\label{eq:RA}\\
R_Z&=\Tr Z+\Gamma\big(\bk{\Bo Z}{Z}-\bk A{\Lp A}\big)-\sigma\,d_1\Lp A .\label{eq:RZ}
\end{align}

\begin{lemma}\label{lem:residuals}
Let $\Phi=\Bo Z$ and $\mathbf A=A+A_{\mathrm{ext}}$. Then
\begin{align*}
\Tr\mathbf A+\Gamma\bk\Phi{\mathbf A}&=R_A+\mathrm{s}_G,\\
\Tr\Lp\Phi+\Gamma\bk\Phi{\Lp\Phi}-\Gamma\bk{\mathbf A}{\Lp\mathbf A}&=R_Z+\Tr E_{\mathrm f}[Z]+\Gamma\bk{\Bo Z}{E_{\mathrm f}[Z]}+\mathrm{s}_F,
\end{align*}
where $\mathrm s_G$ and $\mathrm s_F$ are the slow functions
\begin{align*}
\mathrm s_G&=\Tr A_{\mathrm{ext}}+\Gamma\bk{\Sl[\nu^2\av Z]}{A_{\mathrm{ext}}},\\
\mathrm s_F&=\Tr E_{\mathrm s}[Z]+\Gamma\bk{\Sl[\nu^2\av Z]}{E_{\mathrm s}[Z]}-\Gamma\bk{A_{\mathrm{ext}}}{\Lp A_{\mathrm{ext}}}.
\end{align*}
\end{lemma}
\begin{proof}
We substitute $\Phi=\NS Z+\Sl[\nu^2\av Z]$ and $\Lp\Phi=Z+E_{\mathrm f}[Z]+E_{\mathrm s}[Z]$. By \eqref{eq:extaction}, $\Gamma\bk{\NS Z}{A_{\mathrm{ext}}}=-\sigma d_1\NS Z$ and $-\Gamma\bk{A_{\mathrm{ext}}}{\Lp A}=\Gamma\bk{\Lp A}{A_{\mathrm{ext}}}=-\sigma d_1\Lp A$. The brackets $\bk A{\Lp A_{\mathrm{ext}}}$ and $\bk{\NS Z}{E_{\mathrm s}[Z]}$ vanish, because their two factors have disjoint supports.
\end{proof}

Our plan is to construct $A$ and $Z$ with residuals smaller than any prescribed power of $\Lambda^{-1}$. The slow terms $\mathrm s_F,\mathrm s_G$ cannot be made so small, but this is not needed. They do not oscillate, so each derivative will cost at most $\Lambda^{185}$, and not $\lambda=\Lambda^q$; and we shall see in Section~\ref{sub:theforces} that they contribute to the forces \eqref{eq:increments} the terms $\Gamma\,\mathrm s_F=\cO(\Lambda^{200-q})$ and $\Gamma\lambda^{-2}\,\mathrm s_G=\cO(\Lambda^{1-q})$. (The function $\mathrm s_G$ itself is large, because $A_{\mathrm{ext}}$ is proportional to $\nu$.) Since $q=1000(k+2)$, these terms remain small after $k$ derivatives.

\section{First stage: amplification and collision of packets}\label{sec:stage1}

In this section we construct the layer up to the collision of the Alfv\'en packets, and slightly beyond it. The main result is Proposition~\ref{prop:stage1}. The time runs in $[\tau_0,t_b)$, with the notation of Lemma~\ref{lem:linear}, and classes $\cO(\delta)$ refer to the region $\mathcal R([\tau_0,t_b))$ and to the fields $\mathcal V_{\mathrm I}$. We write $\kappa_j=\kappa(\tau_j)$ for $1\le j\le2N$ (the symbol $\kappa_0$ is reserved for the wavenumber of Section~\ref{sec:shear}). By \eqref{eq:kappabounds}, $\kappa_j^{\pm1}\le2L^2$; moreover $\kappa_{2N}=1$. By Lemma~\ref{lem:linear}(iii) and $L^c\ge4$,
\begin{equation}\label{eq:kapparatios}
\kappa_{2i}\ge\tfrac12L^c\,\kappa_{2i+1}>\kappa_{2i+1}\quad(1\le i<N),\qquad \kappa_{2i+1}<\kappa_{2i+2}\quad(0\le i<N).
\end{equation}

\subsection{Pulses and weights}\label{sub:pulses}
Let $s$ be a smooth nondecreasing function with $s=0$ on $(-\infty,0]$ and $s=1$ on $[1,\infty)$. For $1\le j\le2N$ let
\begin{equation}\label{eq:pulses}
s_j(t)=2L\,s\big(\Lambda(t-\tau_j)+1\big)\ \ (j<2N),\qquad s_{2N}(t)=L\,s\big(\Lambda(t-\tau_{2N})+1\big),\qquad \sigma=\sum_{j=1}^{2N}s_j' .
\end{equation}
Thus there is a pulse during each of the intervals $(\tau_j-\Lambda^{-1},\tau_j)$, which are disjoint by Lemma~\ref{lem:linear}(ii), and no field at other times; in particular $\sigma=0$ for $t\ge t_B$. The area of the pulses is $2L$, a quarter of the period $P=8L$, except that of the last one, which is $L$.

The first stage consists of $2N$ pulses, and $N$ depends on $Q_1$ and $c$. If a factor $L$ were lost in each of them, the total loss would be $L^{2N}$, which cannot be hidden in the notation $\cO$. For this reason we need to follow the size of the solution exactly, by means of weights. We divide the time in the intervals
\[
I_1=[\tau_0,\tau_1],\qquad I_j=(\tau_{j-1},\tau_j]\quad(2\le j\le2N),\qquad I_{2N+1}=(t_B,t_b),
\]
and define the function $\mathsf w(t)$ by
\begin{equation}\label{eq:weight}
\mathsf w=\mathsf w_j:=\prod_{i=j}^{2N-1}\max\Big(1,\frac{\kappa_i}{\kappa_{i+1}}\Big)^{-1}\ \text{ on }I_j\ (1\le j\le2N),\qquad \mathsf w=\mathsf w_{2N+1}:=1\ \text{ on }I_{2N+1}.
\end{equation}
This is a nondecreasing function, with $\mathsf w\le1$ and $\mathsf w_{2N}=1$. It measures the size of the solutions. We also put $\mathsf p(t)=\Lambda$ during the pulses and $\mathsf p(t)=1$ otherwise. The sources of the equations will be measured by $\mathsf p\mathsf w$. By \eqref{eq:kapparatios}, the factors in \eqref{eq:weight} with $i$ even are at most $2L^{-c}\le L^{-c/2}$, and for $j=1$ there are $N-1$ of them. Since $cN\ge2Q_1q^2$,
\begin{equation}\label{eq:initialweight}
\mathsf w_1\le L^{-c(N-1)/2}\le L^{-Q_1(q^2-1)}=\Lambda^{1-q^2}.
\end{equation}

\subsection{The model problem}\label{sub:model}
We consider, with $z$ as a parameter, the system
\begin{equation}\label{eq:model}
\partial_tA=\sigma^-\,\dth H+S_A,\qquad \partial_tH=\sigma^+\,\dth A+S_H,\qquad \sigma^{\pm}=\sum_{j=1}^{2N}\kappa_j^{\pm1}s_j' .
\end{equation}
This is \eqref{eq:reduced} with $H=\kappa\Phi$ and with $\kappa$ frozen during each pulse. All the functions are $P$-periodic in $\theta$. If $S_A=S_H=0$, then $A$ and $H$ are constant in time between pulses, and during the $j$-th pulse $A\pm\kappa_j^{-1}H$ are translated:
\begin{equation}\label{eq:translation}
\big(A\pm\kappa_j^{-1}H\big)(t,\theta)=\big(A\pm\kappa_j^{-1}H\big)\big(\tau_j-\Lambda^{-1},\theta\pm s_j(t)\big).
\end{equation}

\begin{lemma}[Propagation]\label{lem:propagation}
Let $\delta$ be a constant weight. If $S_A,S_H=\cO(\delta\,\mathsf p\mathsf w)$, the solution of \eqref{eq:model} with $A=H=0$ at $\tau_0$ is $\cO(\delta\mathsf w)$. If $S_A=S_H=0$ and the values of $A$ and $H$ at $\tau_0$ are $\cO(\delta\mathsf w_1)$ with respect to $\partial_{z_1},\partial_{z_2},\dth$, the solution is also $\cO(\delta\mathsf w)$.
\end{lemma}
\begin{proof}
We put $\kappa_{2N+1}=\kappa_{2N}=1$. On $I_j$ no pulse acts except the $j$-th, and the functions $R_\pm=A\pm\kappa_j^{-1}H$ satisfy
\[
\partial_tR_\pm=\pm s_j'\,\dth R_\pm+S_A\pm\kappa_j^{-1}S_H .
\]
These are transport equations. So the function $\mathsf n(t)=\max_\pm\sup_{z,\theta}|R_\pm|$ grows on $I_j$ at most by the integral of $\mathsf g(t)=\max_\pm\sup_{z,\theta}|S_A\pm\kappa_j^{-1}S_H|$. When we go from $I_j$ to $I_{j+1}$, $\kappa_j$ is replaced by $\kappa_{j+1}$. With $\rho=\kappa_j/\kappa_{j+1}$ we have
\[
A\pm\kappa_{j+1}^{-1}H=\tfrac{1+\rho}2\big(A\pm\kappa_j^{-1}H\big)+\tfrac{1-\rho}2\big(A\mp\kappa_j^{-1}H\big),
\]
which is bounded by $\frac{1+\rho+|1-\rho|}2\,\mathsf n(\tau_j)=\max(1,\rho)\,\mathsf n(\tau_j)$, and $\max(1,\rho)=\mathsf w_{j+1}/\mathsf w_j$. Therefore the quotient $\mathsf n/\mathsf w$ does not grow at the times $\tau_j$, and
\begin{equation}\label{eq:nw}
\frac{\mathsf n(t)}{\mathsf w(t)}\le\frac{\mathsf n(\tau_0)}{\mathsf w_1}+\int_{\tau_0}^t\frac{\mathsf g}{\mathsf w}\dd t'.
\end{equation}
If $|S_A|,|S_H|\le L^n\delta\,\mathsf p\mathsf w$, then $\mathsf g\le3L^{n+2}\delta\,\mathsf p\mathsf w$. The pulses last $2N\Lambda^{-1}$ in all, and $t_b-\tau_0\le4N+6$, so $\int\mathsf p\dd t\le6N+6\le L$, and the integral in \eqref{eq:nw} is at most $3L^{n+3}\delta$. Finally, $|A|\le\mathsf n$ and $|H|\le\kappa_j\mathsf n\le2L^2\mathsf n$. This proves the bounds for $A$ and $H$. Their derivatives in $z$ and $\theta$ satisfy the same system, with the derivatives of the sources, so they have the same bounds. For the field $\Lambda^{-1}\partial_t$ we use the equations: $\Lambda^{-1}\sigma^\pm=\cO(1)$, and $\Lambda^{-1}S_A,\Lambda^{-1}S_H=\cO(\delta\mathsf w)$ because $\Lambda^{-1}\mathsf p\le1$; the higher derivatives in time are obtained by induction.
\end{proof}

The important point in this proof is that the $2N$ intervals contribute a sum, and not a product, of $2N$ terms.

The next lemma shows that the state of the model at the end of the last pulse can be prescribed, starting from very small data at $\tau_0$.

\begin{lemma}[Exact control]\label{lem:control}
Let $a(z,\theta),\phi(z,\theta)$ be $\cO(\delta)$ with respect to $\partial_{z_1},\partial_{z_2},\dth$, where $\delta$ is a constant weight, and supported in $|\theta|\le L$. There is a solution $(A,H)$ of \eqref{eq:model} with $S_A=S_H=0$, $P$-periodic in $\theta$ and of size $\cO(\delta\mathsf w)$, which changes sign under $\theta\mapsto\theta+4L$, and such that for $t\ge t_B$ and $|\theta|<L$
\[
(A,H)(t,z,\theta)=(a,\phi)(z,\theta),\qquad (A,H)(t,z,\theta\pm2L)=\pm(\phi,-a)(z,\theta).
\]
The supports of $A$ and $H$ in $z$ are contained in the union of those of $a$ and $\phi$.
\end{lemma}
\begin{proof}
We write $(\mathsf T_bf)(\theta)=f(\theta+b)$ and $\mathsf T=\mathsf T_{2L}$. Suppose that $A,H$ change sign under the translation $\theta\mapsto\theta+4L=\theta+\frac P2$. Then $\mathsf T^2=-1$ and $\mathsf T^{-1}=-\mathsf T$ on them. By \eqref{eq:translation}, a complete pulse of area $2L$ transforms $R_\pm=A\pm\kappa_j^{-1}H$ into $\mathsf T^{\pm1}R_\pm=\pm\mathsf TR_\pm$, that is,
\begin{equation}\label{eq:exchange}
(A,H)\ \longmapsto\ \big(\kappa_j^{-1}\,\mathsf TH,\ \kappa_j\,\mathsf TA\big) .
\end{equation}
Thus \emph{the pulse exchanges the magnetic field and the velocity completely.} If the state at $\tau_0$ is $(0,H^{\mathrm{in}})$, after an even number $2i<2N$ of pulses the state is $(0,\mathsf r_{2i}H^{\mathrm{in}})$, and after $2i+1<2N$ pulses it is $(\mathsf r_{2i+1}\mathsf TH^{\mathrm{in}},0)$, where
\[
\mathsf r_0=1,\qquad \mathsf r_{2i+1}=\kappa_{2i+1}^{-1}\mathsf r_{2i},\qquad \mathsf r_{2i+2}=-\kappa_{2i+2}\mathsf r_{2i+1}.
\]

\para{The packets}
Let $f_\pm=a\pm\phi$. We define
\begin{equation}\label{eq:packets}
a_*(z,\theta)=f_+(z,\theta-L)-f_-(z,\theta-3L)-f_+(z,\theta-5L)+f_-(z,\theta-7L)\qquad(0\le\theta\le8L),
\end{equation}
and extend it with period $P=8L$. The four terms are supported in the consecutive intervals $[0,2L]$, $[2L,4L]$, $[4L,6L]$, $[6L,8L]$, and vanish to infinite order at their ends. So $a_*$ is smooth, and it changes sign under $\theta\mapsto\theta+4L$. We take $H^{\mathrm{in}}=-\mathsf r_{2N-1}^{-1}\mathsf Ta_*$. Then the state just before the last pulse, after $2N-1$ pulses, is $(-\mathsf T^2a_*,0)=(a_*,0)$. The last pulse has area $L$, and $\kappa_{2N}=1$; by \eqref{eq:translation} the final state is
\[
A=\tfrac12\big(\mathsf T_{L}a_*+\mathsf T_{-L}a_*\big),\qquad H=\tfrac12\big(\mathsf T_{L}a_*-\mathsf T_{-L}a_*\big).
\]
If $|\theta|<L$, then $\mathsf T_La_*=f_+$ and $\mathsf T_{-L}a_*=f_-$, so $A=a$ and $H=\phi$. At the point $\theta+2L$, with $|\theta|<L$, the values of $\mathsf T_La_*$ and $\mathsf T_{-L}a_*$ are $-f_-(\theta)$ and $f_+(\theta)$, so that $A=\phi(\theta)$ and $H=-a(\theta)$. The values at $\theta-2L$ are the opposite ones.

\para{The size}
By Lemma~\ref{lem:propagation} it suffices to look at $\tau_0$. By \eqref{eq:kapparatios}, $\kappa_i/\kappa_{i+1}>1$ if $i$ is even and $\kappa_i/\kappa_{i+1}<1$ if $i$ is odd, for $1\le i\le2N-1$. Hence
\[
\mathsf w_1=\prod_{i=1}^{N-1}\frac{\kappa_{2i+1}}{\kappa_{2i}},\qquad |\mathsf r_{2N-1}|=\kappa_1^{-1}\prod_{i=1}^{N-1}\frac{\kappa_{2i}}{\kappa_{2i+1}},\qquad\text{so that}\quad |\mathsf r_{2N-1}|^{-1}=\kappa_1\mathsf w_1,
\]
and $H^{\mathrm{in}}=\cO(\delta\,\mathsf w_1)$.
\end{proof}

The case of interest is $a=0$. At $t_B$ there are then four cells per period: on $|\theta|<L$, velocity without magnetic field; around $2L$, magnetic field without velocity; and the same two with the opposite sign around $4L$ and $6L$ (see Figure~\ref{fig:mechanism}(b)).

\subsection{The model in terms of the vorticity}\label{sub:modelZ}
The unknowns of the complete system are $A$ and $Z$. In terms of them the model is
\begin{equation}\label{eq:modelZ}
\partial_tA=\sigma^-\,\In Z+S_A,\qquad \partial_tZ=\sigma^+\,\dth^3A+S_Z .
\end{equation}
Averaging the second equation, $\partial_t\av Z=\av S_Z$. The relation with \eqref{eq:model} is given by $H=\In^2Z$. In the opposite direction one has to remember that $\In^2Z$ has zero average, and that the average of $Z$ is not determined by $H$.

\begin{lemma}\label{lem:AHtoAZ}
Let $\mathsf m(t,z)$ satisfy $\partial_t\mathsf m=\av S_Z$, and let $(A,H)$ be a solution of \eqref{eq:model} with $S_H=\In^2S_Z$ and with $\av H=0$ at $\tau_0$. Then $\av H=0$ at all times, and $(A,Z)$ with $Z=\dth^2H+\mathsf m$ is a solution of \eqref{eq:modelZ}. Moreover
\[
\av Z=\mathsf m,\qquad \In Z=\dth H,\qquad \In^2Z=H .
\]
\end{lemma}
\begin{proof}
The right-hand side of the second equation of \eqref{eq:model} has zero average, and so does $H$. This gives the formulas for $\av Z$, $\In Z$ and $\In^2Z$, and the first equation of \eqref{eq:modelZ}. Differentiating twice the equation for $H$ and using $\dth^2\In^2S_Z=S_Z-\av S_Z$ we get $\partial_tZ=\sigma^+\dth^3A+S_Z-\av S_Z+\partial_t\mathsf m$, which is the second one.
\end{proof}

A pair $X=(A,Z)$ of $P$-periodic functions supported in $|z_1|,|z_2|\le1$ is of class $\mathcal X(\delta)$, where $\delta$ is a constant weight, if
\[
A,\,Z=\cO(\delta\mathsf w),\qquad \nu^2\av Z=\cO(\Lambda^{C_0}\delta\mathsf w),
\]
and a pair $(S_A,S_Z)$ with the same supports and periodicity is of class $\mathcal Y(\delta)$ if
\[
S_A,\,S_Z=\cO(\delta\mathsf p\mathsf w),\qquad \nu^2\av S_Z=\cO(\Lambda^{C_0}\delta\mathsf p\mathsf w).
\]
Recall that $C_0=210$ and that $\nu^2=\Lambda^{2q-2}$ is much larger than $\Lambda^{C_0}$: the averages have to be extremely small.

\begin{lemma}\label{lem:solver1}
Let $(S_A,S_Z)\in\mathcal Y(\delta)$ and let $\phi(z,\theta)=\cO(\delta)$ be supported in $|z_1|,|z_2|\le1$, $|\theta|\le L$. There is a solution $(A,Z)\in\mathcal X(\delta)$ of \eqref{eq:modelZ} on $[\tau_0,t_b)$ such that, at $t=t_B$ and $|\theta|<L-1$,
\begin{equation}\label{eq:target}
A=0,\qquad \In Z=\dth\phi-\theta\,\av Z,\qquad Z=\dth^2\phi .
\end{equation}
If $S_A$ is odd and $S_Z,\phi$ are even under $(z,\theta)\mapsto(-z,-\theta)$, we may take $A$ odd and $Z$ even.
\end{lemma}
\begin{proof}
Let $\mathsf m(t,z)=\int_{\tau_0}^t\av S_Z\dd t'$. Since $\mathsf w$ is nondecreasing and $\int\mathsf p\dd t\le L$, we have $\nu^2\mathsf m=\cO(\Lambda^{C_0}\delta\mathsf w)$, and in particular $\mathsf m=\cO(\delta\mathsf w)$. Let $(A^{\mathrm p},H^{\mathrm p})$ be the solution of \eqref{eq:model} with sources $S_A$, $\In^2S_Z$ and zero data at $\tau_0$, which is $\cO(\delta\mathsf w)$ by Lemma~\ref{lem:propagation}. Let $\chi_{\mathrm c}(\theta)$ be an even cut-off, equal to $1$ on $|\theta|\le L-1$, supported in $|\theta|\le L$, and with derivatives bounded independently of $L$. We add to $(A^{\mathrm p},H^{\mathrm p})$ the solution of Lemma~\ref{lem:control} with
\[
a=-\chi_{\mathrm c}A^{\mathrm p}(t_B),\qquad \chi_{\mathrm c}\big(\phi-\tfrac12\theta^2\,\mathsf m(t_B)-H^{\mathrm p}(t_B)\big)\ \text{ in place of }\phi ,
\]
and call $(A,H)$ the sum. Both functions $H$ have zero average: the second one changes sign under $\theta\mapsto\theta+4L$. By Lemma~\ref{lem:AHtoAZ}, $(A,Z)$ with $Z=\dth^2H+\mathsf m$ solves \eqref{eq:modelZ}, and it is in $\mathcal X(\delta)$. At $t_B$ and $|\theta|<L-1$ we have $A=0$ and $H=\phi-\frac12\theta^2\,\mathsf m$, so $\In Z=\dth H=\dth\phi-\theta\,\mathsf m$ and $Z=\dth^2\phi-\mathsf m+\mathsf m$, which is \eqref{eq:target}. Finally, if the data have the symmetries of the last statement, the functions $-A(t,-z,-\theta)$ and $Z(t,-z,-\theta)$ have all the properties of $A$ and $Z$, and we replace $(A,Z)$ by the half sum.
\end{proof}

\subsection{The complete system}\label{sub:complete}
We look for approximate solutions of $R_A=R_Z=0$, see \eqref{eq:RA}--\eqref{eq:RZ}, where $\sigma$ is the function \eqref{eq:pulses}. We separate the terms of the model problem \eqref{eq:modelZ} from the remaining ones, which will be treated as perturbations:
\begin{equation}\label{eq:split}
\begin{aligned}
R_A[X]&=\partial_tA-\sigma^-\In Z+\mathsf P_A(X)+\mathsf Q_A(X,X),\\
R_Z[X]&=\partial_tZ-\sigma^+\dth^3A+\mathsf P_Z(X)+\mathsf Q_Z(X,X),
\end{aligned}
\end{equation}
with
\begin{align*}
\mathsf P_A(X)&=(\hat v\cdot\nabla_z+\nu e_1\dth)A-\big(\sigma\, d_1\NS Z-\sigma^-\In Z\big), & \mathsf Q_A(X,X')&=\Gamma\bk{\Bo Z}{A'},\\
\mathsf P_Z(X)&=(\hat v\cdot\nabla_z+\nu e_1\dth)Z-\big(\sigma\, d_1\Lp A-\sigma^+\dth^3A\big), & \mathsf Q_Z(X,X')&=\Gamma\big(\bk{\Bo Z}{Z'}-\bk A{\Lp A'}\big).
\end{align*}
We write $\mathsf P=(\mathsf P_A,\mathsf P_Z)$ and $\mathsf Q=(\mathsf Q_A,\mathsf Q_Z)$. The following lemma says that each of these terms gains a factor $\Lambda^{-1}$.

\begin{lemma}\label{lem:gain}
If $X\in\mathcal X(\delta)$ and $X'\in\mathcal X(\delta')$, then
\[
\mathsf P(X)\in\mathcal Y(\Lambda^{-1}\delta),\qquad \mathsf Q(X,X')+\mathsf Q(X',X)\in\mathcal Y(\Lambda^{-1}\delta\delta').
\]
\end{lemma}
\begin{proof}
All the terms are supported in $|z_1|,|z_2|\le1$, because in each bracket at least one factor is. Recall that $\mathsf w\le1\le\mathsf p$, so that $\mathsf w^2\le\mathsf p\mathsf w$. We consider separately the linear terms, the quadratic terms and the averages.

\para{Linear terms}
The transport terms gain the factor $\Lambda^{-1}$, because $\hat v=\cO(\Lambda^{-1})$ and $\nu e_1=\cO(\Lambda^{-3})$. During the $j$-th pulse $|t-\tau_j|\le\Lambda^{-1}$, and $\kappa'=\cO(1)$ as we saw in Section~\ref{sub:moving}, so $\sigma\kappa^{\pm1}-\sigma^\pm=\cO(\Lambda^{-1}\mathsf p)$. By Lemma~\ref{lem:Bo}, $d_1\NS Z=\kappa^{-1}\In Z+\cO(\Lambda^{-1})Z$, and similarly $d_1\Lp A=\kappa\dth^3A+\cO(\Lambda^{-1})A$. Since $\sigma=\cO(\mathsf p)$, the terms with $\sigma$ also gain this factor.

\para{Quadratic terms}
By \eqref{eq:onephase}, $\Gamma\bk{\NS Z}{A'}$, $\Gamma\bk{\NS Z}{Z'}$ and $\Gamma\bk{A}{\Lp A'}$ are $\cO(\Gamma\nu^{-1}\delta\delta'\mathsf w^2)$, and $\Gamma\nu^{-1}=\Lambda^{201-q}$. By Lemma~\ref{lem:slowpoisson}, the slow part of $\Bo Z$ is $\cO(\Lambda^{C_0}\delta\mathsf w)$. It enters only through $d_a\Sl[\nu^2\av Z]=\nu^{-1}\partial_{z_a}\Sl[\nu^2\av Z]$, so its contribution is $\cO(\Gamma\nu^{-1}\Lambda^{C_0}\delta\delta'\mathsf w^2)$, and $\Gamma\nu^{-1}\Lambda^{C_0}=\Lambda^{411-q}$. Both exponents are less than $-1$, because $q\ge4000$. In particular we have seen that
\begin{equation}\label{eq:dBo}
d_a\Bo Z=\cO(\delta\mathsf w).
\end{equation}

\para{Averages of the linear terms}
We have $\av(\hat v\cdot\nabla_zZ)=\hat v\cdot\nabla_z\av Z$, which has the required bound; $\nu e_1\dth Z$ and $\dth^3A$ have zero average; and by \eqref{eq:avd}, applied three times, $\nu^2\sigma\,\av d_1\Lp A=\nu^{-1}\sigma\,\partial_{z_1}\Gm^{ab}\partial_{z_a}\partial_{z_b}\av A=\cO(\nu^{-1}\mathsf p\,\delta\mathsf w)$.

\para{Averages of the quadratic terms}
Let $\Phi=\Bo Z$ and $\Phi'=\Bo Z'$. In the region $|z_1|,|z_2|<2$ we have $Z=\Lp\Phi-E_{\mathrm f}[Z]$ and $Z'=\Lp\Phi'-E_{\mathrm f}[Z']$ by Lemma~\ref{lem:Bo}. Hence, by \eqref{eq:avtwo} and \eqref{eq:avone}, in that region
\begin{multline*}
\nu^2\Gamma\av\big(\bk\Phi{Z'}+\bk{\Phi'}{Z}-\bk A{\Lp A'}-\bk{A'}{\Lp A}\big)
=\Gamma\,\partial_{z_b}\partial_{z_i}\av\big(\mathcal Q^{bi}(\Phi,\Phi')-\mathcal Q^{bi}(A,A')\big)\\
-\nu\Gamma\,\partial_{z_b}\av\big(\varepsilon^{ab}(d_a\Phi\,E_{\mathrm f}[Z']+d_a\Phi'\,E_{\mathrm f}[Z])\big).
\end{multline*}
By \eqref{eq:dBo} the first term on the right-hand side is $\cO(\Lambda^{200}\delta\delta'\mathsf w^2)$, and $200\le C_0-1$. The second one is $\cO(\nu\Gamma\Lambda^{-J-1}\delta\delta'\mathsf w^2)$, which is much smaller because $J\ge8q$. Outside of the region $|z_1|,|z_2|\le1$ the left-hand side is zero.
\end{proof}

We can now state and prove the main result of this section. Let $W_0$ be the profile of Section~\ref{sec:shear}: an even $C^\infty$ function, with $W_0=1$ on $[-2,2]$ and $W_0=0$ if $|\theta|\ge3$. Let $U_0(\theta)=\int_0^\theta W_0$ and $\phi^0(\theta)=\int_0^\theta U_0$, and let $\chi_1(z)$ be an even cut-off, equal to $1$ if $|z_1|,|z_2|\le\frac12$ and supported in $|z_1|,|z_2|\le1$.

\begin{proposition}[First stage]\label{prop:stage1}
For every $n\in\N$ there is a pair $X=(A,Z)\in\mathcal X(1)$, $A$ odd and $Z$ even under $(z,\theta)\mapsto(-z,-\theta)$, such that:
\begin{enumerate}[label=(\roman*)]
\item $(R_A[X],R_Z[X])\in\mathcal Y(\Lambda^{-n-1})$;
\item at $t=t_B$ and $|\theta|<L-1$ we have $A=0$, $Z=\chi_1(z)W_0(\theta)$ and $\In Z=\chi_1(z)U_0(\theta)-\theta\,\av Z$;
\item for $t_B\le t<t_b$, $|z_1|,|z_2|<\frac12$ and $|\theta|<L-1$ we have \emph{exactly} $A=0$, $Z=1$ if $|\theta|<2$, and $Z=0$ if $|\theta|>3$;
\item $A=A^{(0)}+\cO(\Lambda^{-1}\mathsf w)$, where $A^{(0)}(t,z,\theta\pm2L)=\pm\chi_1(z)\phi^0(\theta)$ for $t\ge t_B$ and $|\theta|<L-1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $X^{(0)}$ be the solution given by Lemma~\ref{lem:solver1} with zero sources and $\phi=\chi_1\chi_{\mathrm c}\phi^0$, which is $\cO(1)$. By \eqref{eq:split} its residual is $\mathsf P(X^{(0)})+\mathsf Q(X^{(0)},X^{(0)})$, and it is in $\mathcal Y(\Lambda^{-1})$ by Lemma~\ref{lem:gain}. Given $X^{(i)}\in\mathcal X(1)$ with residual in $\mathcal Y(\Lambda^{-i-1})$, let $X'\in\mathcal X(\Lambda^{-i-1})$ be the solution of \eqref{eq:modelZ} given by Lemma~\ref{lem:solver1} with sources $-(R_A,R_Z)[X^{(i)}]$ and $\phi=0$, and let $X^{(i+1)}=X^{(i)}+X'$. The new residual is
\[
\mathsf P(X')+\mathsf Q(X^{(i)},X')+\mathsf Q(X',X^{(i)})+\mathsf Q(X',X')\in\mathcal Y(\Lambda^{-i-2}).
\]
We take $X=X^{(n)}$. The parities are preserved, because $R_A[X]$ is odd and $R_Z[X]$ is even if $A$ is odd and $Z$ is even. Then (i) and (ii) are clear, since $(\chi_{\mathrm c}\phi^0)''=W_0$ for $|\theta|<L-1$ and the corrections satisfy \eqref{eq:target} with $\phi=0$; and (iv) follows from Lemma~\ref{lem:control} for $X^{(0)}$ and from $X-X^{(0)}\in\mathcal X(\Lambda^{-1})$.

To prove (iii) we argue by induction on $i$. For $t\ge t_B$ there are no pulses, and by construction
\[
\partial_tA^{(i+1)}=-\mathsf P_A(X^{(i)})-\mathsf Q_A(X^{(i)},X^{(i)}),\qquad \partial_tZ^{(i+1)}=-\mathsf P_Z(X^{(i)})-\mathsf Q_Z(X^{(i)},X^{(i)}),
\]
while $A^{(0)}$ and $Z^{(0)}$ do not depend on $t$, and have the property (iii) by (ii). Suppose that $X^{(i)}$ has the property (iii). Without pulses, each term on the right-hand sides contains as a factor a derivative of $A^{(i)}$ or of $Z^{(i)}$ in $z$ or $\theta$. In the open set where $|z_1|,|z_2|<\frac12$, $|\theta|<L-1$ and $|\theta|\notin[2,3]$ these derivatives vanish. So $A^{(i+1)}$ and $Z^{(i+1)}$ do not depend on $t$ there, and their values at $t_B$ are given by (ii). Moreover, all the terms of the equation for $A^{(i+1)}$ contain a derivative of $A^{(i)}$, which vanishes for all $|\theta|<L-1$; hence $A^{(i+1)}=0$ also where $|\theta|\in[2,3]$.
\end{proof}

The profiles of Proposition~\ref{prop:stage1} exist until the time $t_b$, which is larger than $t_B$ by at least $\frac1L$. The second stage will begin at $t_B$ and will last much less, so there will be nothing to match at that time. We stress that the magnetic field is \emph{exactly} zero in the core. If a residual magnetic field remained near the origin, the next layer would not be governed by \eqref{eq:increments}.

\section{The shear layer}\label{sec:shear}

In this section we study the linear stability of the shear flow obtained at the end of the first stage. This is a fixed problem in one variable, and the section can be read independently of the others. Constants are absolute unless otherwise stated, and $\cO(\mu^n)$ has the usual meaning: a quantity bounded by $C\mu^n$ for small $\mu$.

\subsection{The profile and its marginal mode}\label{sub:mode}
We fix an even $W_0\in C_c^\infty(\R)$, with $W_0=1$ on $[-2,2]$, $W_0=0$ if $|\theta|\ge3$ and $W_0'\le0$ on $[2,3]$. We set
\[
U_0(\theta)=\int_0^\theta W_0,\qquad \phi^0(\theta)=\int_0^\theta U_0,\qquad \mathsf B=\{2\le|\theta|\le3\},\qquad V_0=-\frac{W_0'}{U_0}.
\]
The function $U_0$ is odd, nondecreasing and bounded, and $|U_0|\ge2$ on $\mathsf B$, which contains the support of $W_0'$. Hence $V_0\in C_c^\infty$ is even, nonnegative and not identically zero. Let $\mathsf H=-\dth^2-V_0$ on $L^2(\R)$, with domain $H^2(\R)$. It is self-adjoint, and its essential spectrum is $[0,\infty)$.

\begin{lemma}\label{lem:sturm}
The operator $\mathsf H$ has exactly one negative eigenvalue, $-\kappa_c^2$ with $\kappa_c>0$. It is simple and its eigenfunction $\phi_c$, normalised by $\int\phi_c^2=1$, is even and positive.
\end{lemma}
\begin{proof}
The quadratic form of $\mathsf H$, which is defined on $H^1(\R)$, takes at $f=e^{-\varepsilon|\theta|}$ the value $\int f'^2-\int V_0f^2=\varepsilon-\int V_0e^{-2\varepsilon|\theta|}$. This is negative if $\varepsilon$ is small, so there are negative eigenvalues. In dimension one they are simple, and the lowest one has an even positive eigenfunction. If there were another one, by Sturm's oscillation theorem the second one would have an eigenfunction $f$ with exactly one zero. By simplicity $f$ is even or odd. If it were even, its only zero would be at $0$, where also $f'(0)=0$, and $f$ would vanish identically. So $f$ is odd, and we may assume $f>0$ on $(0,\infty)$. Let $-\varkappa^2<0$ be the eigenvalue. Since $U_0''=W_0'=-V_0U_0$ and $f''=(\varkappa^2-V_0)f$,
\[
(f'U_0-fU_0')'=\varkappa^2fU_0>0\qquad\text{on }(0,\infty).
\]
But $f'U_0-fU_0'$ vanishes at $0$ and tends to $0$ at $\infty$, because $f$ and $f'$ decay exponentially and $U_0,U_0'$ are bounded. This is a contradiction.
\end{proof}

For $|\mu|<2$, real or complex, we define $V^{(\mu)}=-W_0'/(U_0-\ii\mu)$, which is smooth, is supported in $\mathsf B$ and depends analytically on $\mu$. For real $\mu$ it satisfies
\[
V^{(\mu)}(-\theta)=\overline{V^{(\mu)}(\theta)},\qquad V^{(-\mu)}=\overline{V^{(\mu)}},
\]
because $W_0'$ and $U_0$ are odd. Let $\mathsf K_\mu=\dth^2+V^{(\mu)}$ on $L^2(\R)$, so that $\mathsf K_0=-\mathsf H$. This operator is symmetric with respect to the bilinear form $\int fg$, without conjugation.

\begin{lemma}\label{lem:emu}
There are $\mu_0>0$ and functions $\mathsf e(\mu)\in\mathbb C$ and $\gamma_\mu\in H^2(\R)$, analytic in $|\mu|\le\mu_0$, with
\[
\mathsf K_\mu\gamma_\mu=\mathsf e(\mu)\gamma_\mu,\qquad \int\gamma_\mu\phi_c=1,\qquad \gamma_0=\phi_c,\qquad \mathsf e(0)=\kappa_c^2,
\]
such that $\mathsf e(\mu)$ is the only point of the spectrum of $\mathsf K_\mu$ at distance less than $\frac12\kappa_c^2$ from $\kappa_c^2$. For real $\mu$:
\begin{enumerate}[label=(\roman*)]
\item $\mathsf e(\mu)$ is real and even, and $\mathsf e(\mu)=\kappa_c^2-c_2\mu^2+\cO(\mu^4)$ with $c_2>0$;
\item $\gamma_\mu(-\theta)=\overline{\gamma_\mu(\theta)}$, $\Img\gamma_\mu=\cO(\mu)$ and $|\dth^b\gamma_\mu|\le C_be^{-\frac34\kappa_c|\theta|}$ for every $b\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sturm} the spectrum of $\mathsf K_0$ is contained in $(-\infty,0]\cup\{\kappa_c^2\}$. Let $\mathcal C$ be the circle with centre $\kappa_c^2$ and radius $\frac12\kappa_c^2$. Since $\|V^{(\mu)}-V_0\|_{L^\infty}\le C|\mu|$, for small $|\mu|$ the resolvent $(\mathsf K_\mu-s)^{-1}$ exists for $s\in\mathcal C$, is uniformly bounded and depends analytically on $\mu$. So the spectral projection
\[
\Pi_\mu=-\frac1{2\pi\ii}\oint_{\mathcal C}(\mathsf K_\mu-s)^{-1}\dd s
\]
is analytic in $\mu$ and has rank one, as $\Pi_0$. We take $\gamma_\mu=\Pi_\mu\phi_c/\int(\Pi_\mu\phi_c)\phi_c$ and $\mathsf e(\mu)=\int(\mathsf K_\mu\gamma_\mu)\phi_c$.

Let $\mu$ be real. The antilinear map $f\mapsto\overline{f(-\cdot)}$ commutes with $\mathsf K_\mu$, so it transforms $\gamma_\mu$ into an eigenfunction with eigenvalue $\overline{\mathsf e(\mu)}$. By the uniqueness of the eigenvalue near $\kappa_c^2$ and by the normalisation, $\mathsf e(\mu)\in\R$ and $\overline{\gamma_\mu(-\theta)}=\gamma_\mu(\theta)$. Similarly, $V^{(-\mu)}=\overline{V^{(\mu)}}$ implies $\mathsf e(-\mu)=\mathsf e(\mu)$ and $\gamma_{-\mu}=\overline{\gamma_\mu}$. Hence $\mathsf e$ is even and $\Img\gamma_\mu=\cO(\mu)$ in $H^2$. To compute $c_2$ we use
\[
V^{(\mu)}=\frac{V_0}{1-\ii\mu/U_0}=V_0+\ii\mu\frac{V_0}{U_0}-\mu^2\frac{V_0}{U_0^2}+\cO(\mu^3),\qquad \gamma_\mu=\phi_c+\ii\mu\phi_1+\mu^2\phi_2+\cO(\mu^3),
\]
with $\phi_1,\phi_2$ real, and $\mathsf e(\mu)=\kappa_c^2-c_2\mu^2+\cO(\mu^4)$. At order $\mu$ we get $(\mathsf H+\kappa_c^2)\phi_1=g_0$ with $g_0=V_0\phi_c/U_0$. The function $g_0$ is odd, and so is $\phi_1$ by the symmetry of $\gamma_\mu$. By Lemma~\ref{lem:sturm} the operator $\mathsf H$ is nonnegative on odd functions, so $\mathsf H+\kappa_c^2$ is positive and invertible on them. At order $\mu^2$, multiplying by $\phi_c$ and integrating, we obtain
\[
c_2=\int\frac{V_0\phi_c^2}{U_0^2}\dd\theta+\big\langle g_0,(\mathsf H+\kappa_c^2)^{-1}g_0\big\rangle>0 .
\]

It remains to prove the bounds in (ii). For $|\theta|\ge3$ we have $\gamma_\mu''=\mathsf e(\mu)\gamma_\mu$, so $\gamma_\mu$ is a multiple of $e^{-\sqrt{\mathsf e(\mu)}|\theta|}$ on each side, and $\sqrt{\mathsf e(\mu)}\ge\frac34\kappa_c$ if $\mu$ is small. For $|\theta|\le3$ the function $\gamma_\mu$ is bounded in $C^1$, because it is bounded in $H^2$, and the higher derivatives are obtained from the equation.
\end{proof}

For $0<\mu\le\mu_0$ we define
\begin{equation}\label{eq:kappa0}
\kappa_0=\sqrt{\mathsf e(\mu)}=\kappa_c+\cO(\mu^2),\qquad h=\mu\kappa_0,\qquad \gamma=\gamma_\mu,\qquad \varpi=\frac{W_0'\,\gamma}{U_0-\ii\mu}=-V^{(\mu)}\gamma.
\end{equation}
Then
\begin{equation}\label{eq:mode}
\gamma''-\kappa_0^2\gamma=\varpi,\qquad h\varpi+\ii\kappa_0(U_0\varpi-W_0'\gamma)=0 ,
\end{equation}
since $h+\ii\kappa_0U_0=\ii\kappa_0(U_0-\ii\mu)$. In other words, if $\Gamma t$ is the natural time of the layer and $\vartheta$ is $\kappa_0$ times the coordinate along it, the function $e^{h\Gamma t+\ii\vartheta}\varpi(\theta)$ solves the Euler equation linearised at the shear flow $U_0$, with growth rate $h$. The wavenumber $\kappa_c$ is marginal, and those slightly smaller, $\kappa_0(\mu)$ with $\mu>0$, are unstable. The vorticity $\varpi$ of this mode is supported in $\mathsf B$, away from the point $\theta=0$ where $U_0$ vanishes. This is the advantage of taking $W_0$ constant near the centre: there is no critical-layer singularity as $h\to0$. By Lemma~\ref{lem:emu}(ii),
\begin{equation}\label{eq:modesym}
\varpi(-\theta)=\overline{\varpi(\theta)},\qquad \gamma(0)\in\R,\qquad \gamma(0)\ge\tfrac12\phi_c(0)>0\ \text{ if $\mu$ is small.}
\end{equation}

\subsection{Resolvent estimates}\label{sub:resolvent}
Let $\ell\ne0$ be an integer, which will be a wavenumber along the layer, and let $\Delta_\ell=\dth^2-\ell^2\kappa_0^2$. Its inverse on the line, on bounded functions, is
\[
\Dl\ell f=-\frac1{2|\ell|\kappa_0}\int e^{-|\ell|\kappa_0|\theta-\theta'|}f(\theta')\dd\theta' .
\]
For instance, \eqref{eq:mode} says that $\Dl1\varpi=\gamma$. Let $c_1=\kappa_c/2$. We use the norms and the operators
\[
\|f\|_b=\max_{b'\le b}\sup_\theta|\dth^{b'}f|\,e^{c_1|\theta|},\qquad \mathsf H_{j\ell}=\Delta_\ell+V^{(j\mu/\ell)}=\mathsf K_{j\mu/\ell}-\ell^2\kappa_0^2.
\]

\begin{lemma}\label{lem:resolvent}
Let $j_*\in\N$. There is $\mu_*(j_*)>0$ such that, if $0<\mu\le\mu_*(j_*)$ and $1\le j,|\ell|\le j_*$, the equation $\mathsf H_{j\ell}\upsilon=f$, with $\|f\|_b<\infty$ for all $b$, satisfies:
\begin{enumerate}[label=(\roman*)]
\item if $|\ell|\ge2$, it has a unique bounded solution, and $\|\upsilon\|_b\le C\|f\|_b$;
\item if $|\ell|=1$ and $j\ge2$, it has a unique bounded solution, and $\|\upsilon\|_b\le C\mu^{-2}\|f\|_b$;
\item if $j=\ell=1$ and $\int\gamma f=0$, it has a unique bounded solution with $\int\gamma\upsilon=0$, and $\|\upsilon\|_b\le C\|f\|_b$. The same holds for $\ell=-1$ with $\bar\gamma$ in place of $\gamma$.
\end{enumerate}
Here $C=C(b,j_*)$. Moreover
\begin{equation}\label{eq:secular}
\varsigma:=\int\frac{\gamma\,\varpi}{h+\ii\kappa_0U_0}\dd\theta=\frac{\mathsf e'(\mu)}{\kappa_0}\int\gamma^2\dd\theta=-\frac{2c_2}{\kappa_0}\,\mu\,(1+\cO(\mu)).
\end{equation}
\end{lemma}
\begin{proof}
We first prove the bounds in $L^2$, then we include the weights and the derivatives, and finally we prove \eqref{eq:secular}. If $\mu$ is small, depending on $j_*$, the numbers $j\mu/\ell$ are smaller than $\mu_0$.

\para{$L^2$ bounds, $|\ell|\ge2$}
If $\mu$ is small, $\ell^2\kappa_0^2\ge3\kappa_c^2$, so the distance from $\ell^2\kappa_0^2$ to the spectrum of the self-adjoint operator $\mathsf K_0$ is at least $2\kappa_c^2$. Since $\|V^{(j\mu/\ell)}-V_0\|_{L^\infty}\le C\mu$, the operator $\mathsf H_{j\ell}$ has a bounded inverse.

\para{$L^2$ bounds, $|\ell|=1$}
Since $V^{(-\mu')}=\overline{V^{(\mu')}}$, it suffices to take $\ell=1$. Let $\mu_j=j\mu$. Because of the symmetry of $\mathsf K_{\mu_j}$ with respect to the bilinear form, the projection $\Pi_{\mu_j}$ satisfies $\int(\Pi_{\mu_j}f)g=\int f\,\Pi_{\mu_j}g$. Its range is spanned by $\gamma_{\mu_j}$, and it follows that
\begin{equation}\label{eq:projection}
\Pi_{\mu_j}f=\frac{\int\gamma_{\mu_j}f}{\int\gamma_{\mu_j}^2}\,\gamma_{\mu_j},\qquad \int\gamma_{\mu_j}^2=1+\cO(\mu).
\end{equation}
The number $\kappa_0^2=\mathsf e(\mu)$ lies inside the circle $\mathcal C$ of the proof of Lemma~\ref{lem:emu}, at distance at least $\frac14\kappa_c^2$ from it. For $s$ inside $\mathcal C$ the operator
\[
\mathsf S_j(s)=\frac1{2\pi\ii}\oint_{\mathcal C}(\mathsf K_{\mu_j}-s')^{-1}\frac{\dd s'}{s'-s}
\]
commutes with $\mathsf K_{\mu_j}$ and satisfies $(\mathsf K_{\mu_j}-s)\mathsf S_j(s)=1-\Pi_{\mu_j}$ and $\mathsf S_j(s)\Pi_{\mu_j}=0$; and $\mathsf S_j(\kappa_0^2)$ is bounded uniformly in $\mu$. On the range of $\Pi_{\mu_j}$ the operator $\mathsf H_{j1}=\mathsf K_{\mu_j}-\kappa_0^2$ is the multiplication by $\mathsf e(j\mu)-\mathsf e(\mu)$.

If $j=1$ this number is zero. If $\int\gamma f=0$, the function $\upsilon=\mathsf S_1(\kappa_0^2)f$ is a solution, with $\Pi_\mu\upsilon=0$, that is, $\int\gamma\upsilon=0$; it is the only one in $L^2$ with this property. If $j\ge2$, by Lemma~\ref{lem:emu},
\[
\mathsf e(\mu)-\mathsf e(j\mu)=c_2(j^2-1)\mu^2+\cO(\mu^4)\ge c_2\mu^2
\]
if $\mu$ is small, and $\mathsf H_{j1}$ is invertible, with an inverse of size $C\mu^{-2}$.

\para{Weights and derivatives}
A bounded solution of the homogeneous equation $\mathsf H_{j\ell}\upsilon=0$ solves $\upsilon''=\ell^2\kappa_0^2\upsilon$ for $|\theta|\ge3$, so it decays exponentially and is in $L^2$. Hence the uniqueness among bounded functions follows from the uniqueness in $L^2$. Let $C_*$ be the constant of the $L^2$ bound, that is, $C$ or $C\mu^{-2}$. Since $\|f\|_{L^2}\le C\|f\|_0$, the equation gives $\|\upsilon\|_{H^2}\le CC_*\|f\|_0$, and in particular $\sup|\upsilon|\le CC_*\|f\|_0$. We write $\upsilon=\Dl\ell(f-V^{(j\mu/\ell)}\upsilon)$. The function $V^{(j\mu/\ell)}\upsilon$ is supported in $\mathsf B$, so $\|f-V^{(j\mu/\ell)}\upsilon\|_0\le CC_*\|f\|_0$. The kernel of $\Dl\ell$ decays at rate $|\ell|\kappa_0>c_1$, and therefore $\Dl\ell$ is bounded from the norm $\|\cdot\|_0$ to the norm $\|\cdot\|_1$. This proves the bound for $b\le1$, and the higher derivatives are obtained from the equation.

\para{Formula \eqref{eq:secular}}
We have $\partial_\mu V^{(\mu)}=-\ii W_0'/(U_0-\ii\mu)^2$. Differentiating the equation for $\gamma_\mu$ in $\mu$, multiplying by $\gamma_\mu$ and integrating, we get
\[
\mathsf e'(\mu)\int\gamma_\mu^2\dd\theta=-\ii\int\frac{W_0'\,\gamma_\mu^2}{(U_0-\ii\mu)^2}\dd\theta .
\]
On the other hand, $h+\ii\kappa_0U_0=\ii\kappa_0(U_0-\ii\mu)$, so
\[
\varsigma=\frac1{\ii\kappa_0}\int\frac{W_0'\,\gamma^2}{(U_0-\ii\mu)^2}\dd\theta .
\]
This gives the second equality of \eqref{eq:secular}. The third one follows from $\mathsf e'(\mu)=-2c_2\mu+\cO(\mu^3)$ and \eqref{eq:projection}.
\end{proof}

We now reformulate these estimates in terms of the vorticity, which is the form in which they will be used in Section~\ref{sec:stage2}.

\begin{lemma}\label{lem:linearKH}
Let $j_*\in\N$, $0<\mu\le\mu_*(j_*)$ and $1\le j,|\ell|\le j_*$, and let $S(\theta)$ be smooth and supported in $\mathsf B$.
\begin{enumerate}[label=(\roman*)]
\item If $|\ell|\ge2$, or if $|\ell|=1$ and $j\ge2$, the equation $jh\,\xi+\ii\ell\kappa_0(U_0\xi-W_0'\Dl\ell\xi)=S$ has a unique solution $\xi$ supported in $\mathsf B$, and $\|\xi\|_b\le C\|S\|_b$ if $|\ell|\ge2$, $\|\xi\|_b\le C\mu^{-2}\|S\|_b$ if $|\ell|=1$.
\item There is a unique pair $(\dot a,\xi')$, with $\dot a\in\mathbb C$, $\xi'$ supported in $\mathsf B$ and $\int\gamma\,\Dl1\xi'=0$, such that
\[
\dot a\,\varpi+h\xi'+\ii\kappa_0(U_0\xi'-W_0'\Dl1\xi')=S .
\]
We have $\dot a=\varsigma^{-1}\int\gamma S/(h+\ii\kappa_0U_0)$, $|\dot a|\le C\mu^{-1}\|S\|_0$ and $\|\xi'\|_b\le C(\|S\|_b+|\dot a|)$.
\end{enumerate}
Here $C=C(b,j_*)$, and $\dot a$ and the solutions depend linearly on $S$.
\end{lemma}
\begin{proof}
Let $\upsilon=\Dl\ell\xi$. Since $jh+\ii\ell\kappa_0U_0=\ii\ell\kappa_0(U_0-\ii j\mu/\ell)$, the equation in (i) is equivalent to
\[
\mathsf H_{j\ell}\upsilon=\frac{S}{jh+\ii\ell\kappa_0U_0},\qquad \xi=\frac{S+\ii\ell\kappa_0W_0'\upsilon}{jh+\ii\ell\kappa_0U_0}=\frac{S}{jh+\ii\ell\kappa_0U_0}-V^{(j\mu/\ell)}\upsilon .
\]
On $\mathsf B$ the denominator is, in modulus, at least $2|\ell|\kappa_0$. Now (i) follows from Lemma~\ref{lem:resolvent}. For (ii) we argue in the same way with $S-\dot a\varpi$ in place of $S$; the compatibility condition $\int\gamma(S-\dot a\varpi)/(h+\ii\kappa_0U_0)=0$ determines $\dot a$, and \eqref{eq:secular} gives its size.
\end{proof}

\begin{remark}\label{rem:constants}
The proof only uses that the constants $\kappa_c$, $c_2$ and $\phi_c(0)$ are positive, and not their values. For the profile $W_0(\theta)=s(3-\theta)\,s(3+\theta)$, where $s$ is the smooth step with $s(x)=e^{-1/x}/(e^{-1/x}+e^{-1/(1-x)})$ for $0<x<1$, a numerical integration of the equations gives
\[
\kappa_c=0.25642,\qquad \kappa_c^2=0.06575,\qquad \phi_c(0)=0.2960,\qquad c_2=0.01728+0.02083=0.03811,
\]
where the two terms of $c_2$ are those of the formula in the proof of Lemma~\ref{lem:emu}, and $\varsigma/h\to-2c_2/\kappa_c^2=-1.159$ as $\mu\to0$.
\end{remark}

\section{Second stage: the nearly marginal wave}\label{sec:stage2}

At the time $t_B$ the layer is, in the core, the shear flow of Section~\ref{sec:shear}. We now perturb it with its unstable mode. We use the notation $\kappa_0,h,\gamma,\varpi,\Delta_\ell$ of that section with $\mu=\Lambda^{-16}$, which is eventually smaller than any fixed positive number, and $r=\Lambda^{-28}$, so that $h^2\ll r\ll h^{3/2}$. The main result of this section is Proposition~\ref{prop:stage2}.

\subsection{A short window of time}\label{sub:shortwindow}
The second stage takes place in
\[
t_B<t<t_f:=t_B+\Lambda^{-180} .
\]
By Lemma~\ref{lem:linear}(ii) we have $t_f<t_b$, so the profiles of the first stage exist during all this time, and there $\mathsf w=\mathsf p=1$. Observe that $h\Gamma=\kappa_0\Lambda^{184}$, so a wave which grows at rate $h\Gamma$ is multiplied during the second stage by $e^{\kappa_0\Lambda^{4}}$. In this section classes $\cO(\delta)$ refer to the region $\mathcal R((t_B,t_f))$ and to the fields
\[
\mathcal V_{\mathrm{II}}=\{\Lambda^{-150}\partial_t,\ \partial_{z_1},\ \partial_{z_2},\ \dth\}.
\]
A function that is $\cO(\delta)$ in the first stage is also $\cO(\delta)$ in the second. We call \emph{core} the set $\mathcal K$ of the points with $|z_1|,|z_2|<\frac12$ and $|\theta|<L-1$, and \emph{rings} the set $\mathsf B_P=\{\theta:2\le\dist(\theta,P\Z)\le3\}$. All the functions are $P$-periodic in $\theta$, so what we say about the core is also true in its translates by multiples of $P$. What remains of the set $|z_1|,|z_2|<\frac12$ is the \emph{far region} $\mathcal K'$, where $\dist(\theta,P\Z)\ge L-1$.

\begin{lemma}[Freezing]\label{lem:freeze}
If $F=\cO(\Lambda^a)$ in the first stage, then $F-F(t_B,\cdot)=\cO(\Lambda^{a-149})$ in the second.
\end{lemma}
\begin{proof}
Let $F^*=F-F(t_B,\cdot)$. Since $\partial_tF=\cO(\Lambda^{a+1})$ in the first stage, integrating in time we get $|F^*|\le L^n\Lambda^{a+1-180}$ for some $n$, and the same holds for its derivatives in $z$ and $\theta$. The derivatives which contain at least one field $\Lambda^{-150}\partial_t=\Lambda^{-149}(\Lambda^{-1}\partial_t)$ are those of $F$, and the factor $\Lambda^{-149}$ is explicit.
\end{proof}

Let $X^{\mathrm b}=(A^{\mathrm b},Z^{\mathrm b})$ be the pair of Proposition~\ref{prop:stage1}, for some $n$, and $\Phi^{\mathrm b}=\Bo Z^{\mathrm b}$. This is the base flow of the second stage. At $t=t_B$ we have $\Psi=\Id$ and $Y_a=z_a$, so $\Gm=\Id$, $y_1=1$, $y_2=0$, $\kappa=1$ and $\Lp_{\mathrm r}=2\nu^{-1}\partial_{z_1}\dth+\nu^{-2}(\partial_{z_1}^2+\partial_{z_2}^2)$. Hence at that time $\NS Z^{\mathrm b}=\In^2Z^{\mathrm b}+\cO(\nu^{-1})$, and
\[
d_1\Phi^{\mathrm b}=(\dth+\nu^{-1}\partial_{z_1})\Phi^{\mathrm b}=\In Z^{\mathrm b}+\cO(\nu^{-1}\Lambda^{C_0}),\qquad d_2\Phi^{\mathrm b}=\nu^{-1}\partial_{z_2}\Phi^{\mathrm b}=\cO(\nu^{-1}\Lambda^{C_0}),
\]
where the exponent $C_0$ comes from the slow part of $\Phi^{\mathrm b}$. We have $\nu^{-1}\Lambda^{C_0}=\Lambda^{211-q}\le\Lambda^{-149}$. By \eqref{eq:dBo}, $d_a\Phi^{\mathrm b}=\cO(1)$ in the first stage. Therefore Proposition~\ref{prop:stage1}(ii)--(iii), where $\theta\,\av Z^{\mathrm b}=\cO(\nu^{-2}\Lambda^{C_0})$, and Lemma~\ref{lem:freeze} give, in the core,
\begin{equation}\label{eq:frozen}
\begin{gathered}
A^{\mathrm b}=0,\qquad d_1\Phi^{\mathrm b}=U_0(\theta)+\cO(\Lambda^{-149}),\qquad d_1Z^{\mathrm b}=W_0'(\theta)+\cO(\Lambda^{-149}),\\
d_2\Phi^{\mathrm b},\ d_2Z^{\mathrm b}=\cO(\Lambda^{-149}),\qquad\text{and}\quad d_aZ^{\mathrm b}=0\ \text{ if }\theta\notin\mathsf B .
\end{gathered}
\end{equation}

\subsection{Waves}\label{sub:waves}
Let $Y_2$ be the second label of Lemma~\ref{lem:labels}, and $p_a=\partial_{z_a}Y_2$. We introduce the phase along the layer and the amplitude
\begin{equation}\label{eq:wavephase}
\vartheta=\nu\kappa_0Y_2(t,z),\qquad \varrho(t)=e^{h\Gamma(t-t_f)}\le1 .
\end{equation}
The perturbation will be a finite sum of terms $\varrho^je^{\ii\ell\vartheta}F$, where $F$ is a function of $(t,z,\theta)$. Since the equations are quadratic, products of the unstable wave, which has $j=1$ and $\ell=\pm1$, generate terms with
\[
(j,\ell)\in\mathcal J=\{(j,\ell)\in\Z^2:\ |\ell|\le j,\ j-\ell\ \text{even}\}.
\]
We call $j$ the \emph{degree} and $\ell$ the \emph{wavenumber} of the term. A \emph{family} is a collection $F=(F_{j\ell})_{(j,\ell)\in\mathcal J}$ of functions $F_{j\ell}(t,z,\theta)$ on $\mathcal R((t_B,t_f))$, $P$-periodic in $\theta$, which vanish for all $j$ larger than some number that does not depend on the configuration, and it represents the function
\begin{equation}\label{eq:family}
\sum_{(j,\ell)\in\mathcal J}\varrho^{\,j}e^{\ii\ell\vartheta}F_{j\ell}(t,z,\theta).
\end{equation}
The component $(0,0)$ corresponds to the base flow. The factor $\varrho^j$ is always kept outside of the components: it is not $\cO(1)$ with respect to $\mathcal V_{\mathrm{II}}$, because $\Lambda^{-150}\partial_t\varrho=\kappa_0\Lambda^{34}\varrho$. Let $\Cj F(t,z,\theta)=\overline{F(t,-z,-\theta)}$. We only consider families of potentials $A_{j\ell}$, vorticities $Z_{j\ell}$ and stream functions $\Phi_{j\ell}$ that represent real functions with the right parity, odd for the potential and even for the other two:
\begin{equation}\label{eq:famsym}
F_{j,-\ell}=\overline{F_{j\ell}}\ \text{ in the three cases},\qquad \Cj A_{j\ell}=-A_{j\ell},\qquad \Cj Z_{j\ell}=Z_{j\ell},\qquad \Cj\Phi_{j\ell}=\Phi_{j\ell}.
\end{equation}
Indeed, $\vartheta$ is odd in $z$. It is therefore enough to construct the components with $\ell\ge0$.

The operators of Section~\ref{sec:profiles} act on the components as
\begin{equation}\label{eq:operatorsk}
\begin{gathered}
d_a^\ell F=d_aF+\ii\ell\kappa_0p_aF,\qquad \bk FK^{\ell,\ell'}=d_1^\ell F\,d_2^{\ell'}K-d_2^\ell F\,d_1^{\ell'}K,\qquad \Lp^\ell F=\Gm^{ab}d_a^\ell d_b^\ell F,\\
\Tr_{j\ell}F=\Tr F+\big(jh\Gamma+\ii\ell\kappa_0\nu e_2\big)F .
\end{gathered}
\end{equation}
By this we mean that
\begin{equation}\label{eq:rules}
\begin{gathered}
d_a(e^{\ii\ell\vartheta}F)=e^{\ii\ell\vartheta}d_a^\ell F,\qquad \Lp(e^{\ii\ell\vartheta}F)=e^{\ii\ell\vartheta}\Lp^\ell F,\qquad \Tr(\varrho^je^{\ii\ell\vartheta}F)=\varrho^je^{\ii\ell\vartheta}\Tr_{j\ell}F,\\
\bk{e^{\ii\ell\vartheta}F}{e^{\ii\ell'\vartheta}K}=e^{\ii(\ell+\ell')\vartheta}\bk FK^{\ell,\ell'},
\end{gathered}
\end{equation}
which follows from $\nu^{-1}\partial_{z_a}\vartheta=\kappa_0p_a$, $(\partial_t+\hat v\cdot\nabla_z)\vartheta=\kappa_0\nu e_2$ and $\varrho'=h\Gamma\varrho$. The identities of Lemma~\ref{lem:averages} are inherited. In particular, applying them to $e^{\ii\ell\vartheta}F$ and $e^{-\ii\ell\vartheta}K$ we get
\begin{equation}\label{eq:avk}
\begin{gathered}
\av\bk FK^{\ell,-\ell}=\nu^{-1}\,\partial_{z_b}\av\big(\varepsilon^{ab}d^\ell_aF\,K\big),\\
\av\big(\bk F{\Lp^{-\ell}K}^{\ell,-\ell}+\bk K{\Lp^\ell F}^{-\ell,\ell}\big)=\nu^{-2}\,\partial_{z_b}\partial_{z_i}\av\,\mathcal Q_\ell^{bi}(F,K),
\end{gathered}
\end{equation}
with $\mathcal Q_\ell^{bi}(F,K)=\varepsilon^{ab}\Gm^{il}(d_a^\ell F\,d_l^{-\ell}K+d_a^{-\ell}K\,d_l^\ell F)$. The operators in \eqref{eq:operatorsk} commute with $\Cj$, except $d_a^\ell$, which anticommutes with it; so the brackets and the products respect the symmetries \eqref{eq:famsym}.

\subsubsection*{The stream function}
The operator $\Bo$ of Section~\ref{sub:streamofvorticity} is \emph{not} inherited in this sense: it is a sum of powers of $\In^2\Lp_{\mathrm r}$, and $\Lp_{\mathrm r}$ is not small on functions which contain the factor $e^{\ii\ell\vartheta}$. For each wavenumber we need another approximate inverse. If $\ell\ne0$, let $\Dp\ell$ be the inverse of $\Delta_\ell=\dth^2-\ell^2\kappa_0^2$ on $P$-periodic functions. At $t=t_B$ we have $p_1=0$ and $p_2=1$, so $\Lp^\ell=(\dth+\nu^{-1}\partial_{z_1})^2+(\ii\ell\kappa_0+\nu^{-1}\partial_{z_2})^2$. By Lemma~\ref{lem:freeze}, in the second stage
\[
\Lp^\ell=\Delta_\ell+\Lp^\ell_{\mathrm r}\qquad\text{with}\quad \Lp^\ell_{\mathrm r}=\cO(\Lambda^{-149}).
\]
As in \eqref{eq:Bo}, we define
\begin{equation}\label{eq:Bol}
\Bo^\ell Z=\sum_{i=0}^J\Xi_i,\qquad \Xi_0=\Dp\ell Z,\qquad \Xi_{i+1}=-\Dp\ell\Lp^\ell_{\mathrm r}\Xi_i,\qquad\text{so that}\quad \Lp^\ell\Bo^\ell Z=Z+\Lp^\ell_{\mathrm r}\Xi_J .
\end{equation}
The kernel of $\Dp\ell$ is the sum of the translates of that of $\Dl\ell$ by the multiples of $P$, and is bounded by $C\exp(-|\ell|\kappa_0\dist(\theta-\theta',P\Z))$. Since $|\ell|\kappa_0>c_1=\kappa_c/2$, it follows that $\Dp\ell$, and therefore $\Bo^\ell$, is $\cO(1)$ for constant weights and also for weights of the form $\delta\,e^{-c_1\dist(\theta,P\Z)}$ with $\delta$ constant. If $Z=\cO(\Lambda^a)$ is supported in the rings, we may use the second kind of weights, and by (E3)
\begin{equation}\label{eq:farphi}
\Bo^\ell Z\ \text{ is negligible in the far region }\mathcal K'\qquad(\ell\ne0).
\end{equation}
For $\ell=0$ we put $\Bo^0=\Bo$.

\subsubsection*{The residuals}
Let $X=(A_{j\ell},Z_{j\ell})$ be a pair of families and let $\Phi_{j\ell}=\Bo^\ell Z_{j\ell}$. The residuals of $X$ are the families
\begin{equation}\label{eq:famres}
\begin{aligned}
R_A[X]_{j\ell}&=\Tr_{j\ell}A_{j\ell}+\Gamma\sum\bk{\Phi_{j'\ell'}}{A_{j''\ell''}}^{\ell',\ell''},\\
R_Z[X]_{j\ell}&=\Tr_{j\ell}Z_{j\ell}+\Gamma\sum\Big(\bk{\Phi_{j'\ell'}}{Z_{j''\ell''}}^{\ell',\ell''}-\bk{A_{j'\ell'}}{\Lp^{\ell''}A_{j''\ell''}}^{\ell',\ell''}\Big),
\end{aligned}
\end{equation}
where the sums run over all the pairs of elements of $\mathcal J$ with $(j',\ell')+(j'',\ell'')=(j,\ell)$. If the degrees in $X$ are at most $j_*$, those in the residuals are at most $2j_*$. For $(j,\ell)=(0,0)$ the only term in the sums is the one with $(j',\ell')=(j'',\ell'')=(0,0)$, and since $\sigma=0$ for $t\ge t_B$ we get the residuals \eqref{eq:RA}--\eqref{eq:RZ} of $X_{00}$. Thus \emph{the waves do not modify the base flow}, and what we know about it from Proposition~\ref{prop:stage1} remains true.

The next lemma explains the meaning of the residuals. It is an identity, in which the functions $\Phi_{j\ell}$ may be arbitrary, and no property of the operators $\Bo^\ell$ is involved. The factor $\eta$ will be used to switch on the waves. For a family $F$ and a smooth function $\eta(t)$ we write
\begin{equation}\label{eq:famsum}
\fsum F=\sum_{(j,\ell)}(\eta\varrho)^je^{\ii\ell\vartheta}F_{j\ell},\qquad \fsum F'=\sum_{(j,\ell),\,j\ge1}j\,\eta'\varrho\,(\eta\varrho)^{j-1}e^{\ii\ell\vartheta}F_{j\ell} .
\end{equation}

\begin{lemma}[Increments of a family]\label{lem:waveincrements}
Let $(\Phi_{j\ell})$, $(A_{j\ell})$, $(Z_{j\ell})$ be families, let $R_A$, $R_Z$ be given by \eqref{eq:famres} with these $\Phi_{j\ell}$, and let $E_{j\ell}=\Lp^\ell\Phi_{j\ell}-Z_{j\ell}$. Then the functions $\Phi=\fsum{\Phi_{j\ell}}$ and $\mathbf A=\fsum{A_{j\ell}}$ satisfy
\begin{align*}
\Tr\mathbf A+\Gamma\bk\Phi{\mathbf A}&=\fsum{R_A}+\fsum{A_{j\ell}}',\\
\Tr\Lp\Phi+\Gamma\bk\Phi{\Lp\Phi}-\Gamma\bk{\mathbf A}{\Lp\mathbf A}&=\fsum{R_Z}+\fsum{Z_{j\ell}}'+\Tr\fsum{E_{j\ell}}+\Gamma\bk\Phi{\fsum{E_{j\ell}}}.
\end{align*}
\end{lemma}
\begin{proof}
Since $\eta\varrho$ depends only on $t$ and $(\eta\varrho)'=h\Gamma\,\eta\varrho+\eta'\varrho$, the rules \eqref{eq:rules} give
\[
\Lp\fsum F=\fsum{\Lp^\ell F_{j\ell}},\qquad \Tr\fsum F=\fsum{\Tr_{j\ell}F_{j\ell}}+\fsum F',
\]
and, since $(\eta\varrho)^{j'}(\eta\varrho)^{j''}=(\eta\varrho)^{j'+j''}$, the bracket of $\fsum F$ and $\fsum K$ is the sum over $(j,\ell)$ of $(\eta\varrho)^je^{\ii\ell\vartheta}$ times the sum of $\bk{F_{j'\ell'}}{K_{j''\ell''}}^{\ell',\ell''}$ over $(j',\ell')+(j'',\ell'')=(j,\ell)$. The first formula follows, and also the second one after writing $\Lp\Phi=\fsum{Z_{j\ell}}+\fsum{E_{j\ell}}$.
\end{proof}

\subsection{The linear problem}\label{sub:linearproblem}
Let $\ell\ne0$ and let $\xi(t,z,\theta)$ be $P$-periodic in $\theta$ and supported in the rings. In the core we define
\begin{equation}\label{eq:Lw}
\Lw_{j\ell}\xi=\Gamma^{-1}\partial_t\xi+jh\,\xi+\ii\ell\kappa_0\big(U_0\,\xi-W_0'\,\Dp\ell\xi\big).
\end{equation}
The next two lemmas show that $\Gamma\,\Lw_{j\ell}$ is the main part of the linearised equations for the component $(j,\ell)$, and that $\Lw_{j\ell}$ can be inverted approximately.

\begin{lemma}\label{lem:linmodel}
Let $\ell\neq0$, and let $\xi=\cO(\Lambda^a)$ be supported in the rings and in $|z_1|,|z_2|\le\frac14$. The function
\[
\Tr_{j\ell}\xi+\Gamma\Big(\bk{\Phi^{\mathrm b}}{\xi}^{0,\ell}+\bk{\Bo^\ell\xi}{Z^{\mathrm b}}^{\ell,0}\Big)
\]
is equal to $\Gamma\,\Lw_{j\ell}\xi+\cO(\Lambda^{a+51})$ in the core, and is negligible in the far region.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:freeze}, $y_2$, $p_1$ and $p_2-1$ are $\cO(\Lambda^{-149})$. Hence $d_2^\ell=\ii\ell\kappa_0+\cO(\Lambda^{-149})$, and by \eqref{eq:frozen}, in the core,
\begin{align*}
\bk{\Phi^{\mathrm b}}{\xi}^{0,\ell}&=d_1\Phi^{\mathrm b}\,d_2^\ell\xi-d_2\Phi^{\mathrm b}\,d_1^\ell\xi=\ii\ell\kappa_0U_0\,\xi+\cO(\Lambda^{a-149}),\\
\bk{\Bo^\ell\xi}{Z^{\mathrm b}}^{\ell,0}&=d_1^\ell\Bo^\ell\xi\,d_2Z^{\mathrm b}-d_2^\ell\Bo^\ell\xi\,d_1Z^{\mathrm b}=-\ii\ell\kappa_0W_0'\,\Dp\ell\xi+\cO(\Lambda^{a-149}),
\end{align*}
because $\Bo^\ell\xi=\Dp\ell\xi+\cO(\Lambda^{a-149})$. We multiply by $\Gamma=\Lambda^{200}$. The terms of $\Tr_{j\ell}\xi$ are $\partial_t\xi+jh\Gamma\xi$, which are part of $\Gamma\Lw_{j\ell}\xi$, and $\hat v\cdot\nabla_z\xi+\nu e_1\dth\xi+\ii\ell\kappa_0\nu e_2\xi=\cO(\Lambda^{a-1})$. In the far region $\xi=0$ and $\Bo^\ell\xi$ is negligible by \eqref{eq:farphi}.
\end{proof}

\begin{lemma}[Solver]\label{lem:solver2}
Let $(j,\ell)\in\mathcal J$ with $\ell\ne0$, and let $S=\cO(\Lambda^a)$ be $P$-periodic in $\theta$ and supported in the rings and in $|z_1|,|z_2|\le\frac14$. There is $\xi=\cO(\Lambda^{a+\mathsf c_{j\ell}})$, with the same periodicity and supports, such that $\Lw_{j\ell}\xi=S+\cO(\Lambda^{a-18})$ in the core, where
\[
\mathsf c_{j\ell}=66\ \text{ if }j=1;\qquad \mathsf c_{j\ell}=32\ \text{ if }|\ell|=1,\ j\ge3;\qquad \mathsf c_{j\ell}=0\ \text{ if }|\ell|\ge2 .
\]
If $\Cj S=S$, we may take $\Cj\xi=\xi$. The degree $j$ is supposed to be bounded independently of the configuration.
\end{lemma}
\begin{proof}
Taking complex conjugates we may suppose $\ell>0$. We look for $\xi$ supported in $\mathsf B$ in the central period $|\theta|\le P/2$, and we extend it by periodicity. If $\xi=\cO(\Lambda^b)$ for some $b$, then in the core $\Dp\ell\xi$ is equal to $\Dl\ell$ applied to the restriction of $\xi$ to the central period, plus the contributions of the other periods. The latter are negligible, because the distance between the supports is at least $P-3-(L-1)\ge 6L$. So in $\Lw_{j\ell}$ we may work with functions on the line, supported in $\mathsf B$, and with $\Dl\ell$ in place of $\Dp\ell$. The variables $t,z$ are now parameters. Eventually $\mu=\Lambda^{-16}\le\mu_*(j_*)$, where $j_*$ is a bound for the degree, and we can use Lemma~\ref{lem:linearKH}. The solutions given by that lemma depend linearly on $S$, through operators that do not depend on $t$ and $z$; so the derivatives in $t$ and $z$ of the solutions are the solutions for the derivatives of $S$, and the bounds of the lemma in the norms $\|\cdot\|_b$, for all $b$, are bounds in the classes $\cO$.

If $j\ge2$, let $\xi$ be the solution of part (i), whose cost is $C\mu^{-2}=C\Lambda^{32}$ if $\ell=1$ and $C$ if $\ell\ge2$. Then $\Lw_{j\ell}\xi-S$ is, up to negligible terms, $\Gamma^{-1}\partial_t\xi=\cO(\Lambda^{-200+150+32+a})$.

If $j=1$, then $\ell=1$. Let $(\dot\alpha,\xi')$ be the pair given by part (ii), now functions of $(t,z)$ and $(t,z,\theta)$, and let $\xi=\alpha\varpi+\xi'$ with $\alpha(t,z)=\Gamma\int_{t_B}^t\dot\alpha\dd t'$. By \eqref{eq:mode} and $\Dl1\varpi=\gamma$, the terms that contain $\alpha$ without derivatives cancel, and $\Gamma^{-1}\partial_t\alpha=\dot\alpha$. So $\Lw_{1,1}\xi=S+\Gamma^{-1}\partial_t\xi'$, up to negligible terms. We have $\dot\alpha,\xi'=\cO(\mu^{-1}\Lambda^a)=\cO(\Lambda^{a+16})$. So the error is $\cO(\Lambda^{-200+150+16+a})$. Taking the primitive in time gains the factor $\Lambda^{-150}$, because the interval is shorter than that, and the field $\Lambda^{-150}\partial_t$ gives back the function multiplied by $\Lambda^{-150}$. Hence $\alpha=\cO(\Lambda^{200-150+16+a})=\cO(\Lambda^{a+66})$.

Finally, $\Lw_{j\ell}$ commutes with $\Cj$, because $U_0$ and $W_0'$ are odd and real. If $\Cj S=S$, we replace $\xi$ by $\frac12(\xi+\Cj\xi)$.
\end{proof}

\subsection{Sizes and iteration}\label{sub:sizes}
We now fix the size of each component. We use the exponents
\begin{equation}\label{eq:exponents}
\begin{array}{c|ccc}
 & j=1 & j=3,5,7,\dots & j=2,4,6,\dots\\\hline
\mathsf a_j\ \text{(components)} & 32 & 32 & 24\\
\mathsf b_j\ \text{(residuals)} & -34 & 0 & 8
\end{array}
\end{equation}
The delicate cases in this count of powers are the resonant components $j=|\ell|=1$ and those with $|\ell|=1$, $j\ge3$, where the inverse of the linear problem costs $\mu^{-2}$.

\begin{definition}\label{def:XY}
Let $a\in\R$. We denote by $\mathsf X(a)$ the set of the pairs of families $X=(A_{j\ell},Z_{j\ell})_{j\ge1}$ with the symmetries \eqref{eq:famsym}, such that $A_{j\ell},Z_{j\ell}=\cO(\Lambda^{a+\mathsf a_j})$, and:
\begin{enumerate}[label=(\roman*)]
\item in the core, $A_{j\ell}=0$, and $Z_{j\ell}=0$ if $\theta\notin\mathsf B$;
\item if $\ell\ne0$, $A_{j\ell}=0$ everywhere, and $Z_{j\ell}$ is supported in the rings and in $|z_1|,|z_2|\le\frac14$;
\item if $\ell=0$, $A_{j0},Z_{j0}$ are supported in $|z_1|,|z_2|\le1$ and $\nu^2\av Z_{j0}=\cO(\Lambda^{C_0+a+\mathsf a_j})$.
\end{enumerate}
We denote by $\mathsf Y(a)$ the set of the pairs of families $S=(S^A_{j\ell},S^Z_{j\ell})_{j\ge1}$ with the corresponding symmetries, $\Cj S^A_{j\ell}=-S^A_{j\ell}$ and $\Cj S^Z_{j\ell}=S^Z_{j\ell}$, of size $\cO(\Lambda^{200+a+\mathsf b_j})$, and such that:
\begin{enumerate}[label=(\roman*)]
\item in the core, $S^A_{j\ell}=0$, and $S^Z_{j\ell}=0$ if $\theta\notin\mathsf B$;
\item if $\ell\ne0$, both functions are supported in $|z_1|,|z_2|\le\frac14$ and are negligible in the far region;
\item if $\ell=0$, both functions are supported in $|z_1|,|z_2|\le1$ and $\nu^2\av S^Z_{j0}=\cO(\Lambda^{C_0+200+a+\mathsf b_j})$.
\end{enumerate}
\end{definition}

If $X\in\mathsf X(a)$ and $\Phi_{j\ell}=\Bo^\ell Z_{j\ell}$, then
\begin{equation}\label{eq:dPhi}
d_b^\ell\Phi_{j\ell}=\cO(\Lambda^{a+\mathsf a_j})\qquad(b=1,2).
\end{equation}
This is clear if $\ell\ne0$. If $\ell=0$, only the derivatives $d_b$ of the slow part of $\Phi_{j0}$ appear, with a factor $\nu^{-1}$, and $\nu^{-1}\Lambda^{C_0}\le1$, as in \eqref{eq:dBo}.

\begin{lemma}[Quadratic terms]\label{lem:quadwaves}
Let $X\in\mathsf X(a)$ and $X'\in\mathsf X(a')$, with stream functions $\Phi_{j\ell}$ and $\Phi'_{j\ell}$. The pair of families
\begin{align*}
S^A_{j\ell}&=\Gamma\sum\Big(\bk{\Phi_{j'\ell'}}{A'_{j''\ell''}}^{\ell',\ell''}+\bk{\Phi'_{j''\ell''}}{A_{j'\ell'}}^{\ell'',\ell'}\Big),\\
S^Z_{j\ell}&=\Gamma\sum\Big(\bk{\Phi_{j'\ell'}}{Z'_{j''\ell''}}^{\ell',\ell''}+\bk{\Phi'_{j''\ell''}}{Z_{j'\ell'}}^{\ell'',\ell'}\\
&\hspace{4.2em}-\bk{A_{j'\ell'}}{\Lp^{\ell''}A'_{j''\ell''}}^{\ell',\ell''}-\bk{A'_{j''\ell''}}{\Lp^{\ell'}A_{j'\ell'}}^{\ell'',\ell'}\Big),
\end{align*}
where the sums run over $(j',\ell')+(j'',\ell'')=(j,\ell)$ with $j',j''\ge1$, is an element of $\mathsf Y(a+a'+56)$.
\end{lemma}
\begin{proof}
We check the size, the supports and the averages. The symmetries are clear.

\para{Size}
By \eqref{eq:dPhi} the brackets are $\cO(\Lambda^{a+\mathsf a_{j'}+a'+\mathsf a_{j''}})$, and it suffices to see that $\mathsf a_{j'}+\mathsf a_{j''}\le56+\mathsf b_{j'+j''}$. If $j'$ and $j''$ are odd, this is $32+32=56+8$. If one of them is odd and the other one is even, then $j'+j''\ge3$ is odd and it is $32+24=56+0$. If both are even, $24+24<56+8$.

\para{Supports}
In the core the functions $A_{j\ell}$ vanish, and the derivatives $d_b^\ell Z_{j\ell}$, $b=1,2$, vanish if $\theta\notin\mathsf B$. Every term contains one of these factors, or the corresponding ones for $X'$; this is property (i). Let $\ell\ne0$. Then $\ell'\ne0$ or $\ell''\neq0$. A component with wavenumber different from zero has no magnetic part, its vorticity is supported in the rings, its stream function is negligible in the far region by \eqref{eq:farphi}, and all these functions are supported in $|z_1|,|z_2|\le\frac14$. This gives property (ii). If $\ell=0$, in each bracket at least one factor is supported in $|z_1|,|z_2|\le1$.

\para{Averages}
Let $\ell=0$, so that $\ell''=-\ell'$. In the region $|z_1|,|z_2|<2$ we write $Z_{j'\ell'}=\Lp^{\ell'}\Phi_{j'\ell'}-E_{j'\ell'}$, where $E_{j'\ell'}=\cO(\Lambda^{-J-1+a+\mathsf a_{j'}})$: this function is $\Lp^{\ell'}_{\mathrm r}\Xi_J$ if $\ell'\ne0$, and $E_{\mathrm f}[Z_{j'0}]$ if $\ell'=0$, by Lemma~\ref{lem:Bo}. We do the same for $X'$. By \eqref{eq:avk} and \eqref{eq:dPhi}, for each pair of indices
\[
\nu^2\Gamma\av\Big(\bk{\Phi_{j'\ell'}}{\Lp^{\ell''}\Phi'_{j''\ell''}}^{\ell',\ell''}+\bk{\Phi'_{j''\ell''}}{\Lp^{\ell'}\Phi_{j'\ell'}}^{\ell'',\ell'}\Big)=\cO(\Lambda^{200+a+\mathsf a_{j'}+a'+\mathsf a_{j''}}),
\]
and the same holds for the terms with $A$ and $A'$, which exist only if $\ell'=\ell''=0$. This is better than what we need, by the factor $\Lambda^{C_0}$. The averages of the brackets that contain an error $E_{j'\ell'}$ or $E'_{j''\ell''}$ have a factor $\nu^{-1}$ by the first formula of \eqref{eq:avk}, so that $\nu^2\Gamma$ times these averages is $\cO(\nu\Gamma\Lambda^{-J-1+a+\mathsf a_{j'}+a'+\mathsf a_{j''}})$, which is much smaller, because $J\ge8q$.
\end{proof}

Let $\chi_{\mathrm w}(z)$ be an even cut-off, equal to $1$ if $|z_1|,|z_2|\le\frac18$ and supported in $|z_1|,|z_2|\le\frac14$. The \emph{first wave} is the pair of families $X^{\mathrm w}$ with
\begin{equation}\label{eq:firstwave}
Z^{\mathrm w}_{1,1}=-r\,\chi_{\mathrm w}(z)\,\varpi(\theta),\qquad Z^{\mathrm w}_{1,-1}=\overline{Z^{\mathrm w}_{1,1}}
\end{equation}
(with $\varpi$ extended by periodicity) and all other components equal to zero. Since $r=\Lambda^{-60+32}$ and by \eqref{eq:modesym}, $X^{\mathrm w}\in\mathsf X(-60)$. The sign has been chosen so that the wave creates an elliptic point at the origin, and not a hyperbolic one.

\begin{proposition}[Second stage]\label{prop:stage2}
Let $X^{\mathrm b}$ be the pair of Proposition~\ref{prop:stage1}, for some $n$. For every $n'\in\N$ there is a pair of families $X$ with $X_{00}=X^{\mathrm b}$, with degrees at most $2^{n'}$, such that
\[
(X_{j\ell})_{j\ge1}-X^{\mathrm w}\in\mathsf X(-64),\qquad \big(R_A[X]_{j\ell},R_Z[X]_{j\ell}\big)_{j\ge1}\in\mathsf Y(-64-n').
\]
\end{proposition}
\begin{proof}
We start from the first wave and correct the residual iteratively.

\para{The first approximation}
Let $X$ have the components $X_{00}=X^{\mathrm b}$ and $(X_{j\ell})_{j\ge1}=X^{\mathrm w}$. If $j=1$, the residual consists of the linear terms. Those of the vorticity are described by Lemma~\ref{lem:linmodel}. By \eqref{eq:mode}, $\Lw_{1,1}(\chi_{\mathrm w}\varpi)$ is negligible in the core, so the residual is $\cO(\Lambda^{51-28})$ there and negligible in the far region, and it is less than $\Lambda^{200-64-34}$. By \eqref{eq:frozen} it vanishes in the core if $\theta\notin\mathsf B$. The residual of the potential is $\Gamma\bk{\Phi_{1,\pm1}}{A^{\mathrm b}}^{\pm1,0}$; it vanishes in the core and is negligible in the far region. If $j=2$ the residual is quadratic in $X^{\mathrm w}$, and by Lemma~\ref{lem:quadwaves}, applied with $X=X'=X^{\mathrm w}$, it satisfies the conditions in the definition of $\mathsf Y(-60-60+56)=\mathsf Y(-64)$. If $j\ge3$ it is zero. So the residual is in $\mathsf Y(-64)$. The degrees in $X$ are at most $1$.

\para{The iterative step}
Suppose that the residual $S$ of $X$ is in $\mathsf Y(a)$, with $a\le-64$, that $(X_{j\ell})_{j\ge1}\in\mathsf X(-60)$, and that the degrees in $X$ are at most $j_*$, a number that does not depend on the configuration. We define a correction $X'$, with the degrees of $S$, which are at most $2j_*$, as follows. If $\ell\neq 0$, we put $A'_{j\ell}=0$, and $Z_{j\ell}'$ is the solution given by Lemma~\ref{lem:solver2} for the source which is equal to $-\Gamma^{-1}S^Z_{j\ell}$ for $|\theta|<L-1$ and is extended by periodicity. This source is supported in the rings by property (i) of $\mathsf Y(a)$, and what is left out is negligible. If $\ell=0$, then $j\ge2$ and we set
\[
(A'_{j0},Z'_{j0})=-(jh\Gamma)^{-1}(S^A_{j0},S^Z_{j0}).
\]
Since $(h\Gamma)^{-1}=\cO(\Lambda^{-184})$, the costs are compatible with the table \eqref{eq:exponents}: $X'\in\mathsf X(a)$, because
\begin{gather*}
\mathsf b_1+66=32=\mathsf a_1,\qquad \mathsf b_j+32=32=\mathsf a_j\ \ (|\ell|=1,\ j\ge3),\\
\mathsf b_j\le\mathsf a_j\ \ (|\ell|\ge2),\qquad 200+\mathsf b_j-184=24=\mathsf a_j\ \ (\ell=0).
\end{gather*}
If $\ell=0$, the averages are divided by the same factor $jh\Gamma$, so $\nu^2\av Z'_{j0}=\cO(\Lambda^{C_0+200+a+\mathsf b_j-184})=\cO(\Lambda^{C_0+a+\mathsf a_j})$, which is property (iii) of $\mathsf X(a)$. The other properties are inherited from those of $S$ and from Lemma~\ref{lem:solver2}.

The new residual, that of the pair with components $X_{00}=X^{\mathrm b}$ and $X_{j\ell}+X'_{j\ell}$ for $j\ge1$, has three parts.

(1) \emph{The old residual $S$ and the linear terms on $X'$.} Let $\ell\ne0$. In the core, by Lemmas~\ref{lem:linmodel} and~\ref{lem:solver2}, the sum of these terms for the vorticity is $\cO(\Lambda^{200-18+a+\mathsf b_j})+\cO(\Lambda^{51+a+\mathsf a_j})$; it vanishes if $\theta\notin\mathsf B$, because each term contains $S^Z_{j\ell}$, $Z'_{j\ell}$ or a derivative of $Z^{\mathrm b}$; and it is negligible in the far region. For the potential we have $S^A_{j\ell}+\Gamma\bk{\Phi'_{j\ell}}{A^{\mathrm b}}^{\ell,0}$, which vanishes in the core and is negligible in the far region.

Let $\ell=0$. The terms $jh\Gamma X'_{j0}$ cancel $S_{j0}$. There remain $\partial_t$, $\hat v\cdot\nabla_z$ and $\nu e_1\dth$ applied to $X'_{j0}$, which give $\cO(\Lambda^{150+a+\mathsf a_j})$, and the brackets with the base flow. By \eqref{eq:onephase} and \eqref{eq:dBo}, as in the proof of Lemma~\ref{lem:gain}, these are $\cO(\Lambda^{411-q+a+\mathsf a_j})$. All these terms have property (i), because in the core each of them contains $A'_{j0}$ or $A^{\mathrm b}$, which vanish there, or a derivative of $Z'_{j0}$ or of $Z^{\mathrm b}$, which vanish there if $\theta\notin\mathsf B$. As for the averages multiplied by $\nu^2$, the terms with $\partial_t$ and $\hat v\cdot\nabla_z$ contribute $\cO(\Lambda^{150+C_0+a+\mathsf a_j})$, the term $\nu e_1\dth$ has zero average, and the brackets with the base flow contribute $\cO(\Lambda^{200+a+\mathsf a_j})$, by the argument of Lemma~\ref{lem:gain}.

These terms are in $\mathsf Y(a-1)$, because $200-18\le199$ and
\begin{gather*}
51+\mathsf a_j\le199+\mathsf b_j\ \text{ for all }j,\qquad 150+24\le199+8,\\
411-q+24\le199+8,\qquad 200+24\le C_0+199+8 .
\end{gather*}

(2) \emph{Products of $X'$ with $(X_{j\ell})_{j\ge1}\in\mathsf X(-60)$.} By Lemma~\ref{lem:quadwaves} they are in $\mathsf Y(a-60+56)=\mathsf Y(a-4)$.

(3) \emph{Products of $X'$ with itself.} They are in $\mathsf Y(2a+56)\subset\mathsf Y(a-8)$, because $a\le-64$.

Therefore the new residual is in $\mathsf Y(a-1)$, and $X'\in\mathsf X(a)\subset\mathsf X(-64)$. We repeat this step $n'$ times, starting with $a=-64$. The degrees at most double in each step, so at the end they are at most $2^{n'}$. In particular Lemma~\ref{lem:solver2} has only been used for degrees $j\le2^{n'}$, a number that does not depend on the configuration.
\end{proof}

\begin{remark}[On the condition $h^2\ll r\ll h^{3/2}$]\label{rem:rh}
In Section~\ref{sub:newpump} the wave will be used as a pump in an interval of time of length $(h\Gamma)^{-1}$ in which $\varrho$ is of order one. The elliptic point rotates at a rate of the order of $\sqrt r\,\Gamma$, and we want it to be much larger than the rate of change $h\Gamma$; hence the condition $r\gg h^2$. The other condition comes from the way in which we count. The quadratic terms of the wave are at most of size $r^2\Gamma$, and those with $(j,\ell)=(2,0)$ are divided by $2h\Gamma$. So we bound the mean flow by $r^2/h$, and its interaction with the wave produces, at third order, a component with $|\ell|=1$ of size at most $r\cdot(r^2/h)\cdot h^{-2}=r^3h^{-3}$. This is smaller than the wave if $r\ll h^{3/2}$; with our choice it is of the order of $\Lambda^{-36}\ll\Lambda^{-28}$.

These bounds are not sharp. By \eqref{eq:mode}, to leading order the quadratic terms with $(j,\ell)=(2,0)$ add up to $-2h\Gamma r^2\,\dth\big(W_0'|\gamma|^2/(U_0^2+\mu^2)\big)$: they contain a factor $h$, which cancels the one in the denominator. The vorticity of the mean flow is therefore
\[
Z_{2,0}\simeq r^2\,\dth\Big(\frac{W_0'\,|\gamma|^2}{U_0^2+\mu^2}\Big),
\]
of size $r^2$, like the second harmonic, and the third-order component has size $r^3h^{-2}$, that is, $\Lambda^{-52}$. This suggests that the condition $r\ll h$ is sufficient, but we have not examined the higher orders, and we do not use this cancellation: the exponents in \eqref{eq:exponents} correspond to the bounds of the previous paragraph.
\end{remark}

\section{Proof of the one-step proposition}\label{sec:assembly}

In this section we put the two stages together, we define the new layer, and we verify the properties (a)--(d) of Proposition~\ref{prop:step}. The integers $q,R_1,R_2,J$ are those of \eqref{eq:integers}.

\subsection{Assembly of the two stages}\label{sub:layer}
Let $X^{\mathrm b}=(A^{\mathrm b},Z^{\mathrm b})$ be the pair of Proposition~\ref{prop:stage1} with $n=R_1$, and let $X=(A_{j\ell},Z_{j\ell})$ be the pair of families of Proposition~\ref{prop:stage2} with $n'=R_1+144$, so that $X_{00}=X^{\mathrm b}$. All its degrees are at most $2^{R_1+144}$, a number that depends only on $k$. With the function $s$ of \eqref{eq:pulses}, let
\[
\eta_{\mathrm b}(t)=s\Big(\Lambda\big(t-\tau_0-\tfrac1{2L}\big)\Big),\qquad \eta_{\mathrm w}(t)=s\big(\Lambda^{182}(t-t_B)-1\big).
\]
The function $\eta_{\mathrm b}$ switches on the layer before the first pulse, which starts at $\tau_1-\Lambda^{-1}\ge\tau_0+\frac1L-\Lambda^{-1}$, and $\eta_{\mathrm w}$ switches on the waves just after the collision, in the interval $[t_B+\Lambda^{-182},t_B+2\Lambda^{-182}]$. For $t<t_f$ we define
\begin{equation}\label{eq:layer}
\begin{aligned}
\Phi&=\eta_{\mathrm b}\,\Bo Z^{\mathrm b}+\sum_{j\ge1}(\eta_{\mathrm w}\varrho)^je^{\ii\ell\vartheta}\,\Bo^\ell Z_{j\ell},\qquad
\mathbf A=\eta_{\mathrm b}A^{\mathrm b}+A_{\mathrm{ext}}+\sum_{j\ge1}(\eta_{\mathrm w}\varrho)^je^{\ii\ell\vartheta}A_{j\ell},\\
\tilde\varphi^{(1)}&=\Gamma\lambda^{-2}\,\pb\Phi,\qquad\tilde\psi^{(1)}=\Gamma\lambda^{-2}\,\pb{\mathbf A}.
\end{aligned}
\end{equation}
Here and below the sums run over $(j,\ell)\in\mathcal J$, and each term is extended by zero to the times at which its cut-off vanishes. These are $C^\infty$ functions on $(-\infty,t_f)\times\R^2$, which vanish for $t\le\tau_0+\frac1{2L}$. The profiles are supported in $|z_1|,|z_2|\le3$, so $\tilde\varphi^{(1)}$ and $\tilde\psi^{(1)}$ are supported in $|x|\le\frac1{8L}$. By \eqref{eq:famsym}, by the parities of Proposition~\ref{prop:stage1} and of Lemmas~\ref{lem:labels} and~\ref{lem:Bo}, and since $z_2\chi_2(z)$ is odd, $\tilde\varphi^{(1)}$ is real and even and $\tilde\psi^{(1)}$ is real and odd in $x$.

We separate the \emph{slow part} of the stream function,
\begin{equation}\label{eq:slowpart}
\Phi_{\mathrm s}=\eta_{\mathrm b}\,\Sl[\nu^2\av Z^{\mathrm b}]+\sum_{j\ge2,\,\ell=0}(\eta_{\mathrm w}\varrho)^j\,\Sl[\nu^2\av Z_{j0}],
\end{equation}
from the rest, $\Phi-\Phi_{\mathrm s}$, which is supported in $|z_1|,|z_2|\le1$. The coefficients $\Sl[\,\cdot\,]$ in \eqref{eq:slowpart} are $\cO(\Lambda^{C_0})$, and those of $\Phi-\Phi_{\mathrm s}$, that is, $\NS Z^{\mathrm b}$, $\NS Z_{j0}$ and $\Bo^\ell Z_{j\ell}$ with $\ell\ne0$, are $\cO(1)$.

For functions of $(t,x)$ we use the classes with respect to the fields
\[
\mathcal V_\lambda=\{\lambda^{-1}\partial_t,\ \lambda^{-1}\partial_{x_1},\ \lambda^{-1}\partial_{x_2}\}\qquad\text{and}\qquad \mathcal V_{\mathrm s}=\{\Lambda^{-185}\partial_t,\ \Lambda^{-185}\partial_{x_1},\ \Lambda^{-185}\partial_{x_2}\}.
\]
If $F=\cO(\Lambda^a)$ in the first stage, or $F$ is one of the functions $(\eta_{\mathrm w}\varrho)^je^{\ii\ell\vartheta}F'$ with $F'=\cO(\Lambda^a)$ in the second stage, then $\pb F=\cO(\Lambda^a)$ with respect to $\mathcal V_\lambda$. If in addition $F$ is slow and $\ell=0$, then $\pb F=\cO(\Lambda^a)$ with respect to $\mathcal V_{\mathrm s}$. This follows from the chain rule. By \eqref{eq:gradient}, $\lambda^{-1}\nabla_x$ acts on the profiles as $\Psi^{-T}d$, which is $\cO(1)$, also on the terms with $e^{\ii\ell\vartheta}$ by \eqref{eq:rules}; and on slow functions $\nabla_x$ is $\Lambda\Psi^{-T}\nabla_z$. As for $\partial_t$ with $x$ fixed, it acts as $\partial_t+\dot z\cdot\nabla_z$, with $\dot z=-\Psi^{-1}\Psi'z=\cO(1)$. This costs at most $\Lambda^{150}$ on the profiles, and at most $\nu L^{n}$, for some $n$, on the phases $\nu Y_1$ and $\vartheta=\nu\kappa_0Y_2$; and $\partial_t$ costs at most $\Lambda^{184}L^n$ on $\eta_{\mathrm b}$, $\eta_{\mathrm w}$ and $\varrho$, because $h\Gamma=\kappa_0\Lambda^{184}$. All these numbers are smaller than $\lambda$, and those which do not involve the phases are smaller than $\Lambda^{185}$.

\subsection{The forces}\label{sub:theforces}
We first estimate the forces that correspond to $\tilde\varphi^{(1)}$ and $\tilde\psi^{(1)}$.

\begin{lemma}\label{lem:forces}
Let $\fF^{(1)},\fG^{(1)}$ be the increments produced by $(\tilde\varphi^{(1)},\tilde\psi^{(1)})$ for $t<t_f$. Each of their derivatives of order at most $k$ is, eventually, at most $\Lambda^{-1}$ in absolute value.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pullback}, $\fF^{(1)}=\Gamma\pb{\mathbf F}$ and $\fG^{(1)}=\Gamma\lambda^{-2}\pb{\mathbf G}$, where $\mathbf F$ and $\mathbf G$ are the functions in \eqref{eq:increments}. We write each of them as the sum of a \emph{fast} part, which we want to be $\cO(\Lambda^{-R_1})$ in the sense of the previous paragraph, with respect to $\mathcal V_\lambda$ after the pull-back, and a \emph{slow} part.

\para{Before the waves $(t\le t_B+\Lambda^{-182})$}
We apply Lemma~\ref{lem:residuals} to $A=\eta_{\mathrm b}A^{\mathrm b}$ and $Z=\eta_{\mathrm b}Z^{\mathrm b}$. The operator $\Bo$ commutes with the multiplication by functions of $t$, and $\eta_{\mathrm b}=1$ when $\sigma\ne0$. So the fast parts of $\mathbf G$ and $\mathbf F$ are
\begin{align*}
&\eta_{\mathrm b}R_A[X^{\mathrm b}]+\eta_{\mathrm b}'A^{\mathrm b}+(\eta_{\mathrm b}^2-\eta_{\mathrm b})\,\Gamma\bk{\Bo Z^{\mathrm b}}{A^{\mathrm b}},\\
&\eta_{\mathrm b}R_Z[X^{\mathrm b}]+\eta_{\mathrm b}'Z^{\mathrm b}+(\eta_{\mathrm b}^2-\eta_{\mathrm b})\,\Gamma\big(\bk{\Bo Z^{\mathrm b}}{Z^{\mathrm b}}-\bk{A^{\mathrm b}}{\Lp A^{\mathrm b}}\big)\\
&\hspace{12em}+\Tr\big(\eta_{\mathrm b}E_{\mathrm f}[Z^{\mathrm b}]\big)+\eta_{\mathrm b}^2\,\Gamma\bk{\Bo Z^{\mathrm b}}{E_{\mathrm f}[Z^{\mathrm b}]}.
\end{align*}
By Proposition~\ref{prop:stage1}(i), $R_A,R_Z=\cO(\Lambda^{-R_1-1}\mathsf p)=\cO(\Lambda^{-R_1})$. The terms with $\eta_{\mathrm b}'$ or $\eta_{\mathrm b}^2-\eta_{\mathrm b}$ are supported in times $t\in I_1$ before the first pulse, where $X^{\mathrm b}$ is $\cO(\mathsf w_1)$ and $\mathsf w_1\le\Lambda^{1-q^2}$ by \eqref{eq:initialweight}. Since $\eta_{\mathrm b}'=\cO(\Lambda)$ and $\Gamma=\Lambda^{200}$, these terms are $\cO(\Lambda^{201-q^2})$, and $q^2-201\ge R_1$. Finally, $E_{\mathrm f}[Z^{\mathrm b}]=\cO(\Lambda^{-J-1})$, $\Tr$ costs at most a factor $\Lambda$ and $d_a\Bo Z^{\mathrm b}=\cO(1)$. So the last two terms are $\cO(\Lambda^{200-J})$, and $J-200\ge R_1$.

The slow parts are the functions $\mathrm s_G$ and $\mathrm s_F$ of Lemma~\ref{lem:residuals}. We have $\sigma=\cO(\Lambda)$ and $A_{\mathrm{ext}}=\cO(\Gamma^{-1}\nu\Lambda)=\cO(\Lambda^{q-200})$, while $\Sl[\nu^2\av Z]=\cO(\Lambda^{C_0})$ and $E_{\mathrm s}[Z]=\cO(\nu^{-2}\Lambda^{C_0})=\cO(\Lambda^{212-2q})$ by Lemma~\ref{lem:Bo}(ii). On slow functions the bracket is $\nu^{-2}\br\cdot\cdot_z$ and $\Lp$ is $\cO(\nu^{-2})$, and $\Tr$ costs a factor $\Lambda$. Therefore
\begin{align*}
\mathrm s_G&=\cO(\Lambda^{q-199})+\cO(\Gamma\nu^{-2}\Lambda^{C_0}\Lambda^{q-200})=\cO(\Lambda^{q-199})+\cO(\Lambda^{212-q})=\cO(\Lambda^{q-199}),\\
\mathrm s_F&=\cO(\Lambda^{213-2q})+\cO(\Gamma\nu^{-2}\Lambda^{C_0}\Lambda^{212-2q})+\cO(\Gamma\nu^{-4}\Lambda^{2q-400})\\
&=\cO(\Lambda^{213-2q})+\cO(\Lambda^{624-4q})+\cO(\Lambda^{-196-2q})=\cO(\Lambda^{-q}).
\end{align*}

\para{With the waves $(t_B\le t<t_f)$}
There are no pulses, $A_{\mathrm{ext}}=0$ and $\eta_{\mathrm b}=1$. We apply Lemma~\ref{lem:waveincrements} with $\eta=\eta_{\mathrm w}$ and $\Phi_{j\ell}=\Bo^\ell Z_{j\ell}$. We write the function $\fsum{E_{j\ell}}$ of that lemma as $E+E_{\mathrm s}$, where
\begin{equation}\label{eq:fasterror}
E=\eta_{\mathrm b}E_{\mathrm f}[Z^{\mathrm b}]+\sum_{j\ge1,\,\ell\ne0}(\eta_{\mathrm w}\varrho)^je^{\ii\ell\vartheta}\Lp^\ell_{\mathrm r}\Xi_J[Z_{j\ell}]+\sum_{j\ge2,\,\ell=0}(\eta_{\mathrm w}\varrho)^jE_{\mathrm f}[Z_{j0}]
\end{equation}
is the sum of the fast errors, $\Xi_J[Z_{j\ell}]$ being the last term of \eqref{eq:Bol}, and $E_{\mathrm s}$ is the sum of the slow errors of the components with $\ell=0$, the base flow included. By Lemma~\ref{lem:Bo} and \eqref{eq:Bol}, $E$ is supported in $|z_1|,|z_2|\le1$ and its coefficients are $\cO(\Lambda^{-J-1})$, whereas $E_{\mathrm s}=\cO(\nu^{-2}\Lambda^{C_0})=\cO(\Lambda^{212-2q})$ does not improve when $J$ grows, but vanishes if $|z_1|,|z_2|\le2$. In particular $\bk{\Phi}{E_{\mathrm s}}=\bk{\Phi_{\mathrm s}}{E_{\mathrm s}}$.

The fast parts of $\mathbf G$ and $\mathbf F$ are therefore
\[
\fsum{R_A[X]}+\fsum{A_{j\ell}}',\qquad \fsum{R_Z[X]}+\fsum{Z_{j\ell}}'+\Tr E+\Gamma\bk\Phi E .
\]
For $j=0$ the residuals are $\cO(\Lambda^{-R_1})$ as before. For $j\ge1$, by Proposition~\ref{prop:stage2} and since $\mathsf b_j\le8$, they are $\cO(\Lambda^{200-64-(R_1+144)+8})=\cO(\Lambda^{-R_1})$. The terms $\fsum{A_{j\ell}}'$ and $\fsum{Z_{j\ell}}'$ contain $\eta_{\mathrm w}'\varrho$. When $\eta_{\mathrm w}'\ne0$ we have $t_f-t\ge\frac12\Lambda^{-180}$, so $\varrho\le\exp(-\frac12\kappa_0\Lambda^4)$, which is negligible, and it is negligible after multiplication by any power of $\Lambda$. In the terms with $E$, $\Tr$ costs at most $\Lambda^{185}$ and $d_a\Phi=\cO(1)$, so these terms are $\cO(\Lambda^{200-J})$. The slow part of $\mathbf G$ is zero, and that of $\mathbf F$ is
\[
\Tr E_{\mathrm s}+\Gamma\bk{\Phi_{\mathrm s}}{E_{\mathrm s}}=\cO(\Lambda^{185+212-2q})+\cO(\Gamma\nu^{-2}\Lambda^{C_0}\Lambda^{212-2q})=\cO(\Lambda^{397-2q})+\cO(\Lambda^{624-4q})=\cO(\Lambda^{-q}).
\]

\para{Conclusion}
At most $k$ derivatives of the fast parts cost $\lambda^k=\Lambda^{qk}$, and the factor in front is at most $\Gamma=\Lambda^{200}$; since $R_1=q(k+1)$, the result is $\cO(\Lambda^{200+qk-R_1})=\cO(\Lambda^{200-q})$. At most $k$ derivatives of the slow parts cost $\Lambda^{185k}$. In $\fF^{(1)}$ the slow part is $\cO(\Lambda^{200-q})$, and in $\fG^{(1)}$ it is $\cO(\Lambda^{200-2q+q-199})=\cO(\Lambda^{1-q})$. So the result is $\cO(\Lambda^{200-q+185k})$. Since $q=1000(k+2)$, everything is $\cO(\Lambda^{-2})$, and eventually at most $\Lambda^{-1}$.
\end{proof}

\subsection{The vorticity in the new core}\label{sub:core}
Let $t_B<t<t_f$ and $|x|\le\frac32\lambda^{-1}$. By Lemma~\ref{lem:freeze}, $\Psi^{-1}-\Id$ and $\nabla_zY_1-(1,0)$ are eventually smaller than $\Lambda^{-148}$. Hence $|z_1|,|z_2|<\frac12$ and, since $Y_1(t,0)=0$, $|\theta|=\nu|Y_1|<2$. In that region $\mathbf A=0$, $Z^{\mathrm b}=1$ and $Z_{j\ell}=0$ for $j\ge1$, by Proposition~\ref{prop:stage1}(iii) and property (i) of Definition~\ref{def:XY}; that is, \emph{no wave has vorticity there}. Since $E_{\mathrm s}=0$,
\begin{equation}\label{eq:corevorticity}
\tilde\psi^{(1)}=0,\qquad \Delta\tilde\varphi^{(1)}=\Gamma\,\pb{(\Lp\Phi)}=\Gamma\,(1+\pb{E})\qquad\text{for }t_B<t<t_f,\ |x|\le\tfrac32\lambda^{-1},
\end{equation}
where $E$ is the sum \eqref{eq:fasterror} of the fast errors. Property (c) requires the vorticity to be \emph{exactly} constant, so we correct the stream function. We define $E$ by \eqref{eq:fasterror} for all $t<t_f$, where the terms with waves are zero for $t\le t_B$, and we put
\begin{equation}\label{eq:correction}
\tilde\varphi^{(2)}=\tilde\varphi^{(1)}-v,\qquad v(t,x)=\pb{\chi_2}(t,x)\,\frac{\Gamma}{2\pi}\int_{\R^2}\log|x-x'|\,\pb E(t,x')\dd x' .
\end{equation}
Since $\pb{\chi_2}=1$ in the region above,
\begin{equation}\label{eq:constantcore}
\Delta\tilde\varphi^{(2)}=\Gamma\qquad\text{for }t_B<t<t_f,\ |x|\le\tfrac32\lambda^{-1}.
\end{equation}
The correction is very small. Indeed, $\pb E=\cO(\Lambda^{-J-1})$ with respect to $\mathcal V_\lambda$ and is supported in $|x|\le1$, the logarithm is integrable on bounded sets, and the convolution commutes with derivatives; so $v=\cO(\Lambda^{199-J})$ with respect to $\mathcal V_\lambda$. Since $J=R_2+q$ and $q\ge199$,
\begin{equation}\label{eq:vsize}
v=\cO(\Lambda^{-R_2}).
\end{equation}
Moreover $v$ is even in $x$ and, like $\tilde\varphi^{(1)}$, it vanishes for $t\le\tau_0+\frac1{2L}$ and for $|x|>\frac1{8L}$.

\subsection{Mollification}\label{sub:moll}
Property (b) of Proposition~\ref{prop:step} asks for a bound for each derivative of $\tilde\varphi$, of any order $j$, with a constant $A_j$ that depends only on $(k,c)$. Statements that hold eventually give this only for finitely many derivatives at a time. We overcome this difficulty by regularising the stream function at a scale slightly smaller than $\lambda^{-1}$.

Let $\beta\in C_c^\infty((-\frac12,\frac12))$ be a fixed even function with integral $1$, and let $\varepsilon=\lambda^{-1}\Lambda^{-1}$. For each of the three variables $e\in\{t,x_1,x_2\}$ let $S_e$ be the convolution in this variable with $\varepsilon^{-1}\beta(\cdot/\varepsilon)$. We define
\begin{equation}\label{eq:moll}
\mathbf S_e=1-(1-S_e)^{R_2},\qquad \mathbf S=\mathbf S_t\mathbf S_{x_1}\mathbf S_{x_2} .
\end{equation}

\begin{lemma}\label{lem:moll}
The operator $\mathbf S$ has the following properties.
\begin{enumerate}[label=(\roman*)]
\item If $F=\cO(\Lambda^a)$ with respect to $\mathcal V_\lambda$, then $\mathbf SF=\cO(\Lambda^a)$ and $\mathbf SF-F=\cO(\Lambda^{a-R_2})$.
\item If all the derivatives of $F$ of order $2$ are bounded by $K$, those of $\mathbf SF$ of order $j\ge2$ are bounded by $C_j\,\varepsilon^{-(j-2)}K$, where $C_j$ depends only on $j$ and $R_2$.
\item It preserves parity in $x$, and it leaves constants invariant.
\end{enumerate}
The value of $\mathbf SF$ at the point $(t,x)$ depends only on those of $F$ at the points $(t',x')$ with $|t-t'|$, $|x_1-x_1'|$ and $|x_2-x_2'|$ at most $\frac12R_2\varepsilon$. Consequently, if the hypothesis of \textup{(i)} or \textup{(ii)} holds only for $t<t_*$, the conclusion holds for $t\le t_*-R_2\varepsilon$.
\end{lemma}
\begin{proof}
We denote also by $e$ the unit vector in the direction of the variable $e$. The operators $S_e$ are bounded by $\int|\beta|$ in the supremum norm, and commute with each other and with derivatives. Since $\int\beta=1$,
\[
(1-S_e)F(y)=\int\big(F(y)-F(y-\varepsilon\rho e)\big)\beta(\rho)\dd\rho=\varepsilon\int\!\!\int_0^1\rho\,\beta(\rho)\,(\partial_eF)(y-\varepsilon\rho\rho' e)\dd\rho'\dd\rho .
\]
Hence $1-S_e$ is $\cO(\varepsilon\lambda)=\cO(\Lambda^{-1})$ with respect to $\mathcal V_\lambda$. Since $1-\mathbf S_e=(1-S_e)^{R_2}$ and
\[
1-\mathbf S=(1-\mathbf S_t)+\mathbf S_t(1-\mathbf S_{x_1})+\mathbf S_t\mathbf S_{x_1}(1-\mathbf S_{x_2}),
\]
this proves (i). For (ii), note that $\mathbf S_e$ is a linear combination, with coefficients that depend only on $R_2$, of $S_e,S_e^2,\dots,S_e^{R_2}$, without a term with the identity. We write a derivative of order $j$ as a derivative of order $j-2$ of one of order $2$, and we transfer the former to the kernels; in the variable $e$, $\partial_e^iS_e$ is bounded by $\varepsilon^{-i}\int|\beta^{(i)}|$. Finally, (iii) holds because $\beta$ is even and $S_e1=1$, and the last statement because $S_e$ moves the points by at most $\frac12\varepsilon$.
\end{proof}

\subsection{Definition of the new layer, and proof of (a) and (b)}\label{sub:ab}
Let
\begin{equation}\label{eq:window}
t_0'=t_f-\frac2{h\Gamma},\qquad t_1'=t_f-\frac1{h\Gamma},\qquad\text{so that}\quad e^{-2}\le\varrho\le e^{-1}\ \text{ on }[t_0',t_1'].
\end{equation}
Since $(h\Gamma)^{-1}=\kappa_0^{-1}\Lambda^{-184}$, eventually $t_B+\frac12\Lambda^{-180}<t_0'$, so that $\eta_{\mathrm w}=1$ near $[t_0',t_1']$, and $t_1'-t_0'=(h\Gamma)^{-1}\le L^{-1}$. Let $\eta_{\mathrm f}$ be a smooth function of time, with $\eta_{\mathrm f}=1$ for $t\le t_f-\frac1{2h\Gamma}$ and $\eta_{\mathrm f}=0$ for $t\ge t_f-\frac1{4h\Gamma}$. We define
\begin{equation}\label{eq:final}
\tilde\varphi=\mathbf S\big(\eta_{\mathrm f}\,\tilde\varphi^{(2)}\big),\qquad \tilde\psi=\eta_{\mathrm f}\,\tilde\psi^{(1)},
\end{equation}
where the functions in brackets are extended by zero to $t\ge t_f$. These are $C^\infty$ functions on $\R\times\R^2$. Eventually $R_2\varepsilon\le\frac1{2h\Gamma}$ and $R_2\varepsilon\le\frac1{8L}$. By the last statement of Lemma~\ref{lem:moll}, for $t\le t_1'$ we have
\[
\tilde\varphi=\mathbf S\tilde\varphi^{(2)},\qquad \tilde\psi=\tilde\psi^{(1)},
\]
and the cut-off $\eta_{\mathrm f}$ plays no role; for later times Proposition~\ref{prop:step} asks for nothing except smoothness and the supports. The functions $\tilde\varphi$ and $\tilde\psi$ are supported in $t\ge\tau_0+\frac1{2L}-R_2\varepsilon>t_0$ and $|x|\le\frac1{8L}+R_2\varepsilon\le\frac1{4L}$, $\tilde\varphi$ is even and $\tilde\psi$ is odd in $x$, and $t_0<t_0'<t_1'<t_f<t_b<t_1$.

\para{Property \textup{(a)}}
Let $\mathsf v=\tilde\varphi-\tilde\varphi^{(1)}$. For $t\le t_1'$ we have $\mathsf v=(\mathbf S-1)\tilde\varphi^{(2)}-v$. By \eqref{eq:slowpart}, $\Phi$ has coefficients $\cO(\Lambda^{C_0})$, so $\tilde\varphi^{(1)}=\cO(\Gamma\lambda^{-2}\Lambda^{C_0})=\cO(\Lambda^{410-2q})$, and by \eqref{eq:vsize} $\tilde\varphi^{(2)}=\cO(1)$. More precisely, Lemma~\ref{lem:moll}(i) gives $(\mathbf S-1)\tilde\varphi^{(2)}=\cO(\Lambda^{-R_2})$, and therefore
\begin{equation}\label{eq:vbound}
\mathsf v=\cO(\Lambda^{-R_2})\quad\text{with respect to }\mathcal V_\lambda,\ \text{for }t\le t_1'.
\end{equation}
In $|x|\le\frac1{4L}$, where all the functions are supported, $\psi=0$ and $\Delta\varphi$ is constant. Hence, for $t\le t_1'$,
\[
\fF-\fF^{(1)}=(\partial_t+\br\varphi\cdot)\Delta\mathsf v+\br{\mathsf v}{\Delta\tilde\varphi^{(1)}}+\br{\tilde\varphi^{(1)}}{\Delta\mathsf v}+\br{\mathsf v}{\Delta\mathsf v},\qquad
\fG-\fG^{(1)}=\br{\mathsf v}{\tilde\psi^{(1)}} .
\]
Each term contains $\mathsf v$ and at most four derivatives in all. The other factors are the first derivatives of $\varphi$, which are $\cO(1)$ by (B2), and derivatives of $\tilde\varphi^{(1)}$ and of $\tilde\psi^{(1)}$. The latter is also $\cO(1)$ with respect to $\mathcal V_\lambda$, because $\mathbf A=\cO(\Lambda^{q-200})$ and $\Gamma\lambda^{-2}=\Lambda^{200-2q}$. So the derivatives of order at most $k$ of these differences are $\cO(\lambda^{k+4}\Lambda^{-R_2})=\cO(\Lambda^{q(k+4)-q(k+5)})=\cO(\Lambda^{-q})$. Together with Lemma~\ref{lem:forces}, this shows that eventually the derivatives of $\fF$ and $\fG$ of order at most $k$ are at most $2\Lambda^{-1}$ for $t\le t_1'$, and $4\Lambda^{-1}\le L^{-1}$. This proves (a).

\para{Property \textup{(b)} for $\tilde\varphi$}
We estimate the derivatives of $\tilde\varphi^{(2)}=\Gamma\lambda^{-2}\pb{(\Phi-\Phi_{\mathrm s})}+\Gamma\lambda^{-2}\pb{\Phi_{\mathrm s}}-v$. The first term is $\cO(\Lambda^{200-2q})$ with respect to $\mathcal V_\lambda$, the second one is $\cO(\Lambda^{410-2q})$ with respect to $\mathcal V_{\mathrm s}$, and the third one is $\cO(\Lambda^{-R_2})$ with respect to $\mathcal V_\lambda$. So the derivatives of order $1$ and $2$ are, respectively,
\begin{gather*}
\cO(\Lambda^{200-q})+\cO(\Lambda^{595-2q})+\cO(\Lambda^{q-R_2})=\cO(\Lambda^{200-q}),\\
\cO(\Lambda^{200})+\cO(\Lambda^{780-2q})+\cO(\Lambda^{2q-R_2})=\cO(\Lambda^{200}).
\end{gather*}
Let $j=1$. The operator $\mathbf S$ commutes with derivatives, so by Lemma~\ref{lem:moll}(i), applied to the first derivatives of $\tilde\varphi^{(2)}$, those of $\tilde\varphi$ are also $\cO(\Lambda^{200-q})$ for $t\le t_1'$, and eventually they are at most $\Lambda^{201-q}\le\Lambda^{-q+2q/k}=\lambda^{-1+\frac2k}$, because $2q/k\ge2000$. This is (b) with $A_1=1$. Let $j\ge2$. Eventually the second derivatives of $\tilde\varphi^{(2)}$ are at most $\Lambda^{201}$. By Lemma~\ref{lem:moll}(ii) with $\varepsilon^{-1}=\lambda\Lambda$, for $t\le t_1'$ and $i+|\alpha|=j$
\[
|\partial_t^i\partial_x^\alpha\tilde\varphi|\le C_j\,\Lambda^{201}(\lambda\Lambda)^{j-2}=C_j\,\Lambda^{q(j-2)+201+(j-2)}\le C_j\,\lambda^{(1+\frac1k)j-2+\frac1k},
\]
because the last exponent of $\Lambda$ is $q(j-2)+\frac qk(j+1)$, and $201+(j-2)\le1000(j+1)\le\frac qk(j+1)$. Observe that only the bound for the second derivatives of $\tilde\varphi^{(2)}$, a single statement that holds eventually, has been used for all $j\ge2$, and that $C_j$ depends only on $j$ and $R_2$, that is, on $j$ and $k$. We take $A_j=\max(1,C_j)$.

\para{Property \textup{(b)} for $\tilde\psi$}
Now $j\le2$, and there is no need for a mollification. The function $\tilde\psi^{(1)}$ is the sum of $\Gamma\lambda^{-2}\pb{(\mathbf A-A_{\mathrm{ext}})}=\cO(\Lambda^{200-2q})$, with respect to $\mathcal V_\lambda$, and of $\Gamma\lambda^{-2}\pb{A_{\mathrm{ext}}}=\cO(\Lambda^{-q})$, with respect to $\mathcal V_{\mathrm s}$. Its derivatives of order $1$ and $2$ are $\cO(\Lambda^{200-q})$ and $\cO(\Lambda^{200})$, and eventually they are smaller than $\lambda^{-1+\frac2k}$ and $\lambda^{\frac3k}$, because $2q/k$ and $3q/k$ are larger than $2000$.

\subsection{Proof of (c): the new pump}\label{sub:newpump}
\para{The core}
Let $t\in[t_0',t_1']$ and $|x|\le\lambda^{-1}$. By \eqref{eq:corevorticity} we have $\tilde\psi=0$. Since $R_2\varepsilon\le\frac12\lambda^{-1}$ eventually, the values of $\Delta\tilde\varphi=\mathbf S\Delta\tilde\varphi^{(2)}$ at $(t,x)$ depend only on those of $\Delta\tilde\varphi^{(2)}$ in the region of \eqref{eq:constantcore}, where it is equal to $\Gamma$. By Lemma~\ref{lem:moll}(iii), $\Delta\tilde\varphi=\Gamma$, which is larger than $L$.

\para{The strain matrix}
Let $D(t)=\nabla u(t,0)$ with $u=\np(\varphi+\tilde\varphi)$. We take $\Omega=\Gamma$. Then \eqref{eq:D} means that
\[
1+\epsilon_2=\Gamma^{-1}\partial_1^2(\varphi+\tilde\varphi),\qquad \epsilon_1=-\Gamma^{-1}\partial_1\partial_2(\varphi+\tilde\varphi),\qquad d=\Gamma^{-1}\partial_2^2(\varphi+\tilde\varphi)\qquad\text{at }x=0 .
\]
We write $\varphi+\tilde\varphi=\varphi+\mathsf v+\tilde\varphi^{(1)}$. The old pump $\varphi$ contributes $\cO(\Lambda^{-200})$ to these functions and to their derivatives in time, by (B2); and $\mathsf v$ contributes $\cO(\Lambda^{2q-R_2-200})$, and $\cO(\Lambda^{3q-R_2-200})$ to the derivatives in time, by \eqref{eq:vbound}; since $R_2\ge7q$, this is also $\cO(\Lambda^{-200})$. By \eqref{eq:gradient},
\[
\Gamma^{-1}\partial_a\partial_b\tilde\varphi^{(1)}(t,0)=\big((\Psi^{-T}d)_a(\Psi^{-T}d)_b\Phi\big)(t,0,0).
\]
At the origin $\vartheta=0$, so this is the sum of the contributions of the components of $\Phi$, multiplied by $\varrho^j$. On the component $(j,\ell)$ the operators $(\Psi^{-T}d)_1$ and $(\Psi^{-T}d)_2$ are, by Lemma~\ref{lem:freeze}, $\dth$ and $\ii\ell\kappa_0$, with errors $\cO(\Lambda^{-149})$.

The base flow contributes $\dth U_0(0)=W_0(0)=1$ to $1+\epsilon_2$, with an error $\cO(\Lambda^{-149})$, and $\cO(\Lambda^{-149})$ to $\epsilon_1$ and $d$, by \eqref{eq:frozen}. By Proposition~\ref{prop:stage2}, the sum of all the components with $j\ge1$ is that of the first wave, plus a finite number of terms $\varrho^je^{\ii\ell\vartheta}\Phi'_{j\ell}$ with $d^\ell_a\Phi'_{j\ell}=\cO(\Lambda^{-64+\mathsf a_j})=\cO(\Lambda^{-32})$, see \eqref{eq:dPhi}. By \eqref{eq:mode} and \eqref{eq:firstwave}, near $z=0$ the first wave has the stream functions
\[
\Bo^{1}Z^{\mathrm w}_{1,1}=-r\gamma(\theta)+\cO(r\Lambda^{-149})
\]
and its conjugate. Since $\gamma(0)$ is real and $(\pm\ii\kappa_0)^2=-\kappa_0^2$, the first wave contributes $2\kappa_0^2\gamma(0)\,r\varrho$ to $d$, up to $\cO(\Lambda^{-32})$. In conclusion, on $[t_0',t_1']$,
\begin{equation}\label{eq:dformula}
d=2\kappa_0^2\,\gamma(0)\,r\varrho+\cO(\Lambda^{-32}),\qquad \epsilon_1,\ \epsilon_2=\cO(\Lambda^{-28}).
\end{equation}
By \eqref{eq:modesym} and \eqref{eq:window}, the main term of $d$ is between $C^{-1}\Lambda^{-28}$ and $C\Lambda^{-28}$, for an absolute constant $C$. As for the derivative in time, those of $\varrho^j$ cost $jh\Gamma=\cO(\Lambda^{184})$ and those of the coefficients at most $\Lambda^{150}$, that is,
\begin{equation}\label{eq:dprime}
d'=\cO(\Lambda^{184-28})=\cO(\Lambda^{156}).
\end{equation}

\para{Verification of \textup{(B3)} and \textup{(B4)}}
The new scale is $\lambda=\Lambda^q$ and $c'=\frac1q$, so that $\lambda^{c'}=\Lambda$. In the following list $n$ denotes an integer, not always the same, which does not depend on $Q_1$, and all the inequalities hold eventually, on $[t_0',t_1']$:
\[
\begin{array}{ll}
\Omega=\Lambda^{200}\le\lambda, & \lambda^{-1}\le L^{-n}\Lambda^{-28}\le d\le L^n\Lambda^{-28}\le\Lambda^{-1}=\lambda^{-c'},\\[3pt]
|\epsilon_1|\le L^n\Lambda^{-28}\le\frac1{100}\sqrt d, & |\epsilon_2|\le L^n\Lambda^{-28}\le\frac1{100},\\[3pt]
|d'|\le L^n\Lambda^{156}\le\frac1{100}\Omega d^{3/2}, & \Omega\sqrt d\ge L^{-n}\Lambda^{186}\ge1,\\[3pt]
\multicolumn{2}{l}{\displaystyle\int_{t_0'}^{t_1'}\Omega\sqrt d\dd t\ \ge\ L^{-n}\Lambda^{186}\,(h\Gamma)^{-1}\ \ge\ L^{-n}\Lambda^{2}\ \ge\ L .}
\end{array}
\]
Indeed, $\sqrt d$ is of the order of $\Lambda^{-14}$ and $\Omega d^{3/2}$ of the order of $\Lambda^{158}$, up to powers of $L$. Each inequality has a margin of at least two powers of $\Lambda$. This proves (c).

\subsection{Proof of (d): the current}\label{sub:current}
Let $t\in[t_0',t_1']$. The function $\rho\mapsto\nu Y_1(t,(\rho,0))$ vanishes at $\rho=0$ and is larger than $2L$ at $\rho=\frac14$, because $Y_1=z_1+\cO(\Lambda^{-1})$. We choose $\rho\in(0,\frac14)$ where it is equal to $2L$, and let $x$ be the point that corresponds to $z=(\rho,0)$. It is outside the ball $|x|\le\lambda^{-1}$, where $|\theta|<2$ by Section~\ref{sub:core}. By Proposition~\ref{prop:stage1}(iv), for $|z_1|,|z_2|<\frac12$ and $|\theta-2L|<L-1$ we have $A^{\mathrm b}=\phi^0(\theta-2L)+\cO(\Lambda^{-1})$, and $\kappa=1+\cO(\Lambda^{-149})$ by Lemma~\ref{lem:freeze}. Hence, at the point that we have chosen,
\[
\Lp A^{\mathrm b}=(\phi^0)''(0)+\cO(\Lambda^{-1})=1+\cO(\Lambda^{-1}).
\]
The waves have a magnetic part only if $\ell=0$ and $j\ge2$, and it contributes $\cO(\Lambda^{-64+24})$. Hence $\Delta\tilde\psi(t,x)=\Gamma\,\pb{(\Lp\mathbf A)}(t,x)\ge\frac12\Gamma\ge L$ eventually, which is (d).

\subsection{End of the proof}\label{sub:end}
We have shown that, with $\lambda=\Lambda^q$ and $c'=\frac1q$, the properties (a)--(d) and the statements about the times, the supports and the parity hold eventually, with constants $A_j$ that depend only on $j$ and $k$. Only finitely many statements that hold eventually have been used, since for (b) a bound of the first and second derivatives is enough. As explained at the end of Section~\ref{sub:classes}, we fix $Q_1=\bar Q$, which depends only on $k$, so that $Q=qQ_1\ge k$ and $c'$ depend only on $k$; then $N$, $M=4N+6$, and the numbers $m$ and $L_*$ depend only on $(k,c)$. This finishes the proof of Proposition~\ref{prop:step} and, with it, those of Theorems~\ref{thm:main} and~\ref{thm:data}.\qed

\appendix
\section{The exponents}\label{sec:exponents}

Table~\ref{tab:exponents} collects the main comparisons between powers of $\Lambda$ on which the proof rests. The third column contains the exponent of $\Lambda$ that is obtained, and the last one the condition that it has to satisfy. Recall that
\[
q=1000(k+2)\ge4000,\quad R_1=q(k+1),\quad R_2=q(k+5),\quad J=q(k+6),\quad C_0=210,\quad \nu=\Lambda^{q-1},
\]
that $\Gamma,\mu,r$ have the exponents $200,-16,-28$, and that $\mathsf a_j,\mathsf b_j$ are given by \eqref{eq:exponents}. Inside the classes $\cO(\cdot)$ an equality is enough, because powers of $L$ are not counted there. Where a power of $L$ has to be absorbed at the end, as in Lemma~\ref{lem:forces} and in Section~\ref{sub:newpump}, there is a margin of at least one power of $\Lambda$.

{\small
\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}p{0.155\textwidth}p{0.335\textwidth}p{0.235\textwidth}p{0.19\textwidth}@{}}
\multicolumn{4}{@{}c@{}}{\normalsize\textsc{Table}~\thetable. Comparison of exponents.\label{tab:exponents}}\\[4pt]
\toprule
Where & Quantity & Exponent & Condition\\
\midrule
\endfirsthead
\toprule
Where & Quantity & Exponent & Condition\\
\midrule
\endhead
\bottomrule
\endfoot
Lemma~\ref{lem:labels} & $\nu e_a$ & $(q-1)-(q+2)=-3$ & $\le-1$\\
\addlinespace
Lemma~\ref{lem:gain} & fast brackets, $\Gamma\nu^{-1}$ & $201-q$ & $\le-1$\\
 & slow stream function, $\Gamma\nu^{-1}\Lambda^{C_0}$ & $411-q$ & $\le-1$\\
 & averages of the quadratic terms, $\Gamma$ & $200$ & $\le C_0-1=209$\\
 & averages with $E_{\mathrm f}$, $\nu\Gamma\Lambda^{-J-1}$ & $q+198-J$ & $\le C_0-1$\\
\addlinespace
Lemma~\ref{lem:freeze} & freezing & $1-180$ and $1-150$ & $\le-149$\\
\eqref{eq:frozen} & slow stream function, $\nu^{-1}\Lambda^{C_0}$ & $211-q$ & $\le-149$\\
Lemma~\ref{lem:linmodel} & frozen coefficients & $200-149$ & $\le51$\\
\addlinespace
Lemma~\ref{lem:solver2} & $j=1$: the function $\alpha$ & $200-150+16$ & $\le\mathsf c_{1,1}=66$\\
 & $j=1$: the error $\Gamma^{-1}\partial_t\xi'$ & $-200+150+16$ & $\le-18$\\
 & $|\ell|=1$, $j\ge3$: the inverse, $\mu^{-2}$ & $32$ & $\le\mathsf c_{j\ell}=32$\\
 & $|\ell|=1$, $j\ge3$: the error $\Gamma^{-1}\partial_t\xi$ & $-200+150+32$ & $\le-18$\\
 & $|\ell|\ge2$: the error $\Gamma^{-1}\partial_t\xi$ & $-200+150$ & $\le-18$\\
\addlinespace
Lemma~\ref{lem:quadwaves} & odd and odd, $\mathsf a_{j'}+\mathsf a_{j''}$ & $64$ & $\le56+8$\\
 & odd and even & $56$ & $\le56+0$\\
 & even and even & $48$ & $\le56+8$\\
 & averages & $200+\mathsf a_{j'}+\mathsf a_{j''}$ & $\le C_0+256+\mathsf b_{j'+j''}$\\
\addlinespace
Proposition~\ref{prop:stage2} & first residual, $j=1$ & $51-28=23$ & $\le200-64-34$\\
 & first residual, $j=2$ & $200-28-28$ & $\le200-64+8$\\
 & cost, $j=1$: $\mathsf b_1+66$ & $32$ & $\le\mathsf a_1=32$\\
 & cost, $|\ell|=1$, $j\ge3$: $\mathsf b_j+32$ & $32$ & $\le\mathsf a_j=32$\\
 & cost, $|\ell|\ge2$: $\mathsf b_j$ & $0$ or $8$ & $\le\mathsf a_j=32$ or $24$\\
 & cost, $\ell=0$: $200+\mathsf b_j-184$ & $24$ & $\le\mathsf a_j=24$\\
 & new residual, solver & $200-18+a+\mathsf b_j$ & $\le199+a+\mathsf b_j$\\
 & new residual, frozen coefficients & $51+a+\mathsf a_j$ & $\le199+a+\mathsf b_j$\\
 & new residual, $\ell=0$, size & $150+a+24$ & $\le199+a+8$\\
 & new residual, $\ell=0$, base flow & $411-q+a+24$ & $\le199+a+8$\\
 & new residual, $\ell=0$, averages & $360+a+24$, $200+a+24$ & $\le409+a+8$\\
 & products with $\mathsf X(-60)$ & $a-60+56$ & $\le a-1$\\
 & products $X'X'$, with $a\le-64$ & $2a+56$ & $\le a-8$\\
\addlinespace
Lemma~\ref{lem:forces} & switching on of the base flow & $201-q^2$ & $\le-R_1$\\
 & residual of the waves & $-64-(R_1+144)+208$ & $\le-R_1$\\
 & terms with the fast errors & $200-J$ & $\le-R_1$\\
 & fast forces, $k$ derivatives & $200-q$ & $\le-2$\\
 & slow forces, $k$ derivatives & $200-q+185k$ & $\le-2$\\
\addlinespace
\eqref{eq:vsize} & correction $v$ & $199-J$ & $\le-R_2$\\
\eqref{eq:vbound} & mollification & $410-2q-R_2$ & $\le-R_2$\\
Section~\ref{sub:ab}, (a) & change of the forces & $q(k+4)-R_2$ & $\le-2$\\
Section~\ref{sub:ab}, (b) & $\tilde\varphi$, $j=1$ & $201-q$ & $\le-q+2q/k$\\
 & $\tilde\varphi$, $j\ge2$ & $q(j-2)+201+(j-2)$ & $\le q(j-2)+\frac qk(j+1)$\\
 & $\tilde\psi$, $j=1$ & $200-q$ & $<-q+2q/k$\\
 & $\tilde\psi$, $j=2$ & $200$ & $<3q/k$\\
\addlinespace
Section~\ref{sub:newpump} & $d$ & $-28$ & between $-q$ and $-1$\\
 & errors in $d$, from the waves & $-32$ & $<-28$\\
 & errors in $d$, base flow and old pump & $-149$ and $-200$ & $<-28$\\
 & $\epsilon_1$ against $\sqrt d$ & $-28$ & $<-14$\\
 & $d'$ against $\Omega d^{3/2}$ & $184-28=156$ & $<200-42=158$\\
 & number of turns, $\sqrt d/h$ & $-14+16=2$ & $>0$\\
\end{longtable}}

\section{Index of notation}\label{sec:notation}

{\small
\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}l@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning & Where\\
\midrule
\endhead
\bottomrule
\endfoot
$\varphi,\ \psi$ & stream function and magnetic potential of the pump & \S\ref{sec:pumps}\\
$\tilde\varphi,\ \tilde\psi$; $\ \fF,\ \fG$ & the same for the new layer; increments of $F$ and $G$ & Prop.~\ref{prop:step}\\
$L,\ c,\ M,\ m$ & type of a pump: scale, ellipticity, number of turns, controlled derivatives & Def.~\ref{def:pump}\\
$\Omega,\ d,\ \epsilon_1,\ \epsilon_2$ & coefficients of the strain matrix $D$ of a pump & \eqref{eq:D}\\
\addlinespace
$q,\ R_1,\ R_2,\ J,\ C_0$ & integers that depend only on $k$: ratio of scales and orders of accuracy & \eqref{eq:integers}\\
$\Lambda,\ \lambda,\ \nu,\ P$; $\ Q_1,\ N$ & scales; exponent of $\Lambda=L^{Q_1}$, number of cycles & \eqref{eq:scales}\\
$\Gamma,\ \mu,\ h,\ r$ & vorticity of the layer; small parameter of the unstable wave, with $\kappa_c-\kappa_0\sim\mu^2$; its growth rate $h=\mu\kappa_0$ in units of $\Gamma$; its amplitude & \eqref{eq:scales}\\
configuration, eventually, $\cO(\delta)$ & uniformity with respect to the pump & \S\ref{sub:classes}\\
\addlinespace
$\Psi,\ \zeta,\ \kappa=|\zeta|^2$ & linear flow, first row of $\Psi^{-1}$ & Lemma~\ref{lem:linear}\\
$t_a,\ \tau_j,\ t_B=\tau_{2N},\ t_b$ & initial time; end of the $j$-th pulse for $j\ge1$, while the first stage starts at $\tau_0$; end of the last pulse; final time & Lemma~\ref{lem:linear}\\
$z,\ \hat v$; $\ Y_a,\ e_a$ & slow variables and velocity; labels and their errors & \S\ref{sec:old}\\
$\mathcal V_{\mathrm I},\ \mathcal V_{\mathrm{II}}$; $\ \mathcal V_\lambda,\ \mathcal V_{\mathrm s}$ & vector fields for the classes $\cO$ in the two stages, and in the variables $(t,x)$ & \S\ref{sub:moving}, \S\ref{sub:shortwindow}, \S\ref{sub:layer}\\
\addlinespace
$\theta=\nu Y_1$, $\ \pb F$ & fast phase, pull-back & \eqref{eq:pullback}\\
$y_a,\ p_a$ & derivatives of $Y_1$ and $Y_2$ with respect to $z_a$ & \S\ref{sub:pullback}, \S\ref{sub:waves}\\
$\Gm,\ d_a,\ \bk FK,\ \Lp,\ \Tr$ & metric; gradient, bracket, Laplacian and transport in the variables $(z,\theta)$ & \S\ref{sub:pullback}, \eqref{eq:operators}\\
$\av,\ \In$; $\ \Sl$ & average and primitive in $\theta$; slow Poisson solver & \S\ref{sub:averages}, \eqref{eq:Sl}\\
$\Bo=\NS+\Sl[\nu^2\av\,\cdot\,]$; $\ E_{\mathrm f},\ E_{\mathrm s}$ & stream function of a vorticity; its fast and slow errors & \eqref{eq:Bo}, \eqref{eq:LpBo}\\
$A,\ Z,\ \Phi$; $\ R_A,\ R_Z$ & potential, vorticity and stream function of the layer; residuals & \eqref{eq:RA}, \eqref{eq:RZ}\\
$\sigma,\ A_{\mathrm{ext}}$; $\ \mathsf w,\ \mathsf p$ & pulses; weights for the solutions and for the sources & \eqref{eq:Aext}, \eqref{eq:pulses}, \eqref{eq:weight}\\
$\mathcal X(\delta),\ \mathcal Y(\delta)$ & classes of solutions and of sources in the first stage & \S\ref{sub:modelZ}\\
\addlinespace
$W_0,\ U_0,\ \phi^0$; $\ \mathsf B$ & vorticity, velocity and stream function of the shear flow; the set $2\le|\theta|\le3$, which contains the support of $W_0'$ & \S\ref{sub:mode}\\
$\kappa_c,\ \kappa_0$; $\ \gamma,\ \varpi$ & marginal wavenumber, wavenumber of the unstable wave; stream function and vorticity of the unstable mode & Lemma~\ref{lem:sturm}, \eqref{eq:kappa0}\\
$\Delta_\ell,\ \Dl\ell,\ \Dp\ell$ & $\dth^2-\ell^2\kappa_0^2$ and its inverses on the line and on $P$-periodic functions & \S\ref{sub:resolvent}, \S\ref{sub:waves}\\
\addlinespace
$t_f$; $\ \mathcal K,\ \mathcal K',\ \mathsf B_P$ & end of the second stage; core, far region, rings & \S\ref{sub:shortwindow}\\
$\vartheta,\ \varrho$; $\ (j,\ell)$ & phase along the layer, amplitude factor; degree and wavenumber of a component & \eqref{eq:wavephase}, \eqref{eq:family}\\
$d_a^\ell,\ \Lp^\ell,\ \Tr_{j\ell},\ \Bo^\ell$; $\ \Cj$ & operators on the components; conjugation and reflection & \eqref{eq:operatorsk}, \eqref{eq:Bol}\\
$\mathsf a_j,\ \mathsf b_j$; $\ \mathsf X(a),\ \mathsf Y(a)$ & exponents of the components and of the residuals; families & \eqref{eq:exponents}, Def.~\ref{def:XY}\\
$X^{\mathrm b},\ X^{\mathrm w}$ & base flow, first wave & \S\ref{sub:shortwindow}, \eqref{eq:firstwave}\\
$\eta_{\mathrm b},\ \eta_{\mathrm w},\ \eta_{\mathrm f}$ & cut-offs in time for the base flow, for the waves and at the end & \S\ref{sub:layer}, \S\ref{sub:ab}\\
$v,\ \mathbf S,\ \varepsilon$ & correction of the vorticity in the core, mollifier and its scale & \eqref{eq:correction}, \eqref{eq:moll}\\
$t_0',\ t_1'$ & interval in which the new layer is a pump & \eqref{eq:window}\\
\end{longtable}}


\end{document}